\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\KK}{\mathbb{K}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\iv}[1]{[\,#1\,]}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\slrk}{\operatorname{slrk}}
\newcommand{\flt}{\operatorname{flat}}
\newcommand{\rate}{\operatorname{rate}}
\newcommand{\Sym}{\mathfrak{S}_4}
\newcommand{\mink}{\boxplus}
\newcommand{\MaMu}[1]{\langle #1,#1,#1\rangle}
\newcommand{\Pad}{\mathsf{P}}
\newcommand{\Tri}[2]{\Delta^{#2}_{#1}}
\newcommand{\Anc}[1]{\Lambda_{#1}}
\newcommand{\geo}[2]{\operatorname{geo}_{#2}(#1)}
\newcommand{\Rows}{\mathcal{R}}
\newcommand{\Lbl}{\mathcal{E}_{\ast}}
\newcommand{\pairs}{\mathcal{E}}
\newcommand{\RT}[1]{\Xi_{#1}}
\newcommand{\LT}[1]{\mathcal{T}_{#1}}
\newcommand{\Spare}{\operatorname{sp}}
\newcommand{\Mon}[1]{X^{#1}}
\newcommand{\Supp}{\operatorname{supp}}
\newcommand{\Wt}{\operatorname{wt}}
\newcommand{\rev}{cada2849423a33ee92582b424f7c9881e5c7292c8cc785e5f742f5f8d61fbb18}
\newcommand{\revcopies}{eb1bc0d402df5b5d5f9b7afc3d25e431b93227b334c5485779dfb55425bf6b71}

\title{Conversion rates between four-party tensors that agree under every grouping}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Conversion rates between four-party tensors that agree under every grouping}

\hypersetup{
  pdftitle={Conversion rates between four-party tensors that agree under every grouping},
  pdfauthor={Yifeng Li},
  pdfsubject={For every n >= 1 there are explicit four-party tensors S and T with entries 0 and 1 that agree, up to a permutation of each group's local basis, under every grouping of the four parties into fewer groups, such that over every field the third tensor power of each restricts to the second tensor power of the other, and every restriction of the m-th power of one to the h-th power of the other with the parties permuted satisfies 6nh <= (4n+2)m. The conversion rates in both directions, also under the best permutation of the parties, lie between 2/3 and 2/3 + 1/(3n). Over every field and for every number p >= 3 of parties, if a p-party tensor A restricts to a p-party tensor B after each merging of two of the parties into one, then the ((2p-2)k+p-2)-th tensor power of A restricts to the k-th tensor power of B for every k >= 1, already the (2p-2)k-th power does if the field has more elements than the local index set of A, and the conversion rate from A to B is at least 1/(2p-2). Hence two four-party tensors on a common finite local index set that agree under every grouping convert into each other with 6k+2 copies for k copies, and with 6k copies if the field has more elements than the local index set, so that both rates with the labels of the parties fixed are at least 1/6, and three-party tensors A and B such that each flattening rank of B is at most that of A satisfy that the (4k+1)-th power of A restricts to the k-th power of B for every k >= 1.},
  pdfkeywords={tensors, asymptotic restriction, conversion rate, flattening rank, slice rank, matrix multiplication tensor, multipartite entanglement, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Houlberg asked whether a strict limiting gap below one in the asymptotic conversion rate can
survive the most favourable relabelling of the parties, for four-party tensors that agree under
every grouping of the parties into fewer groups. We construct explicit pairs with entries $0$ and
$1$ for which the best rates in both directions tend to $2/3$. For every $n\ge1$ we give four-party tensors $S$ and $T$ with entries $0$ and $1$ that
agree, up to a permutation of each group's local basis, under every grouping of the four parties.
Over every field the third tensor power of each restricts to the second tensor power of the other,
and every restriction of $S^{\otimes m}$ to $T^{\otimes h}$ with the parties of $T$ permuted
satisfies $6nh\le(4n+2)m$, and the same holds with $S$ and $T$ exchanged. The conversion rates in both directions therefore lie
between $2/3$ and $2/3+1/(3n)$, also under the best permutation of the parties. The tensors are direct sums of tensor products of identity matrices placed on the edges of
multigraphs on the four parties, padded by fixed vectors, and a signed polynomial identity makes the two multisets of multigraphs coincide after each
identification of two parties and deletion of the edges between them. The upper bounds combine a flattening-rank argument with the
slice-rank lower bound for matrix multiplication tensors. Over every field and for every number
$p\ge3$ of parties, if a $p$-party tensor $A$ restricts to a $p$-party tensor $B$ after each merging
of two of the parties into one, then the $((2p-2)k+p-2)$-th tensor power of $A$ restricts to the
$k$-th tensor power of $B$ for every $k\ge1$, already the $(2p-2)k$-th power does if the field has
more elements than the local index set of $A$, and the conversion rate from $A$ to $B$ is at least
$1/(2p-2)$. Hence two four-party tensors on a common finite local index set that agree under every
grouping convert into each other with $6k+2$ copies for $k$ copies, and with $6k$ copies if the field
has more elements than the local index set, so that both rates with the labels of the parties fixed are at least $1/6$, and three-party
tensors $A$ and $B$ such that each flattening rank of $B$ is at most that of $A$ satisfy that the
$(4k+1)$-th tensor power of $A$ restricts to the $k$-th tensor power of $B$ for every $k\ge1$. The
results of this
paper are formalised in Lean~4.
\end{abstract}


\section{Introduction}

A four-party tensor over a field $\KK$ with local index set $I$ is an element of
$(\KK^{I})^{\otimes4}$, which we write as a map $T\colon I^4\to\KK$. A tensor $S$ restricts to a
tensor $T$, written $S\ge T$, if $T=(A_0\otimes A_1\otimes A_2\otimes A_3)S$ for linear maps $A_i$
acting on the individual tensor factors. Strassen introduced the asymptotic study of restriction
\cite{strassen1987relative,strassen1988asymptotic}, which governs the conversion rate
\[
\rate_\KK(S,T)=\sup\Bigl\{\frac hm : m\ge1,\ h\ge0,\ S^{\otimes m}\ge T^{\otimes h}\Bigr\},
\]
where $S^{\otimes m}$ is the $m$-th tensor power of $S$, taken party by party. We use the convention of the rate as output per input of \cite{yu2014obtaining},
and \cite{vrana2015asymptotic} uses the reciprocal convention and relates the two. Strassen
showed that the normalised monotones that are additive under direct sums and multiplicative under
tensor products form an asymptotic spectrum through which his duality theorem describes asymptotic
restriction \cite{strassen1988asymptotic}, and introduced the support functionals as an important
family of them \cite{strassen1991degeneration}. Textbook and survey accounts are
\cite[Chapter~15]{buergisser1997algebraic} and \cite{wigderson2026asymptotic}, and for complex
tensors with more than three parties, \cite{christandl2023universal,zuiddam2018thesis} construct the
quantum functionals, which are further monotones, see also
\cite{sakabe2026support,alman2026edge,botero2026quantum}. Over the complex numbers,
\cite{duer2000three,chitambar2008tripartite} read nonzero tensors as pure states and restriction as
exact conversion by stochastic local operations and classical communication with positive success
probability and no prescribed lower bound on that probability, and
\cite{bennett2000exact,vrana2015asymptotic} read the conversion rate as the corresponding asymptotic
rate.

If a real-valued function $f$ on tensors over $\KK$ does not increase under restriction and
satisfies $f(S^{\otimes m})=f(S)^m$ for all $m$, then
$\rate_\KK(S,T)\le\max\{0,\log f(S)/\log f(T)\}$ for all $S$ and $T$ with $f(S)>0$ and $f(T)>1$.
The simplest such functions are the flattening ranks \cite{strassen1988asymptotic,landsberg2012tensors}:
grouping the parties into two groups turns a tensor into a matrix, the rank of this matrix cannot
increase under restriction, and it is multiplicative under tensor powers (\cref{lem:flatset}).
Another tool
for three parties is the slice rank \cite{tao2016capset,sawin2016notes,blasiak2017cap}, which is
monotone under restriction and subadditive under addition (\cref{lem:slicebasic}), and whose value $q^2$ on the matrix
multiplication tensor $\MaMu q$ is stated in \cite[Remark~4.9]{blasiak2017cap} (\cref{lem:mamuslice}). Example~5.2 of
\cite{christandl2023universal} gives a tensor whose slice rank is not multiplicative under tensor
powers, and we apply slice rank directly to the powered tensors.

This paper concerns pairs of four-party tensors that agree under every grouping of the parties
into fewer groups. If $S$ and $T$ are such a pair, the tensors obtained from $S$ and $T$ by merging
the parties of each group into one party coincide up to a permutation of each merged party's local
basis. Every flattening rank, and every function of such a merged tensor that does not change when
the local bases of the merged parties are permuted, takes the same value on $S$ and on $T$.
Houlberg constructed pairs of this kind whose conversion rates stay below one, and asked for pairs
whose limiting rate stays strictly below one even after the most favourable permutation of the
parties \cite[Appendix~A.5, question~3]{houlberg2026merger}. The theorems below give such pairs.

\subsection{Main results}

The parties are labelled $0,1,2,3$, and $\Sym$ is the group of permutations of $\{0,1,2,3\}$. For
a four-party tensor $T$ and $\pi\in\Sym$ the tensor $\pi\cdot T$ is given by
$(\pi\cdot T)(x_0,x_1,x_2,x_3)=T(x_{\pi(0)},x_{\pi(1)},x_{\pi(2)},x_{\pi(3)})$, so that party $i$ of
$T$ becomes party $\pi(i)$ of $\pi\cdot T$. A grouping of the four parties into fewer groups is a
map $\chi\colon\{0,1,2,3\}\to\{0,1,2,3\}$ that is not injective, and its groups are the fibres
$\chi^{-1}(\gamma)$, of which the empty ones play no role. Merging the parties of each group into one party turns a four-party tensor
on $I$ into a tensor with one party for each group $G$, whose local index set is $I^G$. Tensors $S$
and $T$ on $I$ agree under $\chi$ up to a permutation of each group's local basis if there are
permutations $\sigma_G$ of $I^G$, one for each group $G$, such that $T(x)=S(y)$ for all $x\in I^4$, where
$y|_G=\sigma_G(x|_G)$ for every group $G$ (\cref{def:grouping}). A tensor with entries in $\NN$ is regarded as a tensor over every field
$\KK$ through the canonical map $\NN\to\KK$.

\begin{theorem}[rate bounds for a fixed pair]\label{thm:bounds}
For every integer $n\ge1$ there are a finite set $I$ and four-party tensors $S,T\colon I^4\to\NN$
with all entries in $\{0,1\}$ that have the following two properties.
\begin{enumerate}[label=(\roman*)]
\item For every grouping $\chi$ of the four parties into fewer groups, $S$ and $T$ agree under
$\chi$ up to a permutation of each group's local basis.
\item For every field $\KK$, with $S$ and $T$ regarded as tensors over $\KK$, we have
$S^{\otimes3}\ge T^{\otimes2}$ and $T^{\otimes3}\ge S^{\otimes2}$, and for every $\pi\in\Sym$ and all
$m,h\in\NN$,
\[
S^{\otimes m}\ge(\pi\cdot T)^{\otimes h}\ \Longrightarrow\ 6nh\le(4n+2)m,
\qquad
T^{\otimes m}\ge(\pi\cdot S)^{\otimes h}\ \Longrightarrow\ 6nh\le(4n+2)m.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[rates tending to two thirds]\label{thm:limit}
There are finite sets $I_k$ and four-party tensors $S_k,T_k\colon I_k^4\to\NN$, for $k\in\NN$, such
that $S_k$ and $T_k$ agree under every grouping of the four parties into fewer groups, up to a
permutation of each group's local basis, and such that for every field $\KK$ the following holds.
\begin{enumerate}[label=(\roman*)]
\item For every $k$, $\rate_\KK(S_k,T_k)\ge2/3$ and $\rate_\KK(T_k,S_k)\ge2/3$.
\item As $k\to\infty$, $\rate_\KK(S_k,T_k)\to2/3$ and $\rate_\KK(T_k,S_k)\to2/3$.
\item As $k\to\infty$, $\max_{\pi\in\Sym}\rate_\KK(S_k,\pi\cdot T_k)\to2/3$ and
$\max_{\pi\in\Sym}\rate_\KK(T_k,\pi\cdot S_k)\to2/3$.
\end{enumerate}
The limits are taken in $[0,\infty]$.
\end{theorem}

\Cref{thm:bounds,thm:limit} imply the following explicit bounds.

\begin{corollary}[explicit rate bounds]\label{cor:rates}
For every integer $n\ge1$ there are a finite set $I$ and four-party tensors $S,T\colon I^4\to\NN$
with all entries in $\{0,1\}$ that agree under every grouping of the four parties into fewer groups,
up to a permutation of each group's local basis, such that for every field $\KK$
\[
\frac23\le\rate_\KK(S,T)\le\max_{\pi\in\Sym}\rate_\KK(S,\pi\cdot T)\le\frac23+\frac1{3n}
\quad\text{and}\quad
\frac23\le\rate_\KK(T,S)\le\max_{\pi\in\Sym}\rate_\KK(T,\pi\cdot S)\le\frac23+\frac1{3n}.
\]
\end{corollary}

\begin{corollary}[a sequence with entries $0$ and $1$]\label{cor:sequence}
There are finite sets $I_k$, for $k\in\NN$, and four-party tensors $S_k$ and $T_k$ on $I_k$ with
values in $\NN$ and all entries in $\{0,1\}$ that satisfy all conclusions of \cref{thm:limit} and, for every field $\KK$ and every $k$, the bounds
$\max_{\pi\in\Sym}\rate_\KK(S_k,\pi\cdot T_k)\le2/3+1/(3k+3)$ and
$\max_{\pi\in\Sym}\rate_\KK(T_k,\pi\cdot S_k)\le2/3+1/(3k+3)$.
\end{corollary}

For $n\ge2$ the rates of the pair of \cref{cor:rates} under every permutation of the parties are
at most $2/3+1/(3n)<1$, and this bound improves as $n$ grows. The lower bound $2/3$ comes from the restrictions
$S^{\otimes3}\ge T^{\otimes2}$ and $T^{\otimes3}\ge S^{\otimes2}$ of our construction, and it is
proved for the original labelling and hence for the best permutation. The labelled rates of every
pair constructed here strictly exceed $2/3$ (\cref{prop:strict}). \Cref{sec:open} asks for their exact values.

The remaining main results are not restricted to the pairs constructed here. We prove
\cref{thm:pairs,thm:fourcopies,cor:threecopies} in \cref{sec:pairs}, and \cref{cor:floor} below. They concern
$p$-party tensors, maps $T\colon J^{[p]}\to\KK$ on the tuples $y=(y_k)_{k\in[p]}$ with entries in a finite set $J$,
where $[p]=\{0,\dots,p-1\}$, for which restriction, tensor powers and the conversion rate are defined as for four
parties. For parties $i$ and $j$, a $p$-party tensor $S$ on $I$ restricts to $T$ after merging $i$
and $j$, written $S\ge_{ij}T$, if there are maps $H\colon(J\times J)\times(I\times I)\to\KK$ and
$A_k\colon J\times I\to\KK$ with
\[
T(y)=\sum_{x\in I^{[p]}}H\bigl((y_i,y_j),(x_i,x_j)\bigr)\Bigl(\prod_{k\in[p]\setminus\{i,j\}}
A_k(y_k,x_k)\Bigr)S(x)\qquad(y\in J^{[p]}),
\]
so that the parties $i$ and $j$ are acted on jointly by $H$, as one merged party with local index
sets $I\times I$ and $J\times J$ (\cref{def:ptensor}). For a field $\KK$ we write
$|\KK|=\infty$ if $\KK$ is infinite.

\begin{theorem}[conversion after merging two parties]\label{thm:pairs}
Let $p\ge3$, let $\KK$ be a field, let $I$ and $J$ be finite sets, and let $S$ be a $p$-party tensor
on $I$ and $T$ a $p$-party tensor on $J$ over $\KK$ with $S\ge_{ij}T$ for all parties $i<j$. Then
the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every integer $n\ge1$, $S^{\otimes((2p-2)n+p-2)}\ge T^{\otimes n}$.
\item If $|I|<|\KK|$, then $S^{\otimes(2p-2)n}\ge T^{\otimes n}$ for every integer $n\ge1$.
\item $\rate_\KK(S,T)\ge1/(2p-2)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$6n+2$ copies for every pair]\label{thm:fourcopies}
Let $\KK$ be a field, $I$ a finite set and $S,T\colon I^4\to\KK$ four-party tensors over $\KK$ that
agree under every grouping of the four parties into fewer groups, up to a permutation of each
group's local basis. Then $S^{\otimes(6n+2)}\ge T^{\otimes n}$ and $T^{\otimes(6n+2)}\ge S^{\otimes n}$
for every integer $n\ge1$. If $|I|<|\KK|$, then $S^{\otimes6n}\ge T^{\otimes n}$ and
$T^{\otimes6n}\ge S^{\otimes n}$ for every integer $n\ge1$.
\end{theorem}

\begin{corollary}[three parties with dominated flattening ranks]\label{cor:threecopies}
Let $\KK$ be a field, let $I$ and $J$ be finite sets, and let $S$ be a three-party tensor on $I$ and
$T$ a three-party tensor on $J$ over $\KK$ with $\rk\flt_k(T)\le\rk\flt_k(S)$ for $k=0,1,2$. Then
the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every integer $n\ge1$, $S^{\otimes(4n+1)}\ge T^{\otimes n}$.
\item If $|I|<|\KK|$, then $S^{\otimes4n}\ge T^{\otimes n}$ for every integer $n\ge1$.
\item $\rate_\KK(S,T)\ge1/4$.
\end{enumerate}
\end{corollary}

\begin{corollary}[a lower bound for every pair]\label{cor:floor}
Let $\KK$ be a field, $I$ a finite set and $S,T\colon I^4\to\KK$ four-party tensors over $\KK$
that agree under every grouping of the four parties into fewer groups, up to a permutation of each
group's local basis. Then $\rate_\KK(S,T)\ge1/6$ and $\rate_\KK(T,S)\ge1/6$.
\end{corollary}

\begin{proof}
The restrictions $S^{\otimes(6n+2)}\ge T^{\otimes n}$ and $T^{\otimes(6n+2)}\ge S^{\otimes n}$ of
\cref{thm:fourcopies} and \cref{lem:rate-copies} with $p=4$, $a=6$ and $b=2$ give both rates at
least $1/6$, since for $p=4$ the restrictions, the tensor powers and the rates of \cref{def:ptensor}
are those of \cref{def:tensor,def:rate}.
\end{proof}

Together with the pairs of \cref{thm:limit}, \cref{thm:fourcopies,cor:floor} show that, for a fixed
field $\KK$, every pair of four-party tensors that agree under every grouping converts with $6n+2$
copies for $n$ copies, for every $n\ge1$, and has $\rate_\KK(S,T)\ge1/6$ in both directions, while
some such pairs have rates tending to $2/3$. Here $\rate_\KK$ is the rate of exact restriction with
the labels of the parties fixed.

\paragraph{The tensors.}
The tensors are explicit (\cref{sec:construction}). For a given $n$ put $j=\lceil n/3\rceil$ and
$n'=3j$. The
tensors $S$ and $T$ are direct sums of blocks with entries $0$ and $1$, one block for each member of
two lists $P_j$ and $Q_j$ of multigraphs on the four parties that have the same length. The block
of a multigraph $g$ places one copy of the identity matrix on a local space of dimension $r$ between
the two endpoints of an edge for each unit of multiplicity, with fixed vectors at the other parties
and as padding to a common local index set. The lists consist of triangles on three of the four parties, of the empty multigraph,
of one further multigraph $\Anc{n'}$ all of whose edges contain party $0$, and of the multigraphs
that correspond to the monomials of an explicit polynomial $\Phi_{n'}$ in six variables, one for each pair of parties. The
dimension $r$ is $(N+1)^4$, where $N$ is the common length of the two lists. The tensors depend
only on $j$, and the proof gives for them the bound $6n'h\le(4n'+2)m$. For $n$ not divisible by $3$
this is stronger than the bound of \cref{thm:bounds}, which follows from it because $n\le n'$
(\cref{lem:budget}(iii), see also \cref{prop:multiple}). That these explicit tensors satisfy
\cref{thm:bounds} is \cref{prop:explicit}.

\subsection{Relation to earlier work}\label{sec:related}

Houlberg's records \cite{houlberg2026merger,houlberg2026projective} are Zenodo software records,
each archiving a manuscript together with a Lean formalisation, and only
\cite{houlberg2026merger} poses the question. It constructs two pairs $(U_q,V_q)$ and
$(U'_q,V'_q)$ of four-party tensors, direct sums of graph tensors with bond dimension $q\ge2$,
whose tensors agree up to local basis permutations after each of the six mergers of two parties,
over every field \cite[Theorem~2.1(2)]{houlberg2026merger}. By
\cite[Theorem~2.1(3)]{houlberg2026merger}, for every $q\ge2$ and every field all four directional
rates of the two pairs lie strictly between $13/14$ and $1$, and by
\cite[equations~(8.9) and~(8.17)]{houlberg2026merger}, with the labels of the parties fixed, they
tend to $13/14$ as $q\to\infty$. For two direct sums of products of the three
perfect matchings of the four parties, of one total degree, with the same number of blocks and
identical Schmidt spectra across the three cuts into two pairs of parties, the same record shows
that the difference of the two multiplicity polynomials is divisible by $(x-y)(y-z)(z-x)$
\cite[Proposition~3.7]{houlberg2026merger}. For the pair $(U'_q,V'_q)$,
\cite[Theorem~9.1]{houlberg2026merger} shows that all rates under all permutations of the parties
are below one for each fixed $q$, and \cite[equation~(9.2)]{houlberg2026merger} shows that the best
rate over the $24$ permutations tends to $1$ as $q\to\infty$.

The second record calls a pair of finite multisets of exponent triples for the three products of
perfect matchings of the four parties balanced if the two multisets have the same cardinality, all
their triples have one common coordinate sum $h\ge1$, and for each of the three coordinates the two
multisets of its values coincide \cite[Section~7]{houlberg2026projective}. For every such pair
whose target occupies at least two of the three matchings, \cite[Theorem~8(1)]{houlberg2026projective}
shows that the limit of the rate as the bond dimension $q$ tends to infinity is at least
$r_*\approx0.887177773$, the unique real root of $53x^3-95x^2+73x-27$, and that this value is the
infimum of these limits over that class \cite[Theorem~8(1) and~(2)]{houlberg2026projective}. Our
blocks include the triangles $\Tri{n'}v$ and the multigraph $\Anc{n'}$ of \cref{def:graph}(ii), which are not of the form
$x\cdot\{01,23\}+y\cdot\{02,13\}+z\cdot\{03,12\}$ of a product of the three perfect matchings, and
our construction reaches the limit $2/3$, which is smaller than $r_*$, with elementary bounds for
all powers (\cref{lem:matchings}).

\begin{lemma}\label{lem:matchings}
\begin{enumerate}[label=(\roman*)]
\item For every $n\ge1$, neither $\Anc n$ nor any triangle $\Tri nv$ is a multigraph $g$ of the form
$x\cdot\{01,23\}+y\cdot\{02,13\}+z\cdot\{03,12\}$ with $x,y,z\in\NN$, that is, with
$g(01)=g(23)$, $g(02)=g(13)$ and $g(03)=g(12)$.
\item Every real root $y$ of $53y^3-95y^2+73y-27$ satisfies $y>2/3$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), exactly one of the edges $01$ and $23$ contains $v$, so $\Tri nv$ has multiplicity $n$ on
one of them and $0$ on the other. Also $\Anc n(01)=2n\ne0=\Anc n(23)$. For (ii), the polynomial
$\mathfrak p(y)=53y^3-95y^2+73y-27$ has derivative $159y^2-190y+73$, whose discriminant
$190^2-4\cdot159\cdot73$ is negative, so $\mathfrak p$ is strictly increasing, and $\mathfrak p(2/3)=-131/27<0$.
\end{proof}

The ingredients of our upper bounds are standard. One is the monotonicity of a flattening
rank under restriction together with its value on a graph tensor. The other is the slice-rank lower
bound for the matrix multiplication tensor $\MaMu q$, whose slice rank is $q^2$
\cite[Remark~4.9]{blasiak2017cap}. We prove it by the antichain argument of Sawin and Tao
\cite[Proposition~4]{sawin2016notes}. We use it together with the observation, made in the proof of \cref{lem:slicebound}, that after one
party is contracted a direct sum of blocks has slice rank at most the sum over the blocks of the
smallest flattening rank of the block at the three remaining parties. It uses the elementary
properties of slice rank in \cref{lem:slicebasic}, which are standard, see \cite[(4.2)]{blasiak2017cap} and \cite[Lemma~3]{sawin2016notes}. Graph tensors
\cite{christandl2019graph}, see also \cite{christandl2024resource}, place identity matrices on the
edges of a graph, and our blocks do the same for multigraphs on the four parties, with fixed vectors
at the other parties. Moreover a triangle block restricts to a matrix multiplication tensor on
three parties (\cref{lem:triangle}). The lower bound $2/3$ comes from mapping each block of $S^{\otimes2}$ to a block of
$T^{\otimes3}$ with the same multigraph and discarding trivial rows (\cref{lem:drop,lem:threetwo}).
What is new is the construction of the pair, namely a polynomial identity that makes two lists of
multigraphs agree after every identification of two parties while controlling the degrees,
together with a choice of lists for which both upper bounds apply under every permutation of the
parties. The gains are that the limit is $2/3$, that every pair comes with explicit inequalities
for all powers, and that the proofs use only flattening rank and slice rank and hold over every
field.

The proof of \cref{thm:pairs} has two predecessors. Theorem~2.1 of \cite{briet2025discreteness},
for concise three-party tensors, and Theorem~3.2 and Corollary~3.3 of
\cite{christandl2024polynomials}, for $k$-party tensors, bound a flattening rank of a tensor by a
product of the largest ranks of two-party matrices obtained from it, over fields with enough
elements. They are the predecessors of \cref{lem:pm-partial}. The proof of Lemma~3.7 of
\cite{christandl2024polynomials} uses that a $k$-party tensor is a restriction of the tensor
product of a two-party unit tensor on the parties $k-1$ and $k$ with the tensor obtained from it by
merging these parties, read as a $k$-party tensor, and this is the predecessor of the use of a
two-party matrix of a further power of $S$ in \cref{lem:pm-simulate}.
What is new in \cref{sec:pairs} is the bound for every $p\ge3$ with explicit copy counts over every
field, the selection of at most $Q^{p-2}$ spanning rows, where $Q$ is the largest rank of a slice
matrix over an algebraic closure, and the descent from the algebraic closure to a finite field at the
cost of $p-2$ further copies.

\subsection{The proof}

\paragraph{Agreement under groupings.}
The block of a multigraph is a tensor product of rows, and each row is either a trivial row, the
product of four fixed vectors, or an edge row, which joins two parties by the identity matrix on a
local space with basis $\Sigma=(\ZZ/s\ZZ)^2$. If two parties $u$ and $w$ are merged, a shear of
$\Sigma\times\Sigma$ turns an edge row between $u$ and $w$ into a trivial row, and exchanging the
coordinates turns an edge row from $u$ to a third party into one from $w$ (\cref{lem:rowmerge}).
Two blocks therefore agree after merging $u$ and $w$ as soon as the multigraphs agree after
identifying $u$ with $w$ and deleting the edge $uw$. Two lists of blocks agree under every grouping
if their multisets of multigraphs agree after each of the six identifications. For multisets
encoded as polynomials in one variable per edge, this amounts to six substitutions, and an explicit
polynomial that vanishes after each of them (\cref{lem:six}) gives the multisets.

\paragraph{The lower bound.}
The $m$-th power of a direct sum of blocks is the direct sum of the tensor products of $m$ blocks,
and the tensor product of blocks is the block of the sum of the multigraphs, after trivial rows
are dropped. The restriction $T^{\otimes3}\ge S^{\otimes2}$ then follows from an inclusion of
multisets, namely that the pairwise sums of members of $P_j$ occur among the triple sums of members of
$Q_j$ (\cref{lem:cube}).

\paragraph{The upper bounds.}
We write $n'=3j$ as above. Consider a restriction of $S^{\otimes m}$ to $(\pi\cdot T)^{\otimes h}$. If $\pi$ moves party $0$,
the multigraph $\Anc{n'}$, which occurs in both lists and has degree $3n'$ at party $0$, yields a
block of the target whose flattening rank at party $\pi(0)$ is $r^{3n'h}$, while every block of the
source has flattening rank at most $r^{2n'm}$ at that party. If $\pi$ fixes party $0$, the target contains
a triangle block that avoids party $0$ or party $1$ and restricts to a matrix multiplication tensor
of slice rank $r^{2n'h}$ on the other three parties. After the avoided party is contracted, each
source block has slice rank at most $r^{\lfloor(4n'+1)m/3\rfloor}$. Summing over the $N^m$ blocks
of the source and using $N^3\le r$ gives $6n'h\le(4n'+2)m$ in both cases (\cref{prop:upper}).

\paragraph{Conversion after merging two parties.}
Let $Q$ be the largest rank of a slice matrix of $S$ over an algebraic closure of $\KK$, a matrix
between two parties $i$ and $j$ obtained by contracting the other parties with vectors. Every
flattening rank of $S$ is at most $Q^{p-1}$, and merging two parties other than $i$, which is
possible as $p\ge3$, shows that the $i$-th flattening rank of $T$ is at most that of $S$. The values
of $S$ are linear combinations of its values on at most $Q^{p-2}$ rows at party $i$. A further power
$S^{\otimes(2p-3)n}$ has a slice matrix over $\KK$ of rank at least $Q^{(2p-3)n}$ if $\KK$ has more
than $Q$ elements, and over every field the power $S^{\otimes((2p-3)n+p-2)}$ has one. This matrix is shared
between the parties $i$ and $j$ and carries out the joint map on the merged pair in the restriction
of $S^{\otimes n}$ to $T^{\otimes n}$ after merging $i$ and $j$, since its rank is at least
$Q^{(p-2)n}\cdot Q^{(p-1)n}$ (\cref{lem:pm-simulate,prop:pm-main}).

\paragraph{Formal verification.}
The results of this paper are formalised in Lean~4 with Mathlib. \Cref{thm:bounds,thm:limit} and
the lemmas behind them form batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0021}{\texttt{B0021}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{cada2849}}, where they are the results
\texttt{R0059} and \texttt{R0060}. \Cref{thm:pairs,thm:fourcopies,cor:threecopies} and the
lemmas behind them form batch
\href{https://github.com/clareLab/math/tree/\revcopies/batches/B0043}{\texttt{B0043}} of the same
repository, at commit \href{https://github.com/clareLab/math/tree/\revcopies}{\texttt{eb1bc0d4}},
where they are the results \texttt{R0097}, \texttt{R0098} and \texttt{R0099}, and this batch also
contains \cref{lem:ranksupport,lem:kron}.
The Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0005/lean}{\texttt{papers/P0005/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0005/lean-rates}{\texttt{papers/P0005/lean-rates}}
of the repository of this paper \cite{li2026math} restate these results from the batches
\texttt{B0021} and \texttt{B0043} and extend them by the remaining statements of the paper;
\cref{app:lean} lists the declarations of each numbered statement.

\section{Preliminaries}\label{sec:prelim}

Throughout, $\KK$ is a field, $R$ is a commutative semiring, $\NN=\{0,1,2,\dots\}$,
$[N]=\{0,1,\dots,N-1\}$ for $N\in\NN$, and $\iv P\in\{0,1\}$ is the indicator of a statement $P$.
The four parties are labelled $0,1,2,3$.

\subsection{Tensors}

\begin{definition}[tensors, restriction, powers]\label{def:tensor}
Let $I$ be a finite set. A \emph{tensor with local index set $I$} over $R$ is a map
$T\colon I^4\to R$, identified with the element
$\sum_xT(x)\,\mathbf e_{x_0}\otimes\mathbf e_{x_1}\otimes\mathbf e_{x_2}\otimes\mathbf e_{x_3}$ of $(R^I)^{\otimes4}$. A tensor
with entries in $\NN$ is regarded as a tensor over $\KK$ through the canonical map $\NN\to\KK$.
\begin{enumerate}[label=(\roman*)]
\item For tensors $S$ on $I$ and $T$ on $J$ over $R$, $S$ \emph{restricts to} $T$, written $S\ge T$,
if there are maps $A_0,\dots,A_3\colon J\times I\to R$ with
\[
T(y)=\sum_{x\in I^4}\Bigl(\prod_{i=0}^3A_i(y_i,x_i)\Bigr)S(x)\qquad(y\in J^4),
\]
that is, $T=(A_0\otimes A_1\otimes A_2\otimes A_3)S$.
\item The \emph{tensor product} of $S$ on $I$ and $T$ on $J$ is the tensor $S\boxtimes T$ on
$I\times J$ given by $(S\boxtimes T)((x_i,y_i)_i)=S(x)T(y)$. The $m$-th \emph{tensor power} of $S$
is the tensor $S^{\otimes m}$ on $I^{[m]}$ given by
$S^{\otimes m}(x)=\prod_{k\in[m]}S\bigl(x_0(k),x_1(k),x_2(k),x_3(k)\bigr)$ for $x_i\in I^{[m]}$. For
$m=0$ it is the tensor with value $1$ on a one-point set. More generally, for tensors $S_k$ on $I$
with $k\in[m]$, the tensor $\boxtimes_{k\in[m]}S_k$ on $I^{[m]}$ is given by
$(\boxtimes_kS_k)(x)=\prod_{k\in[m]}S_k\bigl(x_0(k),x_1(k),x_2(k),x_3(k)\bigr)$.
\item For a permutation $\pi$ in the group $\Sym$ of permutations of $\{0,1,2,3\}$, the
\emph{relabelled} tensor $\pi\cdot S$ is given by
$(\pi\cdot S)(x_0,x_1,x_2,x_3)=S(x_{\pi(0)},x_{\pi(1)},x_{\pi(2)},x_{\pi(3)})$. Party $i$ of $S$
becomes party $\pi(i)$ of $\pi\cdot S$.
\item Tensors $S$ on $I$ and $S'$ on $I'$ are \emph{isomorphic}, written $S\cong S'$, if there is a
bijection $\iota\colon I\to I'$ with $S'(y)=S(\iota^{-1}(y_0),\dots,\iota^{-1}(y_3))$ for all $y$.
\item Let $F$ and $J$ be finite sets and $(B_\phi)_{\phi\in F}$ tensors on $J$. Their \emph{direct
sum} is the tensor on $F\times J$ given by
\[
\Bigl(\bigoplus_{\phi\in F}B_\phi\Bigr)\bigl((\phi_0,z_0),\dots,(\phi_3,z_3)\bigr)
=\iv{\phi_0=\phi_1=\phi_2=\phi_3}\,B_{\phi_0}(z_0,z_1,z_2,z_3).
\]
We call $F$ the set of \emph{flags} and the $B_\phi$ the \emph{blocks} of the direct sum.
\end{enumerate}
\end{definition}

\begin{definition}[groupings]\label{def:grouping}
A \emph{grouping} of the four parties into fewer groups is a map
$\chi\colon\{0,1,2,3\}\to\{0,1,2,3\}$ that is not injective, and its \emph{groups} are the fibres
$\chi^{-1}(\gamma)$. Tensors $S$ and $T$ on $I$ \emph{agree under $\chi$ up to a permutation of
each group's local basis} if for every $\gamma\in\{0,1,2,3\}$ there is a permutation
$\sigma_\gamma$ of $I^{\chi^{-1}(\gamma)}$ such that $T(x)=S(y)$ for all $x\in I^4$, where
$y\in I^4$ is defined by $y|_{\chi^{-1}(\gamma)}=\sigma_\gamma(x|_{\chi^{-1}(\gamma)})$ for every
$\gamma$.
\end{definition}

Equivalently, the tensors obtained from $S$ and $T$ by merging each group $\chi^{-1}(\gamma)$,
$\gamma\in\{0,1,2,3\}$, into one party with local index set $I^{\chi^{-1}(\gamma)}$ coincide after a
permutation of the local basis of each merged party. For an empty group the set
$I^{\chi^{-1}(\gamma)}$ has exactly one element.

\begin{definition}[conversion rate]\label{def:rate}
For tensors $S$ and $T$ over $\KK$ the \emph{conversion rate} is
\[
\rate_\KK(S,T)=\sup\Bigl\{\frac hm : m\ge1,\ h\ge0,\ S^{\otimes m}\ge T^{\otimes h}\Bigr\}
\in[0,\infty],
\]
with the supremum of the empty set equal to $0$.
\end{definition}

\begin{definition}[$p$-party tensors]\label{def:ptensor}
Let $p\in\NN$ and let $I$ be a finite set. A \emph{$p$-party tensor} with local index set $I$ over
$R$ is a map $X\colon I^{[p]}\to R$, where $I^{[p]}$ is the set of tuples $x=(x_k)_{k\in[p]}$ with
$x_k\in I$. Let $X$ be a $p$-party tensor on $I$ and $Y$ a $p$-party tensor on $J$ over $R$.
\begin{enumerate}[label=(\roman*)]
\item $X$ \emph{restricts to} $Y$, written $X\ge Y$, if there are maps $A_k\colon J\times I\to R$
for $k\in[p]$ with $Y(y)=\sum_{x\in I^{[p]}}\bigl(\prod_{k\in[p]}A_k(y_k,x_k)\bigr)X(x)$ for all
$y\in J^{[p]}$.
\item The $m$-th \emph{tensor power} of $X$ is the $p$-party tensor $X^{\otimes m}$ on $I^{[m]}$
given by $X^{\otimes m}(x)=\prod_{t\in[m]}X\bigl((x_k(t))_{k\in[p]}\bigr)$. The \emph{tensor
product} of $X$ and a $p$-party tensor $W$ on $L$ is the $p$-party tensor $X\boxtimes W$ on
$I\times L$ given by $(X\boxtimes W)(z)=X\bigl((z_k^{(1)})_k\bigr)\,W\bigl((z_k^{(2)})_k\bigr)$, where
$z_k=(z_k^{(1)},z_k^{(2)})$.
\item For parties $i,j\in[p]$, $X$ \emph{restricts to $Y$ after merging $i$ and $j$}, written
$X\ge_{ij}Y$, if there are maps $H\colon(J\times J)\times(I\times I)\to R$ and $A_k\colon J\times
I\to R$ for $k\in[p]$ with
\[
Y(y)=\sum_{x\in I^{[p]}}H\bigl((y_i,y_j),(x_i,x_j)\bigr)\Bigl(\prod_{k\in[p]\setminus\{i,j\}}
A_k(y_k,x_k)\Bigr)X(x)\qquad(y\in J^{[p]}).
\]
Here the parties $i$ and $j$ are acted on jointly by $H$, as one merged party with local index
sets $I\times I$ and $J\times J$.
\item If $R=\KK$ is a field, the \emph{$k$-th flattening} $\flt_k(X)$ is the
$I\times I^{[p]\setminus\{k\}}$ matrix with entry $X(x)$ at the row $x_k$ and the column
$(x_l)_{l\ne k}$, and $\rk\flt_k(X)$ is the \emph{$k$-th flattening rank} of $X$.
\item If $R=\KK$ is a field, the \emph{conversion rate} $\rate_\KK(X,Y)$ is defined by the formula
of \cref{def:rate}, with the restrictions $X^{\otimes m}\ge Y^{\otimes h}$ of (i).
\end{enumerate}
For $p=4$ and four-party tensors $S$ on $I$ and $T$ on $J$ over $R$, the restriction $S\ge T$ of (i)
holds if and only if $S\ge T$ in the sense of \cref{def:tensor}(i), the tensor powers of (ii) are
those of \cref{def:tensor}(ii), and for $R=\KK$ the conversion rate of (v) is that of
\cref{def:rate}.
\end{definition}

\begin{definition}[flattenings, slice rank, matrix multiplication]\label{def:ranks}
The following notions are used for the upper bounds.
\begin{enumerate}[label=(\roman*)]
\item The \emph{$i$-th flattening} of a tensor $T$ on $I$ over $\KK$ is the
$I\times I^{\{0,1,2,3\}\setminus\{i\}}$ matrix $\flt_i(T)$ with entries $T(x)$, whose row index is
$x_i$ and whose column index is $(x_{i'})_{i'\ne i}$. Its rank $\rk\flt_i(T)$ is the \emph{$i$-th
flattening rank}.
\item A three-party tensor $U\colon\mathcal X_1\times\mathcal X_2\times\mathcal X_3\to\KK$ on finite sets $\mathcal X_1,\mathcal X_2,\mathcal X_3$ has
\emph{slice rank at most $\delta$} if there are finite sets $K_1,K_2,K_3$ with
$|K_1|+|K_2|+|K_3|\le\delta$ and functions $\theta_k\colon\mathcal X_1\to\KK$,
$\zeta_k\colon\mathcal X_2\times\mathcal X_3\to\KK$, and similarly $\theta'_k,\zeta'_k$ and
$\theta''_k,\zeta''_k$ on the corresponding sets, such that
\[
U(x,y,z)=\sum_{k\in K_1}\theta_k(x)\zeta_k(y,z)+\sum_{k\in K_2}\theta'_k(y)\zeta'_k(x,z)
+\sum_{k\in K_3}\theta''_k(z)\zeta''_k(x,y).
\]
The \emph{slice rank} $\slrk(U)$ is the least such $\delta$.
\item For $q\ge1$ the \emph{matrix multiplication tensor} $\MaMu q$ is the three-party tensor on
$[q]^2$ given by
\[
\MaMu q\bigl((i_1,i_2),(j_1,j_2),(k_1,k_2)\bigr)=\iv{i_2=j_1}\,\iv{j_2=k_2}\,\iv{i_1=k_1}.
\]
The \emph{padded matrix multiplication tensor} is the four-party tensor $\Pad_q$ on $[q]^2$ given by
$\Pad_q(x)=\iv{x_0=(0,0)}\,\MaMu q(x_1,x_2,x_3)$, which is $\MaMu q$ on the parties $1,2,3$ with a
trivial party $0$.
\end{enumerate}
\end{definition}

\subsection{Multigraphs on the four parties}

\begin{definition}[multigraphs]\label{def:graph}
Let $\pairs=\{01,02,03,12,13,23\}$ be the set of unordered pairs of parties, where $uw$ stands for
$\{u,w\}$. A \emph{multigraph} is a map $g\colon\pairs\to\NN$, and $g(\eta)$ is the multiplicity of
the edge $\eta$. Multigraphs are added pointwise, multiples such as $2g$ and $3g$ denote sums of copies of
$g$, and $0$ is the empty multigraph.
\begin{enumerate}[label=(\roman*)]
\item The \emph{degree} of a party $v$ is $\deg_v(g)=\sum_{\eta\ni v}g(\eta)$, and for a party $i$ we
put $\lambda_i(g)=\sum_{v\ne i}\deg_v(g)$. Explicitly,
\begin{align*}
\lambda_0(g)&=g(01)+g(02)+g(03)+2g(12)+2g(13)+2g(23),\\
\lambda_1(g)&=g(01)+2g(02)+2g(03)+g(12)+g(13)+2g(23).
\end{align*}
Each edge has an endpoint different from $i$, so $g(\eta)\le\lambda_i(g)$ for every edge $\eta$ and
every party $i$.
\item For $n\in\NN$ and a party $v$, the \emph{triangle} $\Tri nv$ has multiplicity $n$ on the three
edges that do not contain $v$ and multiplicity $0$ on the others. The multigraph $\Anc n$ has
$\Anc n(01)=2n$, $\Anc n(02)=n$ and multiplicity $0$ on the other edges, so that $\deg_0(\Anc n)=3n$.
\item For $\pi\in\Sym$ the multigraph $\pi\cdot g$ is given by $(\pi\cdot g)(\pi(u)\pi(w))=g(uw)$.
Then $\deg_v(\pi\cdot g)=\deg_{\pi^{-1}(v)}(g)$ and $\pi\cdot\Tri nv=\Tri n{\pi(v)}$.
\item For distinct parties $u$ and $w$ let $v$ and $v'$ be the two other parties. The
\emph{quotient} $g/uw$ is the multigraph on the three vertices $u,v,v'$, obtained by identifying
$w$ with $u$ and deleting the edges $uw$, with
\[
(g/uw)(uv)=g(uv)+g(wv),\qquad(g/uw)(uv')=g(uv')+g(wv'),\qquad(g/uw)(vv')=g(vv').
\]
\end{enumerate}
\end{definition}

\begin{definition}[multisets of multigraphs]\label{def:multiset}
All multisets are finite. For multisets $L$ and $L'$ of multigraphs, $L+L'$ is their sum, in which
multiplicities add, $4\cdot\{g\}$ is the multiset that contains $g$ with multiplicity four, and
$L\le L'$ means that every multigraph has multiplicity in $L$ at most its multiplicity in $L'$. The
multiset $L\mink L'=\{g+g':g\in L,\ g'\in L'\}$ is counted with multiplicity, so that it has
$|L|\cdot|L'|$ elements. The operation $\mink$ is commutative and associative, it distributes over
$+$, and $L_1\le L'_1$ and $L_2\le L'_2$ imply $L_1\mink L_2\le L'_1\mink L'_2$. Two multisets $L$
and $L'$ are \emph{merge-equivalent} if for every pair $uw$ of distinct parties the multisets
$\{g/uw:g\in L\}$ and $\{g/uw:g\in L'\}$ coincide.
\end{definition}

\section{The construction}\label{sec:construction}

\subsection{Row tensors and list tensors}

Fix an integer $s\ge1$, the \emph{level}, and put $\Sigma=\ZZ/s\ZZ\times\ZZ/s\ZZ$, so that
$r:=|\Sigma|=s^2$, with zero element $0=(0,0)$. Let $\beta\colon\Sigma\to\{0,1\}$ be given by
$\beta(\xi_1,\xi_2)=\iv{\xi_2=0}$, so that $\beta(0)=1$, and let
$\upsilon=\sum_{\xi\in\ZZ/s\ZZ}\mathbf e_{(\xi,0)}\in\NN^\Sigma$ be the vector with entries $\beta$. Let
$\Lbl=\pairs\cup\{\ast\}$ be the set of \emph{labels}, consisting of the edges and the empty label.

\begin{definition}[row tensors]\label{def:row}
For $t\in\Lbl$ define the tensor $\kappa_t$ on $\Sigma$ by
\[
\kappa_\ast(y)=\prod_{i=0}^3\beta(y_i),\qquad
\kappa_{uw}(y)=\iv{y_u=y_w}\prod_{i\notin\{u,w\}}\beta(y_i).
\]
For a finite set $\Rows$ of \emph{rows} and a \emph{labelling} $\ell\colon\Rows\to\Lbl$, the
\emph{row tensor} $\RT\ell$ on $\Sigma^\Rows$ is given by
\[
\RT\ell(y)=\prod_{\rho\in\Rows}\kappa_{\ell(\rho)}\bigl(y_0(\rho),y_1(\rho),y_2(\rho),y_3(\rho)\bigr).
\]
For a party $i$ put $\deg_\ell(i)=|\{\rho\in\Rows:\ell(\rho)\in\pairs,\ i\in\ell(\rho)\}|$.
\end{definition}

Thus $\kappa_\ast=\upsilon\otimes\upsilon\otimes\upsilon\otimes\upsilon$, and $\kappa_{uw}$ is the
identity matrix $\sum_{\xi\in\Sigma}\mathbf e_\xi\otimes\mathbf e_\xi$ between the parties $u$ and $w$, tensored
with $\upsilon$ at the two other parties. The row tensor $\RT\ell$ is the tensor product of the
tensors $\kappa_{\ell(\rho)}$ over all rows.

\begin{definition}[blocks and list tensors]\label{def:list}
Fix $D\in\NN$ and the row set $\Rows_D=\pairs\times[D]$. For a multigraph $g$ with $g(\eta)\le D$ for
all edges $\eta$, let $\ell_g(\eta,k)=\eta$ if $k<g(\eta)$ and $\ell_g(\eta,k)=\ast$ otherwise, and
let $B_g=\RT{\ell_g}$, a tensor on $\Sigma^{\Rows_D}$ with entries in $\{0,1\}$. For a list
$L=(g_0,\dots,g_{N-1})$ of such multigraphs, the \emph{list tensor} is
\[
\LT L=\bigoplus_{k\in[N]}B_{g_k},\qquad\text{a tensor on }[N]\times\Sigma^{\pairs\times[D]}.
\]
\end{definition}

For a block, $\deg_{\ell_g}(i)=\deg_i(g)$.
The list tensor depends on $s$ and $D$, which will be clear from the context. Lists that enumerate
the same multiset in different orders give isomorphic list tensors, by a permutation of the flags.

\subsection{The polynomial}

Let $\ZZ[a,b,c,d,e,f]$ be the polynomial ring whose variables correspond to the edges by
\[
a\leftrightarrow01,\quad b\leftrightarrow02,\quad c\leftrightarrow03,\quad
d\leftrightarrow12,\quad e\leftrightarrow13,\quad f\leftrightarrow23.
\]
A multigraph $g$ corresponds to the monomial
$\Mon g=a^{g(01)}b^{g(02)}c^{g(03)}d^{g(12)}e^{g(13)}f^{g(23)}$, and a multiset $L$ to the
polynomial $\Mon L=\sum_{g\in L}\Mon g$. Then $\Mon{L+L'}=\Mon L+\Mon{L'}$ and
$\Mon{L\mink L'}=\Mon L\,\Mon{L'}$.

\begin{definition}[the polynomial $\Phi_n$]\label{def:phi}
For $n\ge1$ and a variable $z$ put $\geo zn=\sum_{k=0}^{n-1}z^k$, and define
\begin{align*}
W_n&=\sum_{k=1}^nk\,a^{k-1},\qquad V_n=\sum_{k+k'\le n-2}a^kf^{k'},\qquad
\alpha=b+c-d-e,\\
\alpha_n&=b^n+c^n-d^n-e^n,\qquad H=a\,\alpha-(bc-de),\\
C_n&=(a-d)c^n\geo en+(a-e)b^n\geo dn+(b-a)e^n\geo cn+(c-a)d^n\geo bn,\\
M_n&=C_n-\geo an\,\alpha-(W_n-V_n)H,\\
\Phi_n&=(bc)^n-(de)^n+(f^n-1)\,\alpha_n+(f-1)\,\geo an\,M_n.
\end{align*}
\end{definition}

\begin{definition}[the lists $L^+_n$ and $L^-_n$]\label{def:lists}
For $n\ge2$ let $L^+_n$ and $L^-_n$ be the multisets of multigraphs that contain a multigraph $g$
with multiplicity equal to the coefficient of $\Mon g$ in $\Phi_n$ if this coefficient is positive,
respectively equal to minus this coefficient if it is negative, and that contain no other
multigraphs. Thus $\Mon{L^+_n}-\Mon{L^-_n}=\Phi_n$, and $L^+_n$ and $L^-_n$ have no common member.
\end{definition}

\Cref{lem:balanced} shows that $\{\Tri n0\}+L^+_n$ and $\{\Tri n1\}+L^-_n$ are merge-equivalent and
that every $g\in L^+_n+L^-_n$ satisfies $\lambda_0(g)\le4n+1$, $\lambda_1(g)\le4n+1$ and
$\deg_v(g)\le2n$ for every party $v$.

\subsection{The pair of lists and the tensors}

\begin{definition}[the pair]\label{def:pair}
For a multigraph $g$ put $\Spare(g)=\{2g\}+4\cdot\{g\}+4\cdot\{0\}$, a multiset with nine
elements. For $j\ge1$ let $n'=3j$ and
\begin{align*}
Z_j&=\Spare(\Tri j0)+\Spare(\Tri j1),\\
Y_j&=L^+_{n'}+L^-_{n'}+Z_j+\{\Tri{n'}2,\Tri{n'}3,\Anc{n'}\},\\
P_j&=\{\Tri{n'}0\}+L^+_{n'}+Z_j+Y_j,\qquad Q_j=\{\Tri{n'}1\}+L^-_{n'}+Z_j+Y_j.
\end{align*}
\end{definition}

Since $|L^+_{n'}|=|L^-_{n'}|$ (\cref{lem:card}), the multisets $P_j$ and $Q_j$ both have $3|L^+_{n'}|+40$
elements.

\begin{definition}[the tensors]\label{def:tensors}
Let $j\ge1$, $n'=3j$ and $N=|P_j|=|Q_j|$, and fix enumerations $P_j=(g_0,\dots,g_{N-1})$ and
$Q_j=(g'_0,\dots,g'_{N-1})$. Put
\[
D=4n'+1=12j+1,\qquad s=(N+1)^2,\qquad r=s^2=(N+1)^4,
\]
and let $S_j=\LT{P_j}$ and $T_j=\LT{Q_j}$, both on the local index set
$I=[N]\times\Sigma^{\pairs\times[D]}$ with $\Sigma=(\ZZ/s\ZZ)^2$.
\end{definition}

Every edge multiplicity of every multigraph in $P_j$ or $Q_j$ is at most $D$ (\cref{lem:admbasic}),
so the
tensors are well defined, and $|I|=N\,r^{6D}$.
 The tensor $S_j$ is the direct sum, over the members
$g$ of $P_j$, of the blocks $B_g$. Each block $B_g$ is the tensor product of one copy of the
identity matrix on $\Sigma$ between the endpoints of each edge $\eta$ for each unit of $g(\eta)$, and of
$6D-\sum_\eta g(\eta)$ factors $\upsilon^{\otimes4}$, with $\upsilon$ at the two other parties of each
edge factor. The tensor $T_j$ is built in the same way from $Q_j$. The members of $P_j$ and $Q_j$ are of
four kinds, namely the triangles $\Tri{n'}v$, $\Tri jv$ and $\Tri{2j}v$, the empty multigraph, the
multigraph $\Anc{n'}$, and the members of $L^+_{n'}$ and $L^-_{n'}$, which come from the monomials of
$\Phi_{n'}$.

\section{Restrictions, direct sums and powers}\label{sec:restrict}

\subsection{Basic properties of restriction}

\begin{lemma}[coordinate restrictions]\label{lem:coord}
Let $S$ be a tensor on $I$ and $T$ a tensor on $J$ over $R$. If there are maps $\psi_i\colon J\to I$
and $\omega_i\colon J\to R$ with
$T(y)=\bigl(\prod_i\omega_i(y_i)\bigr)S(\psi_0(y_0),\dots,\psi_3(y_3))$ for all $y\in J^4$, then
$S\ge T$. In particular, isomorphic tensors restrict to each other.
\end{lemma}

\begin{proof}
Take $A_i(y,x)=\omega_i(y)\iv{x=\psi_i(y)}$. Then the sum $\sum_x\prod_iA_i(y_i,x_i)S(x)$ has at
most one nonzero term, namely the term with $x=(\psi_i(y_i))_i$, and this term equals $T(y)$. For an isomorphism given by $\iota$ use
$\psi_i=\iota^{-1}$, and $\psi_i=\iota$ for the converse, with $\omega_i=1$.
\end{proof}

\begin{lemma}\label{lem:resbasic}
Restriction is transitive. If $S\ge T$, then $\pi\cdot S\ge\pi\cdot T$ for every $\pi\in\Sym$. If
$S\ge T$ holds over $\NN$, then it holds over every field after the canonical map $\NN\to\KK$.
Relabelling commutes with tensor powers, that is, $\pi\cdot(S^{\otimes m})=(\pi\cdot S)^{\otimes m}$.
\end{lemma}

\begin{proof}
Suppose that $T=(\bigotimes_iA_i)S$ and $U=(\bigotimes_iA'_i)T$. Then
$U=(\bigotimes_iA'_iA_i)S$, which written out reads
$U(z)=\sum_x\prod_i\bigl(\sum_yA'_i(z_i,y)A_i(y,x_i)\bigr)S(x)$. For relabelling,
$(\pi\cdot T)(y)=\sum_x\prod_iA_i(y_{\pi(i)},x_i)S(x)$, and the substitution $x=x'\circ\pi$ gives
$(\pi\cdot T)(y)=\sum_{x'}\prod_iA_{\pi^{-1}(i)}(y_i,x'_i)\,(\pi\cdot S)(x')$. The canonical map
$\NN\to\KK$ is a homomorphism of semirings. The last identity is immediate from the definitions.
\end{proof}

\begin{lemma}[direct sums]\label{lem:dsum}
Let $(B_\phi)_{\phi\in F}$ be tensors on $J$ and $(B'_\phi)_{\phi\in F'}$ tensors on $J'$.
\begin{enumerate}[label=(\roman*)]
\item The direct sum $\bigoplus_\phi B_\phi$ restricts to $B_{\phi_0}$ for every $\phi_0\in F$.
\item If $\epsilon\colon F'\to F$ is injective and $B_{\epsilon(\phi)}\ge B'_\phi$ for every
$\phi\in F'$, then $\bigoplus_{\phi\in F}B_\phi\ge\bigoplus_{\phi\in F'}B'_\phi$.
\item For every $\pi\in\Sym$, $\pi\cdot\bigoplus_\phi B_\phi=\bigoplus_\phi\pi\cdot B_\phi$.
\item The tensor power $\bigl(\bigoplus_{\phi\in F}B_\phi\bigr)^{\otimes m}$ is isomorphic to
$\bigoplus_{\phi\in F^{[m]}}\boxtimes_{k\in[m]}B_{\phi(k)}$, through the bijection
$(F\times J)^{[m]}\to F^{[m]}\times J^{[m]}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) is \cref{lem:coord} with $\psi_i(z)=(\phi_0,z)$. For (ii) write
$B'_\phi=(\bigotimes_iA^\phi_i)B_{\epsilon(\phi)}$ and define
$A_i((\phi',y),(\phi,x))=\iv{\phi=\epsilon(\phi')}A^{\phi'}_i(y,x)$. For $y=((\phi_i,y_i))_i$ the
sum $\sum_x\prod_iA_i(y_i,x_i)\,(\bigoplus B)(x)$ equals
$\sum_z\prod_iA^{\phi_i}_i(y_i,z_i)\,(\bigoplus B)((\epsilon(\phi_i),z_i)_i)$. If all $\phi_i$ equal
some $\phi$, this is $\sum_z\prod_iA^\phi_i(y_i,z_i)B_{\epsilon(\phi)}(z)=B'_\phi((y_i)_i)$,
the value of the block at the unflagged tuple, which is $(\bigoplus B')(y)$. Otherwise the
flags $\epsilon(\phi_i)$ are not all equal, because $\epsilon$ is injective, so every term vanishes,
and $(\bigoplus B')(y)=0$ as well. Part (iii) holds because the condition
$\phi_0=\phi_1=\phi_2=\phi_3$ is invariant under permutations of the parties. For (iv), with
$\phi_i\in F^{[m]}$,
\[
\prod_k\iv{\phi_0(k)=\dots=\phi_3(k)}\,B_{\phi_0(k)}(z(k))
=\iv{\phi_0=\dots=\phi_3}\prod_kB_{\phi_0(k)}(z(k)).\qedhere
\]
\end{proof}

\begin{lemma}[rates from restrictions]\label{lem:ratebounds}
Let $S$ and $T$ be tensors over $\KK$. If $S^{\otimes m}\ge T^{\otimes h}$ with $m\ge1$, then
$\rate_\KK(S,T)\ge h/m$. If $p_1>0$ and $p_2$ are natural numbers such that $p_1h\le p_2m$ whenever
$S^{\otimes m}\ge T^{\otimes h}$, then $\rate_\KK(S,T)\le p_2/p_1$.
\end{lemma}

\begin{proof}
The first claim holds by the definition of the supremum. For the second, every admissible pair
$(m,h)$ with $m\ge1$ satisfies $h/m\le p_2/p_1$.
\end{proof}

\subsection{Row tensors and their powers}

\begin{lemma}\label{lem:rowalg}
Let $\ell\colon\Rows\to\Lbl$ and $\pi\in\Sym$, and let $\pi$ act on $\Lbl$ by
$\pi(uw)=\pi(u)\pi(w)$ and $\pi(\ast)=\ast$.
\begin{enumerate}[label=(\roman*)]
\item For every label $t$, $\kappa_t(y_{\pi(0)},\dots,y_{\pi(3)})=\kappa_{\pi(t)}(y)$, hence
$\pi\cdot\RT\ell=\RT{\pi\circ\ell}$.
\item For labellings $\ell_k\colon\Rows\to\Lbl$ of a common row set $\Rows$, with $k\in[m]$, the
tensor product $\boxtimes_k\RT{\ell_k}$ is isomorphic to $\RT{\ell'}$, where $\ell'$ is the
labelling of $[m]\times\Rows$ given by $\ell'(k,\rho)=\ell_k(\rho)$, through the bijection
$(\Sigma^{\Rows})^{[m]}\to\Sigma^{[m]\times\Rows}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) and $t=\ast$, the product $\prod_i\beta(y_{\pi(i)})$ is a reordering of $\prod_i\beta(y_i)$.
For $t=uw$,
\[
\iv{y_{\pi(u)}=y_{\pi(w)}}\prod_{i\notin\{u,w\}}\beta(y_{\pi(i)})
=\iv{y_{\pi(u)}=y_{\pi(w)}}\prod_{i'\notin\{\pi(u),\pi(w)\}}\beta(y_{i'})=\kappa_{\pi(u)\pi(w)}(y).
\]
Applying this row by row gives $\pi\cdot\RT\ell=\RT{\pi\circ\ell}$. For (ii), both sides are the
product of $\kappa_{\ell'(\rho)}$ over all rows.
\end{proof}

\begin{lemma}[powers of list tensors]\label{lem:powerform}
Let $L=(g_0,\dots,g_{N-1})$ with edge multiplicities $g_k(\eta)\le D$ for all $k$ and $\eta$, let $\pi\in\Sym$ and
$m\in\NN$. Then
\[
(\pi\cdot\LT L)^{\otimes m}\cong\bigoplus_{\phi\in[N]^{[m]}}\RT{\ell^\pi_\phi},\qquad
\ell^\pi_\phi\colon[m]\times\pairs\times[D]\to\Lbl,\quad
\ell^\pi_\phi(k,\eta,k')=\pi\bigl(\ell_{g_{\phi(k)}}(\eta,k')\bigr).
\]
The labelling $\ell^\pi_\phi$ has exactly $\sum_k(\pi\cdot g_{\phi(k)})(\eta)$ rows labelled
$\eta\in\pairs$ and exactly $6Dm-\sum_k\sum_\eta g_{\phi(k)}(\eta)$ rows labelled $\ast$, and
$\deg_{\ell^\pi_\phi}(v)=\sum_k\deg_{\pi^{-1}(v)}(g_{\phi(k)})$ for every party $v$.
\end{lemma}

\begin{proof}
By \cref{lem:dsum}(iii) and \cref{lem:rowalg}(i), $\pi\cdot\LT L=\bigoplus_k\RT{\pi\circ\ell_{g_k}}$.
By \cref{lem:dsum}(iv) its $m$-th power is isomorphic to
$\bigoplus_\phi\boxtimes_k\RT{\pi\circ\ell_{g_{\phi(k)}}}$, and by \cref{lem:rowalg}(ii) each
summand is isomorphic to $\RT{\ell^\pi_\phi}$. The bijections of local index sets are the same for
the four parties and combine into one isomorphism. In $\ell_g$ the rows labelled $\eta$ are the rows
$(\eta,k')$ with $k'<g(\eta)$, so there are $g(\eta)$ of them, and $6D-\sum_\eta g(\eta)$ rows are
labelled $\ast$. After $\pi$ is applied, the rows labelled $\eta$ are those that were labelled
$\pi^{-1}(\eta)$, and their number is $g(\pi^{-1}(\eta))=(\pi\cdot g)(\eta)$. Summing over $k$
gives the counts, and
$\deg_{\ell^\pi_\phi}(v)=\sum_k\deg_v(\pi\cdot g_{\phi(k)})=\sum_k\deg_{\pi^{-1}(v)}(g_{\phi(k)})$.
\end{proof}

\begin{lemma}[dropping trivial rows]\label{lem:drop}
Let $\ell\colon\Rows\to\Lbl$ and $\ell'\colon\Rows'\to\Lbl$ have the same number of rows labelled
$\eta$ for every $\eta\in\pairs$, and suppose that $|\ell'^{-1}(\ast)|\le|\ell^{-1}(\ast)|$. Then
$\RT\ell\ge\RT{\ell'}$ over every commutative semiring.
\end{lemma}

\begin{proof}
For each label $t$ choose an injection $\ell'^{-1}(t)\to\ell^{-1}(t)$. Together they form an
injection $\epsilon\colon\Rows'\to\Rows$ with $\ell\circ\epsilon=\ell'$. If $\ell(\rho)=\eta\in\pairs$,
then $\rho$ lies in the image of $\epsilon$, because the injection
$\ell'^{-1}(\eta)\to\ell^{-1}(\eta)$ is between sets of equal size. So every row outside the image is
labelled $\ast$. For $z\in\Sigma^{\Rows'}$ let $\hat z\in\Sigma^\Rows$ take the value $z(\rho')$ at
$\epsilon(\rho')$ and the value $0$ elsewhere. Since $\beta(0)=1$,
\[
\RT\ell(\hat z_0,\dots,\hat z_3)=\prod_{\rho'\in\Rows'}\kappa_{\ell'(\rho')}\bigl(z_0(\rho'),\dots,z_3(\rho')\bigr)
\cdot\prod_{\rho\notin\epsilon(\Rows')}\kappa_\ast(0,0,0,0)=\RT{\ell'}(z),
\]
and \cref{lem:coord} gives $\RT\ell\ge\RT{\ell'}$.
\end{proof}

\section{Agreement under groupings}\label{sec:merge}

For distinct parties $u$ and $w$ define $\mu_{uw}\colon\Lbl\to\Lbl$ by $\mu_{uw}(\ast)=\ast$,
$\mu_{uw}(uw)=\ast$, $\mu_{uw}(wv)=uv$ for $v\notin\{u,w\}$, and $\mu_{uw}(\eta)=\eta$ for every other
edge $\eta$. For a multigraph $g$ and an edge $\eta'$ of the quotient,
$(g/uw)(\eta')=\sum_{\eta\in\pairs:\,\mu_{uw}(\eta)=\eta'}g(\eta)$.

\begin{definition}[equivalence for a pair of parties]\label{def:pairequiv}
Let $u$ and $w$ be distinct parties. Tensors $S$ and $T$ on $I$ are \emph{$uw$-equivalent} if there
are a permutation $\sigma_{uw}$ of $I\times I$ and permutations $\tau_i$ of $I$, for
$i\notin\{u,w\}$, such that $T(x)=S(x')$ for all $x\in I^4$, where
$(x'_u,x'_w)=\sigma_{uw}(x_u,x_w)$ and $x'_i=\tau_i(x_i)$ for $i\notin\{u,w\}$.
\end{definition}

\begin{lemma}\label{lem:pairgroup}
Every grouping $\chi$ satisfies $\chi(u)=\chi(w)$ for some distinct parties $u$ and $w$. If $S$ and
$T$ are $uw$-equivalent and $\chi$ is a grouping with $\chi(u)=\chi(w)$, then $S$ and $T$ agree under
$\chi$ up to a permutation of each group's local basis.
\end{lemma}

\begin{proof}
The first claim holds because $\chi$ is not injective. For the group $\chi^{-1}(\gamma_0)$ with
$\gamma_0=\chi(u)$, let $\sigma_{\gamma_0}$ act on $I^{\chi^{-1}(\gamma_0)}$ by $\sigma_{uw}$ on the coordinates $u$
and $w$ and by $\tau_i$ on every other coordinate $i$ of the group. For every other $\gamma$ let
$\sigma_\gamma$ act by $\tau_i$ on each coordinate $i\in\chi^{-1}(\gamma)$. Then the tuple $y$ of
\cref{def:grouping} equals the tuple $x'$ of \cref{def:pairequiv}, so $T(x)=S(y)$.
\end{proof}

\begin{lemma}[merging rows]\label{lem:rowmerge}
Let $\ell,\ell'\colon\Rows\to\Lbl$ and let $u$ and $w$ be distinct parties. If
$|\{\rho:\mu_{uw}(\ell(\rho))=t\}|=|\{\rho:\mu_{uw}(\ell'(\rho))=t\}|$ for every $t\in\Lbl$, then
$\RT\ell$ and $\RT{\ell'}$ are $uw$-equivalent.
\end{lemma}

\begin{proof}
Since the fibres of $\mu_{uw}\circ\ell$ and $\mu_{uw}\circ\ell'$ have equal sizes, there is a
bijection $\varpi$ of $\Rows$ with $\mu_{uw}(\ell(\varpi\rho))=\mu_{uw}(\ell'(\rho))$ for every row
$\rho$. Fix $\rho$ and put $t=\ell(\varpi\rho)$ and $t'=\ell'(\rho)$. If the common value of
$\mu_{uw}(t)$ and $\mu_{uw}(t')$ is $\ast$, then $t,t'\in\{\ast,uw\}$. If it is $uv$ with
$v\notin\{u,w\}$, then $t,t'\in\{uv,wv\}$, and if it is an edge $vv'$ disjoint from $\{u,w\}$, then
$t=t'=vv'$. So one of four cases occurs. Either $t'=t$, or $t'$ is obtained from $t$ by exchanging
$u$ and $w$, or $t=\ast$ and $t'=uw$, or $t=uw$ and $t'=\ast$. In each case we give a permutation
$\varphi_\rho$ of $\Sigma\times\Sigma$ such that $\kappa_{t'}(z)=\kappa_t(z')$ for all
$z\in\Sigma^4$, where $z'$ agrees with $z$ except that $(z'_u,z'_w)=\varphi_\rho(z_u,z_w)$.
\begin{itemize}
\item If $t'=t$, then $\varphi_\rho$ is the identity.
\item If $t'$ is $t$ with $u$ and $w$ exchanged, let $\varphi_\rho(\xi,\xi')=(\xi',\xi)$. Then $z'$
is $z$ composed with the transposition of $u$ and $w$, and \cref{lem:rowalg}(i) gives
$\kappa_t(z')=\kappa_{t'}(z)$.
\item If $t=\ast$ and $t'=uw$, let
$\varphi_\rho((\xi_1,\xi_2),(\xi'_1,\xi'_2))=((\xi_1,\xi'_1-\xi_1),(\xi_2,\xi'_2-\xi_2))$, a
permutation of $\Sigma\times\Sigma$, since $\xi'_1$ and $\xi'_2$ are determined by $\xi_1$, $\xi_2$,
$\xi'_1-\xi_1$ and $\xi'_2-\xi_2$. Write
$o(z)=\prod_{i\notin\{u,w\}}\beta(z_i)$. For $z_u=(\xi_1,\xi_2)$ and $z_w=(\xi'_1,\xi'_2)$,
\[
\kappa_\ast(z')=\beta(\xi_1,\xi'_1-\xi_1)\,\beta(\xi_2,\xi'_2-\xi_2)\,o(z)
=\iv{\xi'_1=\xi_1}\,\iv{\xi'_2=\xi_2}\,o(z)=\iv{z_u=z_w}\,o(z)=\kappa_{uw}(z).
\]
\item If $t=uw$ and $t'=\ast$, then $\varphi_\rho$ is the inverse of the previous permutation. With
$(z'_u,z'_w)=\varphi_\rho(z_u,z_w)$, the previous computation applied to $z'$ gives
$\iv{z'_u=z'_w}=\beta(z_u)\beta(z_w)$, so $\kappa_{uw}(z')=\kappa_\ast(z)$.
\end{itemize}
Define $\sigma_{uw}$ on $\Sigma^\Rows\times\Sigma^\Rows$ by letting the pair of values of
$\sigma_{uw}(x_u,x_w)$ at the row $\varpi\rho$ be $\varphi_\rho(x_u(\rho),x_w(\rho))$, and put
$\tau_i(x_i)=x_i\circ\varpi^{-1}$. For $x'$ as in \cref{def:pairequiv}, reindexing the product by
$\varpi$ gives
\[
\RT\ell(x')=\prod_\rho\kappa_{\ell(\varpi\rho)}\bigl(x'(\varpi\rho)\bigr)
=\prod_\rho\kappa_{\ell'(\rho)}\bigl(x(\rho)\bigr)=\RT{\ell'}(x),
\]
where $x(\rho)$ denotes $(x_0(\rho),\dots,x_3(\rho))$.
\end{proof}

\begin{lemma}\label{lem:blockmerge}
Let $g$ and $g'$ be multigraphs with all edge multiplicities at most $D$, and let $u$ and $w$ be distinct
parties. If $g/uw=g'/uw$, then $B_g$ and $B_{g'}$ are $uw$-equivalent.
\end{lemma}

\begin{proof}
For an edge $\eta'$ of the quotient, the number of rows $\rho$ with $\mu_{uw}(\ell_g(\rho))=\eta'$ is
$\sum_{\eta:\mu_{uw}(\eta)=\eta'}g(\eta)=(g/uw)(\eta')$. No other edge is a value of
$\mu_{uw}\circ\ell_g$, and the number of rows mapped to $\ast$ is $6D$ minus the sum of the other
counts. All counts depend only on $g/uw$, so \cref{lem:rowmerge} applies.
\end{proof}

\begin{lemma}\label{lem:dsummerge}
Let $(B_\phi)_{\phi\in F}$ and $(B'_\phi)_{\phi\in F}$ be tensors on $J$, let $\varpi$ be a
permutation of $F$, and suppose that $B_\phi$ and $B'_{\varpi(\phi)}$ are $uw$-equivalent for every
$\phi$. Then $\bigoplus_\phi B_\phi$ and $\bigoplus_\phi B'_\phi$ are $uw$-equivalent.
\end{lemma}

\begin{proof}
Let the permutations $\sigma^\phi_{uw}$ and $\tau^\phi_i$ realise $B'_{\varpi(\phi)}(z)=B_\phi(z')$.
Define $\sigma_{uw}$ on $(F\times J)^2$ by
$\sigma_{uw}((\phi,z),(\psi,\hat z))=((\varpi^{-1}\phi,\bar z),(\varpi^{-1}\psi,\bar z'))$, where
$(\bar z,\bar z')=\sigma^{\varpi^{-1}\phi}_{uw}(z,\hat z)$ if $\phi=\psi$ and $(\bar z,\bar z')=(z,\hat z)$
otherwise, and put $\tau_i(\phi,z)=(\varpi^{-1}\phi,\tau^{\varpi^{-1}\phi}_i(z))$. Both are
permutations. If all flags of $x=((\phi_i,z_i))_i$ equal $\phi$, then all flags of $x'$ equal
$\varpi^{-1}\phi$, and
$(\bigoplus B)(x')=B_{\varpi^{-1}\phi}(z')=B'_\phi(z)=(\bigoplus B')(x)$. Otherwise the flags
$\varpi^{-1}\phi_i$ of $x'$ are not all equal, and both sides vanish.
\end{proof}

\begin{proposition}[agreement of list tensors]\label{prop:merge}
Let $L=(g_k)_{k\in[N]}$ and $L'=(g'_k)_{k\in[N]}$ be lists of multigraphs with all edge multiplicities at most $D$ whose
multisets are merge-equivalent. Then for every grouping $\chi$ the tensors $\LT L$ and $\LT{L'}$
agree under $\chi$ up to a permutation of each group's local basis.
\end{proposition}

\begin{proof}
Choose distinct parties $u$ and $w$ with $\chi(u)=\chi(w)$ (\cref{lem:pairgroup}). The multisets
$\{g_k/uw\}$ and $\{g'_k/uw\}$ coincide, so matching equal values fibre by fibre gives a permutation
$\varpi$ of $[N]$ with $g'_{\varpi(k)}/uw=g_k/uw$ for every $k$. \Cref{lem:blockmerge},
\cref{lem:dsummerge} and \cref{lem:pairgroup} conclude.
\end{proof}

\section{The polynomial identity and admissible pairs}\label{sec:identity}

\subsection{Merge-equivalence as six substitutions}

For distinct parties $u$ and $w$, the quotient on the vertices $u,v,v'$ has three edges, and we
give its polynomial ring the variables $\mathsf y_1,\mathsf y_2,\mathsf y_3$ for these edges in the order fixed below. Let
$\Psi_{uw}$ be the ring homomorphism from $\ZZ[a,b,c,d,e,f]$ to $\ZZ[\mathsf y_1,\mathsf y_2,\mathsf y_3]$ that sends the
variable of $uw$ to $1$, the variable of $wv$ to the variable of $uv$ for each $v\notin\{u,w\}$, and
every other variable to the variable of the same edge. Then $\Psi_{uw}(\Mon g)$ is the monomial of
$g/uw$, so two multisets $L$ and $L'$ are merge-equivalent if and only if
$\Psi_{uw}(\Mon L)=\Psi_{uw}(\Mon{L'})$ for all six pairs $uw$, because distinct monomials are
linearly independent. Explicitly, $\Psi_{uw}$ sends $(a,b,c,d,e,f)$ to
\begin{equation}\label{eq:subs}
\begin{array}{lll}
01\colon(1,\mathsf y_1,\mathsf y_2,\mathsf y_1,\mathsf y_2,\mathsf y_3), & 02\colon(\mathsf y_1,1,\mathsf y_3,\mathsf y_1,\mathsf y_2,\mathsf y_3), & 03\colon(\mathsf y_1,\mathsf y_3,1,\mathsf y_2,\mathsf y_1,\mathsf y_3),\\
12\colon(\mathsf y_1,\mathsf y_1,\mathsf y_2,1,\mathsf y_3,\mathsf y_3), & 13\colon(\mathsf y_1,\mathsf y_2,\mathsf y_1,\mathsf y_3,1,\mathsf y_3), & 23\colon(\mathsf y_1,\mathsf y_2,\mathsf y_2,\mathsf y_3,\mathsf y_3,1).
\end{array}
\end{equation}
Here $\mathsf y_1,\mathsf y_2,\mathsf y_3$ stand for the quotient edges $02,03,23$ for the pair $01$, for $01,13,03$ for
the pair $02$, for $01,12,02$ for the pair $03$, for $01,03,13$ for the pair $12$, for $01,02,12$
for the pair $13$, and for $01,02,12$ for the pair $23$.

\begin{lemma}\label{lem:closed}
For $n\ge1$, $(z-1)\geo zn=z^n-1$, $(a-1)W_n=na^n-\geo an$ and $(f-a)V_n=\geo fn-\geo an$.
\end{lemma}

\begin{proof}
The first identity follows by telescoping. For the second,
$(a-1)\sum_{k=1}^nka^{k-1}=\sum_{k=1}^nka^k-\sum_{k=0}^{n-1}(k+1)a^k=na^n-\sum_{k=0}^{n-1}a^k$.
For the third, $(f-a)\sum_{k+k'=l}a^kf^{k'}=f^{l+1}-a^{l+1}$, and summing over $l=0,\dots,n-2$
gives $\sum_{l=1}^{n-1}(f^l-a^l)=\geo fn-\geo an$.
\end{proof}

Put $\Gamma_n=(def)^n-(bcf)^n+\Phi_n$ and $\Omega_n=d^ne^n-b^nc^n+\alpha_n$.

\begin{lemma}\label{lem:gamma}
Let $n\ge1$.
\begin{enumerate}[label=(\roman*)]
\item The polynomial $\Gamma_n$ equals $(f-1)\bigl(\geo fn\,\Omega_n+\geo an\,M_n\bigr)$.
\item The substitution $(b,c,d,e)\mapsto(d,e,b,c)$ changes the sign of $\Gamma_n$, and the
substitution $(b,c,d,e)\mapsto(c,b,e,d)$ leaves $\Gamma_n$ unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $(def)^n-(bcf)^n+(bc)^n-(de)^n=(f^n-1)(d^ne^n-b^nc^n)$, so
$\Gamma_n=(f^n-1)\Omega_n+(f-1)\geo an\,M_n$, and $f^n-1=(f-1)\geo fn$ by \cref{lem:closed}. For
(ii) we show more, namely that the first substitution changes the sign of $\Omega_n$, $\alpha$,
$H$, $C_n$ and $M_n$ and the second fixes them. The first substitution exchanges $b^nc^n$ with $d^ne^n$ and $b+c$ with $d+e$, so $\Omega_n$,
$\alpha$, $\alpha_n$ and $H=a\alpha-(bc-de)$ change sign. It maps $C_n$ to
\[
(a-b)e^n\geo cn+(a-c)d^n\geo bn+(d-a)c^n\geo en+(e-a)b^n\geo dn=-C_n.
\]
As $a$, $f$, $W_n$ and $V_n$ are fixed, $M_n$ changes sign, and by (i) so does $\Gamma_n$. The second
substitution fixes $bc$, $de$, $b+c$, $d+e$, $b^n+c^n$ and $d^n+e^n$, and it exchanges the first
term of $C_n$ with the second and the third with the fourth, so it fixes all these polynomials and, by (i), also $\Gamma_n$.
\end{proof}

\begin{lemma}[the identity]\label{lem:six}
For $n\ge1$ and each of the six pairs $uw$, $\Psi_{uw}(\Gamma_n)=0$.
\end{lemma}

\begin{proof}
We use \eqref{eq:subs} and \cref{lem:gamma}, and we write $\Gamma_n(a,b,c,d,e,f)$ for the
substituted polynomial.

Consider first the pair $02$, which amounts to $\Gamma_n(a,1,f,a,e,f)=0$. After this substitution,
$\Omega_n=a^ne^n-f^n+1+f^n-a^n-e^n=(a^n-1)(e^n-1)$, $\alpha=1+f-a-e$,
$H=a(1+f-a-e)-(f-ae)=(a-1)(f-a)$, and, since the first term of $C_n$ vanishes and $\geo1n=n$,
$C_n=(a-e)\geo an+(1-a)e^n\geo fn+na^n(f-a)$. By \cref{lem:closed},
$(W_n-V_n)H=(f-a)(na^n-\geo an)-(a-1)(\geo fn-\geo an)$. Hence
\[
M_n=\geo an\bigl[(a-e)-(1+f-a-e)+(f-a)-(a-1)\bigr]+(1-a)e^n\geo fn+(a-1)\geo fn
=(a-1)(1-e^n)\geo fn,
\]
because the bracket vanishes. So
$\geo fn\,\Omega_n+\geo an\,M_n=\geo fn(e^n-1)\bigl[(a^n-1)-(a-1)\geo an\bigr]=0$.

For the pair $01$ the substitution gives $b=d$ and $c=e$, so $\Omega_n=0$, $\alpha=0$ and $H=0$,
while
\[
C_n=(1-\mathsf y_1)\mathsf y_2^n\geo{\mathsf y_2}n+(1-\mathsf y_2)\mathsf y_1^n\geo{\mathsf y_1}n+(\mathsf y_1-1)\mathsf y_2^n\geo{\mathsf y_2}n+(\mathsf y_2-1)\mathsf y_1^n\geo{\mathsf y_1}n=0.
\]
Hence $M_n=0$ and $\Gamma_n=0$. For the pair $03$, the second symmetry of \cref{lem:gamma}(ii) gives
$\Gamma_n(\mathsf y_1,\mathsf y_3,1,\mathsf y_2,\mathsf y_1,\mathsf y_3)=\Gamma_n(\mathsf y_1,1,\mathsf y_3,\mathsf y_1,\mathsf y_2,\mathsf y_3)$, which is the case of the pair $02$
with $(a,e,f)=(\mathsf y_1,\mathsf y_2,\mathsf y_3)$. For the pair $12$, the first symmetry gives
$\Gamma_n(\mathsf y_1,\mathsf y_1,\mathsf y_2,1,\mathsf y_3,\mathsf y_3)=-\Gamma_n(\mathsf y_1,1,\mathsf y_3,\mathsf y_1,\mathsf y_2,\mathsf y_3)=0$. For the pair $13$, the second
symmetry gives $\Gamma_n(\mathsf y_1,\mathsf y_2,\mathsf y_1,\mathsf y_3,1,\mathsf y_3)=\Gamma_n(\mathsf y_1,\mathsf y_1,\mathsf y_2,1,\mathsf y_3,\mathsf y_3)=0$. For the pair
$23$ the variable $f$ becomes $1$, and the factor $f-1$ in \cref{lem:gamma}(i) vanishes.
\end{proof}

\subsection{Degree bounds}

For a vector $\mathfrak b=(\mathfrak b_1,\mathfrak b_2;\mathfrak b_3,\mathfrak b_4,\mathfrak b_5,\mathfrak b_6)\in\NN^6$, a polynomial $\Theta$ is \emph{bounded by $\mathfrak b$} if $\lambda_0(g)\le\mathfrak b_1$, $\lambda_1(g)\le\mathfrak b_2$ and $\deg_v(g)\le\mathfrak b_{3+v}$ for $v=0,1,2,3$, for every $g$ such that $\Mon g$ lies in the support of $\Theta$. Since $\Supp(\Theta\pm\Theta')\subseteq\Supp\Theta\cup\Supp\Theta'$, $\Supp(\Theta\Theta')\subseteq\Supp\Theta+\Supp\Theta'$ and these six functionals are additive, if $\Theta$ and $\Theta'$ are bounded by $\mathfrak b$ and $\mathfrak b'$, then $\Theta\pm\Theta'$ is bounded by the componentwise maximum of $\mathfrak b$ and $\mathfrak b'$ and $\Theta\Theta'$ by $\mathfrak b+\mathfrak b'$. The variables have the values
\[
a\colon(1,1;1,1,0,0),\ b\colon(1,2;1,0,1,0),\ c\colon(1,2;1,0,0,1),\ d\colon(2,1;0,1,1,0),\
e\colon(2,1;0,1,0,1),\ f\colon(2,2;0,0,1,1),
\]
and the constant $1$ has the value $(0,0;0,0,0,0)$.

\begin{lemma}[support of $\Phi_n$]\label{lem:support}
Let $n\ge2$. Every monomial $\Mon g$ in the support of $\Phi_n$ satisfies $\lambda_0(g)\le4n+1$,
$\lambda_1(g)\le4n+1$ and $\deg_v(g)\le2n$ for every party $v$.
\end{lemma}

\begin{proof}
All bounds below are componentwise and follow from the rules above. The support of $\geo zn$
consists of the monomials $z^k$ with $k\le n-1$, so it is bounded by $n-1$ times the vector of $z$.
The polynomials $W_n$, with support $a^k$ for $k\le n-1$, and $V_n$, with support $a^kf^{k'}$ for
$k+k'\le n-2$, are both bounded by $(2n-2,2n-2;n-1,n-1,n-1,n-1)$, and hence so is $W_n-V_n$. The
product $a\alpha$ is bounded by $(3,3;2,2,1,1)$, $bc$ by $(2,4;2,0,1,1)$ and $de$ by
$(4,2;0,2,1,1)$, which gives the bounds
\begin{align*}
\alpha&\colon(2,2;1,1,1,1), & H&\colon(4,4;2,2,1,1),\\
\geo an\,\alpha&\colon(n+1,n+1;n,n,1,1), & (W_n-V_n)H&\colon(2n+2,2n+2;n+1,n+1,n,n).
\end{align*}
The four terms of $C_n$ are bounded by
\begin{align*}
(a-d)c^n\geo en&\colon(3n,3n;n+1,n,1,2n-1), & (a-e)b^n\geo dn&\colon(3n,3n;n+1,n,2n-1,1),\\
(b-a)e^n\geo cn&\colon(3n,3n;n,n+1,1,2n-1), & (c-a)d^n\geo bn&\colon(3n,3n;n,n+1,2n-1,1).
\end{align*}
For the first, $a-d$ is bounded by $(2,1;1,1,1,0)$, $c^n$ by $(n,2n;n,0,0,n)$ and $\geo en$ by
$(2n-2,n-1;0,n-1,0,n-1)$, and the sum is $(3n,3n;n+1,n,1,2n-1)$. The other three terms are the
same computation. So $C_n$ is bounded by $(3n,3n;n+1,n+1,2n-1,2n-1)$, and so is $M_n$, because
$n\ge2$ gives $\max(3n,n+1,2n+2)=3n$ and $\max(2n-1,1,n)=2n-1$. Finally, $(bc)^n-(de)^n$ is bounded
by $(4n,4n;2n,2n,n,n)$, the product $(f^n-1)\alpha_n$ by
$(2n,2n;0,0,n,n)+(2n,2n;n,n,n,n)=(4n,4n;n,n,2n,2n)$, and $(f-1)\geo an\,M_n$ by
\[
(2,2;0,0,1,1)+(n-1,n-1;n-1,n-1,0,0)+(3n,3n;n+1,n+1,2n-1,2n-1)=(4n+1,4n+1;2n,2n,2n,2n).
\]
The maximum of the three bounds is $(4n+1,4n+1;2n,2n,2n,2n)$.
\end{proof}

\begin{lemma}[balanced lists]\label{lem:balanced}
Let $n\ge2$. The multisets $\{\Tri n0\}+L^+_n$ and $\{\Tri n1\}+L^-_n$ are merge-equivalent, and
every $g\in L^+_n+L^-_n$ satisfies $\lambda_0(g)\le4n+1$, $\lambda_1(g)\le4n+1$ and $\deg_v(g)\le2n$
for every party $v$.
\end{lemma}

\begin{proof}
The members of $L^+_n+L^-_n$ are exactly the multigraphs whose monomials lie in the support of
$\Phi_n$, so the bounds are \cref{lem:support}. As $\Mon{\Tri n0}=(def)^n$ and
$\Mon{\Tri n1}=(bcf)^n$,
\[
\Mon{\{\Tri n0\}+L^+_n}-\Mon{\{\Tri n1\}+L^-_n}=(def)^n-(bcf)^n+\Phi_n=\Gamma_n,
\]
and $\Psi_{uw}(\Gamma_n)=0$ for every pair by \cref{lem:six}. Merge-equivalence follows from the
criterion at the beginning of this section.
\end{proof}

\begin{lemma}\label{lem:card}
For $n\ge2$, $|L^+_n|=|L^-_n|$.
\end{lemma}

\begin{proof}
Merge-equivalent multisets have the same number of elements, so $1+|L^+_n|=1+|L^-_n|$ by
\cref{lem:balanced}.
\end{proof}

\subsection{Admissible pairs}

\begin{definition}[admissible pairs]\label{def:admissible}
Let $n\ge1$. A pair $(P,Q)$ of multisets of multigraphs is \emph{admissible for $n$} if it has the
following six properties.
\begin{enumerate}[label=(A\arabic*)]
\item The multisets $P$ and $Q$ are merge-equivalent.
\item The triangle $\Tri n0$ belongs to $P$ and $\Tri n1$ belongs to $Q$.
\item The multigraphs $\Tri n2$, $\Tri n3$ and $\Anc n$ belong to both $P$ and $Q$.
\item Every $g\in P$ has $\lambda_1(g)\le4n+1$, and every $g\in Q$ has $\lambda_0(g)\le4n+1$.
\item Every $g\in P+Q$ has $\deg_v(g)\le2n$ for $v\in\{1,2,3\}$.
\item The inclusions $P\mink P\le Q\mink Q\mink Q$ and $Q\mink Q\le P\mink P\mink P$ hold.
\end{enumerate}
\end{definition}

\begin{lemma}[cubes of multisets]\label{lem:cube}
Let $g_0$ and $g_1$ be multigraphs and $L_1,L_2,Z,Y$ multisets with $\Spare(g_0)\le Z$ and
$L_1+Z\le Y$. For $P=\{3g_0\}+L_1+Z+Y$ and $Q=\{g_1\}+L_2+Z+Y$ we have $P\mink P\le Q\mink Q\mink Q$.
\end{lemma}

\begin{proof}
First, $P\le\{3g_0\}+2Y$ because $L_1+Z\le Y$, hence
\[
P\mink P\le(\{3g_0\}+2Y)\mink(\{3g_0\}+2Y)=\{6g_0\}+4(\{3g_0\}\mink Y)+4(Y\mink Y).
\]
Second, $\Spare(g_0)\le Q$ and $\Spare(g_0)+Y\le Q$, so
$Q\mink Q\ge\Spare(g_0)\mink\Spare(g_0)+\Spare(g_0)\mink Y$. Now
$\Spare(g_0)\mink\Spare(g_0)\ge\{2g_0\}\mink(\{2g_0\}+4\cdot\{g_0\})=\{4g_0\}+4\cdot\{3g_0\}$ and
$\Spare(g_0)\mink Y\ge(4\cdot\{0\})\mink Y=4Y$, hence $Q\mink Q\ge\{4g_0\}+4\cdot\{3g_0\}+4Y$. Using
$\{2g_0\}\le Q$ and $Y\le Q$, we get
\[
Q\mink Q\mink Q\ge\{4g_0\}\mink\{2g_0\}+(4\cdot\{3g_0\}+4Y)\mink Y
=\{6g_0\}+4(\{3g_0\}\mink Y)+4(Y\mink Y).
\]
The two displays give the claim.
\end{proof}

\begin{lemma}[the pair is admissible]\label{lem:admissible}
For every $j\ge1$ the pair $(P_j,Q_j)$ of \cref{def:pair} is admissible for $n'=3j$.
\end{lemma}

\begin{proof}
Since $n'=3j\ge3$, \cref{lem:balanced} applies. Call a multigraph $g$ \emph{good} if
$\lambda_0(g)\le4n'+1$, $\lambda_1(g)\le4n'+1$ and $\deg_v(g)\le2n'$ for $v=1,2,3$.

The multiset $\{g/uw:g\in P_j\}$ is the sum of $\{g/uw:g\in\{\Tri{n'}0\}+L^+_{n'}\}$ and
$\{g/uw:g\in Z_j+Y_j\}$, and similarly for $Q_j$. The first summands agree by \cref{lem:balanced},
and the second summands are equal, which proves (A1). Properties (A2) and (A3) hold by
construction, since $\Tri{n'}2$, $\Tri{n'}3$ and $\Anc{n'}$ belong to $Y_j$.

The members of $L^+_{n'}+L^-_{n'}$ are good by \cref{lem:balanced}. We have $\lambda_0(\Tri k0)=6k$,
$\lambda_1(\Tri k0)=4k$, $\lambda_0(\Tri k1)=4k$ and $\lambda_1(\Tri k1)=6k$, and all degrees of
$\Tri kv$ are at most $2k$. So the members $0$, $\Tri jv$ and $\Tri{2j}v$ of $Z_j$, for $v=0,1$, are
good, as $12j\le4n'+1$ and $4j\le2n'$. The triangle $\Tri{n'}2$ has $\lambda_0=\lambda_1=4n'$ and degrees
$(2n',2n',0,2n')$ at the parties $0,1,2,3$, the triangle $\Tri{n'}3$ has $\lambda_0=\lambda_1=4n'$ and
degrees $(2n',2n',2n',0)$, and $\Anc{n'}$ has $\lambda_0=3n'$, $\lambda_1=4n'$ and degrees $(3n',2n',n',0)$.
So every member of $Z_j+Y_j$ is good.

For (A4), $\lambda_1(\Tri{n'}0)=4n'$ and the other members of $P_j$ are good, and
$\lambda_0(\Tri{n'}1)=4n'$ and the other members of $Q_j$ are good. For (A5), $\Tri{n'}0$ has degrees
$(0,2n',2n',2n')$, $\Tri{n'}1$ has degrees $(2n',0,2n',2n')$, and the other members are good. For (A6),
$\Tri{n'}0=3\Tri j0$, $\Spare(\Tri j0)\le Z_j$ and $L^+_{n'}+Z_j\le Y_j$, so \cref{lem:cube} with
$g_0=\Tri j0$ and $g_1=\Tri{n'}1$ gives $P_j\mink P_j\le Q_j\mink Q_j\mink Q_j$. In the same way,
$\Tri{n'}1=3\Tri j1$, $\Spare(\Tri j1)\le Z_j$ and $L^-_{n'}+Z_j\le Y_j$ give
$Q_j\mink Q_j\le P_j\mink P_j\mink P_j$.
\end{proof}

\begin{lemma}\label{lem:admbasic}
If $(P,Q)$ is admissible for $n$, then $|P|=|Q|\ge1$, and every $g\in P+Q$ has $g(\eta)\le4n+1$
for every edge $\eta$.
\end{lemma}

\begin{proof}
Property (A1) gives $|P|=|Q|$, and (A2) gives $|P|\ge1$. For $g\in P$ we have
$g(\eta)\le\lambda_1(g)\le4n+1$, and for $g\in Q$ we have $g(\eta)\le\lambda_0(g)\le4n+1$, by
\cref{def:graph}(i) and (A4).
\end{proof}

\begin{definition}[obstructed triples]\label{def:obstruction}
Let $n\in\NN$, let $L$ and $L'$ be multisets of multigraphs and $\pi\in\Sym$. The triple
$(L,L',\pi)$ is \emph{obstructed} if one of the following holds.
\begin{enumerate}[label=(O\arabic*)]
\item For some party $i$, $\deg_i(g)\le2n$ for all $g\in L$, and $\deg_{\pi^{-1}(i)}(g')=3n$ for some
$g'\in L'$.
\item Every $g\in L$ has $\lambda_0(g)\le4n+1$, and $\Tri n{\pi^{-1}(0)}\in L'$.
\item Every $g\in L$ has $\lambda_1(g)\le4n+1$, and $\Tri n{\pi^{-1}(1)}\in L'$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:obstruction}
If $(P,Q)$ is admissible for $n$, then $(P,Q,\pi)$ and $(Q,P,\pi)$ are obstructed for every
$\pi\in\Sym$.
\end{lemma}

\begin{proof}
Suppose that $\pi(0)=0$. Then $\pi^{-1}(1)\in\{1,2,3\}$, so $\Tri n{\pi^{-1}(1)}\in Q$ by (A2) and
(A3), and (A4) gives (O3) for $(P,Q,\pi)$. Also $\Tri n{\pi^{-1}(0)}=\Tri n0\in P$ by (A2), and (A4)
gives (O2) for $(Q,P,\pi)$.

Suppose that $\pi(0)\ne0$ and put $i=\pi(0)$. By (A5), $\deg_i(g)\le2n$ for every $g\in P+Q$, and
$\Anc n$ belongs to both multisets by (A3), with $\deg_{\pi^{-1}(i)}(\Anc n)=\deg_0(\Anc n)=3n$. This
is (O1) for both triples.
\end{proof}

\section{Flattening rank and slice rank}\label{sec:monotone}

\subsection{Flattening rank}

\begin{lemma}[flattening ranks]\label{lem:flat}
Let $i$ be a party and let all tensors be over $\KK$.
\begin{enumerate}[label=(\roman*)]
\item If $S\ge T$, then $\rk\flt_i(T)\le\rk\flt_i(S)$.
\item For tensors $(B_\phi)_{\phi\in F}$ on $J$,
$\rk\flt_i\bigl(\bigoplus_\phi B_\phi\bigr)\le\sum_\phi\rk\flt_i(B_\phi)$.
\item For every labelling $\ell$, $\rk\flt_i(\RT\ell)=r^{\deg_\ell(i)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), if $T=(\bigotimes_{i'}A_{i'})S$, then
$\flt_i(T)=A_i\,\flt_i(S)\,\bigl(\bigotimes_{i'\ne i}A_{i'}\bigr)^{\top}$. For (ii), the matrix
$\flt_i(\bigoplus_\phi B_\phi)$ is the sum over $\phi$ of the matrices obtained from
$\flt_i(B_\phi)$ by sending the row index $z$ to $(\phi,z)$ and the column index $(z_{i'})_{i'\ne i}$
to $((\phi,z_{i'}))_{i'\ne i}$. Each of them has the rank of $\flt_i(B_\phi)$, and rank is
subadditive. For (iii), $\RT\ell$ is the tensor product of the tensors $\kappa_{\ell(\rho)}$. The
$i$-th flattening of a tensor product is the Kronecker product of the $i$-th flattenings, up to
reordering rows and columns, and the rank of a Kronecker product of matrices is the product of the
ranks. The flattenings of $\kappa_\ast$, and of $\kappa_{uw}$ with $i\notin\{u,w\}$, have rank $1$,
since these tensors are nonzero and equal $\beta(y_i)$ times a function of the other coordinates.
For $i\in\{u,w\}$, say $i=u$, the row of $\flt_i(\kappa_{uw})$ indexed by $\xi\in\Sigma$ is the
function $\iv{y_w=\xi}\prod_{i'\notin\{u,w\}}\beta(y_{i'})$. These $r$ rows are nonzero, as one sees
by taking $y_w=\xi$ and $y_{i'}=0$, and they have pairwise disjoint supports, so the rank is $r$.
Hence the rank is $r$ raised to the number of rows whose label contains $i$.
\end{proof}

\subsection{Slice rank}

\begin{lemma}[slice rank]\label{lem:slicebasic}
Let $U$ and $U'$ be three-party tensors over $\KK$.
\begin{enumerate}[label=(\roman*)]
\item If $U$ and $U'$ are defined on the same sets, then $\slrk(U+U')\le\slrk(U)+\slrk(U')$.
\item If $U'(x',y',z')=\sum_{x,y,z}A_1(x',x)A_2(y',y)A_3(z',z)U(x,y,z)$, then
$\slrk(U')\le\slrk(U)$.
\item If there are functions $\theta_1,\dots,\theta_\delta$ on $\mathcal X_1$ such that every function
$x\mapsto U(x,y,z)$ lies in their span, then $\slrk(U)\le\delta$. The same holds for the second and
the third argument.
\end{enumerate}
\end{lemma}

These facts are standard, see \cite[(4.2)]{blasiak2017cap} and \cite[Lemma~3]{sawin2016notes}.

\begin{proof}
For (i), concatenate decompositions. For (ii), apply $A_1$, $A_2$ and $A_3$ to each term. A term
$\theta_k(x)\zeta_k(y,z)$ becomes
$\bigl(\sum_xA_1(x',x)\theta_k(x)\bigr)\bigl(\sum_{y,z}A_2(y',y)A_3(z',z)\zeta_k(y,z)\bigr)$, and
similarly for the terms of the other two kinds. For (iii), write
$U(x,y,z)=\sum_{k=1}^\delta\theta_k(x)\zeta_k(y,z)$ with suitable coefficients $\zeta_k(y,z)\in\KK$.
\end{proof}

\begin{lemma}[slice rank of matrix multiplication]\label{lem:mamuslice}
For every $q\in\NN$ and over every field, $\slrk(\MaMu q)=q^2$.
\end{lemma}

The proof is the antichain argument of \cite[Proposition~4]{sawin2016notes}, since for the weights
used below the support of $\MaMu q$ is an antichain. The value $q^2$ is stated in
\cite[Remark~4.9]{blasiak2017cap}, where it is derived from the fact that matrix multiplication
tensors are not unstable, and we include the argument because we need it over every field.

\begin{proof}
The bound $\slrk(\MaMu q)\le q^2$ follows from \cref{lem:slicebasic}(iii), since every function
$\mathbf a\mapsto\MaMu q(\mathbf a,\mathbf b,\mathbf c)$ lies in the span of the $q^2$ indicator functions of the points
of $[q]^2$. For the converse, suppose that $\MaMu q$ has a decomposition as in \cref{def:ranks}(ii) with
$|K_1|+|K_2|+|K_3|=\delta<q^2$. Let $\mathcal V_1$ be the space of vectors $x\in\KK^{[q]^2}$ with
$\sum_{\mathbf a}x_{\mathbf a}\theta_k(\mathbf a)=0$ for all $k\in K_1$, and define $\mathcal V_2$ and
$\mathcal V_3$ in the same way from the functions $\theta'_k$ and $\theta''_k$. For $x\in\mathcal V_1$,
$y\in\mathcal V_2$ and $z\in\mathcal V_3$ every term of the decomposition is annihilated, so
\begin{equation}\label{eq:kill}
\sum_{\mathbf a,\mathbf b,\mathbf c\in[q]^2}x_{\mathbf a}y_{\mathbf b}z_{\mathbf c}\,
\MaMu q(\mathbf a,\mathbf b,\mathbf c)=0.
\end{equation}

We first record a fact about subspaces. Let $\mathcal V\subseteq\KK^{\mathcal X}$ be the space of
solutions of a system of at most $\delta'$ linear equations, and let $\Wt\colon\mathcal X\to\ZZ$ be a
weight. Call $\mathbf a\in\mathcal X$ a \emph{peak} if some $x\in\mathcal V$ has $x_{\mathbf a}\ne0$
and $\Wt(\mathbf b)\le\Wt(\mathbf a)$ for all $\mathbf b$ with $x_{\mathbf b}\ne0$. The projection of
$\mathcal V$ to the coordinates in the set $\mathcal P$ of peaks is injective. Indeed, a nonzero
$x\in\mathcal V$ that vanishes on $\mathcal P$ has an index $\mathbf b$ of largest weight in its
support, and $x$ shows that $\mathbf b$ is a peak. Hence $|\mathcal P|\ge\dim\mathcal V\ge|\mathcal
X|-\delta'$, so at most $\delta'$ indices are not peaks.

We apply this to the three spaces above, defined by $|K_1|$, $|K_2|$ and $|K_3|$ equations, with the weights $\Wt_1(i,i')=qi-i'$, $\Wt_2(i,i')=i-i'$ and
$\Wt_3(i,i')=i'-qi$ on $[q]^2$ for the first, second and third space. The sets
$\mathcal N_1,\mathcal N_2,\mathcal N_3$ of indices that are not peaks satisfy
$|\mathcal N_1|+|\mathcal N_2|+|\mathcal N_3|\le\delta<q^2$. The triples $(i,i',i'')\in[q]^3$ with
$(i,i')\in\mathcal N_1$, or $(i',i'')\in\mathcal N_2$, or $(i,i'')\in\mathcal N_3$ number at most
$\delta q<q^3$. So some triple $(i,i',i'')$ has $(i,i')\notin\mathcal N_1$,
$(i',i'')\notin\mathcal N_2$ and $(i,i'')\notin\mathcal N_3$. Choose $x\in\mathcal V_1$,
$y\in\mathcal V_2$ and $z\in\mathcal V_3$ that witness these three peaks.

A nonzero term of \eqref{eq:kill} has $\mathbf a=(k,k')$, $\mathbf b=(k',k'')$ and
$\mathbf c=(k,k'')$ with $\Wt_1(k,k')\le\Wt_1(i,i')$, $\Wt_2(k',k'')\le\Wt_2(i',i'')$ and
$\Wt_3(k,k'')\le\Wt_3(i,i'')$. The three weights of any such triple sum to
$(qk-k')+(k'-k'')+(k''-qk)=0$, and so do the three weights on the right, so all three inequalities
are equalities. From $qk-k'=qi-i'$ and $0\le i',k'<q$ we get $k=i$ and $k'=i'$, and then $k''=i''$.
So \eqref{eq:kill} reduces to $x_{(i,i')}y_{(i',i'')}z_{(i,i'')}=0$, which contradicts the choice
of the witnesses.
\end{proof}

\begin{lemma}[triangle blocks]\label{lem:triangle}
Let $\ell\colon\Rows\to\Lbl$ have exactly $t$ rows labelled each of $12$, $13$ and $23$ and no row
labelled by another edge. Then $\RT\ell\ge\Pad_{r^t}$ over every commutative semiring.
\end{lemma}

\begin{proof}
Let $q=r^t$. For $\eta\in\{12,13,23\}$ fix a bijection between $[q]$ and $\Sigma^{\ell^{-1}(\eta)}$,
and extend it by $0$ to an injection $\mathrm{enc}_\eta\colon[q]\to\Sigma^\Rows$ supported on
$\ell^{-1}(\eta)$. Put
\begin{gather*}
\psi_0\equiv0,\qquad\psi_1(i_1,i_2)=\mathrm{enc}_{12}(i_2)+\mathrm{enc}_{13}(i_1),\\
\psi_2(j_1,j_2)=\mathrm{enc}_{12}(j_1)+\mathrm{enc}_{23}(j_2),\qquad
\psi_3(k_1,k_2)=\mathrm{enc}_{13}(k_1)+\mathrm{enc}_{23}(k_2),
\end{gather*}
with weights $\omega_0(x_0)=\iv{x_0=(0,0)}$ and $\omega_1=\omega_2=\omega_3=1$. Evaluate
$\RT\ell(\psi_0(x_0),\psi_1(x_1),\psi_2(x_2),\psi_3(x_3))$ row by row. On a row labelled $\ast$ all
four entries are $0$, which gives the factor $1$. On a row labelled $12$ the entries at the parties
$0$ and $3$ are $0$, so their factors $\beta$ are $1$, and the factor is
$\iv{\mathrm{enc}_{12}(i_2)(\rho)=\mathrm{enc}_{12}(j_1)(\rho)}$ at this row $\rho$, where $x_1=(i_1,i_2)$ and $x_2=(j_1,j_2)$. The
product over all rows labelled $12$ is $\iv{i_2=j_1}$, because the coding is injective. In the same
way the rows labelled $13$ give $\iv{i_1=k_1}$ and those labelled $23$ give $\iv{j_2=k_2}$, where
$x_3=(k_1,k_2)$. Hence $\omega_0(x_0)\RT\ell(\psi(x))=\Pad_q(x)$, and \cref{lem:coord} applies.
\end{proof}

\begin{lemma}[slice-rank bound for direct sums]\label{lem:slicebound}
Let $(\ell_\phi)_{\phi\in F}$ be labellings of a common row set $\Rows$ and
$U=\bigoplus_\phi\RT{\ell_\phi}$. If $U\ge\Pad_q$ over $\KK$, then
\[
q^2\le\sum_{\phi\in F}r^{\min\{\deg_{\ell_\phi}(1),\deg_{\ell_\phi}(2),\deg_{\ell_\phi}(3)\}}.
\]
\end{lemma}

\begin{proof}
Let $\Pad_q=(\bigotimes_iA_i)U$ and let $\vartheta$ be the function $A_0((0,0),\cdot)$ on
$F\times\Sigma^\Rows$. Define the three-party tensor
$U_\vartheta(x_1,x_2,x_3)=\sum_{x_0}\vartheta(x_0)U(x_0,x_1,x_2,x_3)$ on $F\times\Sigma^\Rows$. Then
\[
\MaMu q(\mathbf a,\mathbf b,\mathbf c)=\Pad_q((0,0),\mathbf a,\mathbf b,\mathbf c)
=\sum_{x_1,x_2,x_3}A_1(\mathbf a,x_1)A_2(\mathbf b,x_2)A_3(\mathbf c,x_3)U_\vartheta(x_1,x_2,x_3),
\]
so $q^2\le\slrk(U_\vartheta)$ by \cref{lem:slicebasic}(ii) and \cref{lem:mamuslice}. Since $U$
vanishes unless all four flags agree, $U_\vartheta=\sum_\phi U^{(\phi)}$ with
\[
U^{(\phi)}((\phi_1,z_1),(\phi_2,z_2),(\phi_3,z_3))
=\iv{\phi_1=\phi_2=\phi_3=\phi}\sum_{z_0}\vartheta(\phi,z_0)\RT{\ell_\phi}(z_0,z_1,z_2,z_3).
\]
Fix $\phi$ and $v\in\{1,2,3\}$, and let $\Rows_v$ be the set of rows whose label contains $v$, so
that $|\Rows_v|=\deg_{\ell_\phi}(v)$. For a row $\rho\notin\Rows_v$ the party $v$ is not an endpoint
of $\ell_\phi(\rho)$, hence $\kappa_{\ell_\phi(\rho)}(y)=\beta(y_v)\kappa_{\ell_\phi(\rho)}(y')$,
where $y'$ is $y$ with $y_v$ replaced by $0$. Write $z_v^\circ$ for $z_v$ with the entries outside
$\Rows_v$ replaced by $0$, and for $\xi\in\Sigma^{\Rows_v}$ let $\hat\xi$ be $\xi$ extended by $0$
and $E_\xi(z)=\iv{z|_{\Rows_v}=\xi}\prod_{\rho\notin\Rows_v}\beta(z(\rho))$. With the other arguments
fixed,
\[
\RT{\ell_\phi}(\dots,z_v,\dots)=\RT{\ell_\phi}(\dots,z_v^\circ,\dots)\prod_{\rho\notin\Rows_v}\beta(z_v(\rho))
=\sum_{\xi\in\Sigma^{\Rows_v}}\RT{\ell_\phi}(\dots,\hat\xi,\dots)\,E_\xi(z_v).
\]
Therefore, with the other two arguments fixed, $U^{(\phi)}$ as a function of $(\phi_v,z_v)$ lies in
the span of the $r^{\deg_{\ell_\phi}(v)}$ functions $(\phi',z)\mapsto\iv{\phi'=\phi}E_\xi(z)$.
\Cref{lem:slicebasic}(iii) gives $\slrk(U^{(\phi)})\le r^{\deg_{\ell_\phi}(v)}$ for $v=1,2,3$, and
\cref{lem:slicebasic}(i) gives $\slrk(U_\vartheta)\le\sum_\phi r^{\min_v\deg_{\ell_\phi}(v)}$.
\end{proof}

\subsection{Kronecker powers and flattenings along a set of parties}\label{sec:kronflat}

\begin{definition}[Kronecker powers]\label{def:kronpow}
For finite sets $I$ and $J$, a matrix $M$ over $\KK$ with rows indexed by $I$ and columns indexed
by $J$, and $n\in\NN$, the
\emph{Kronecker power} $M^{\otimes n}$ is the matrix with rows indexed by $I^{[n]}$ and columns
indexed by $J^{[n]}$ given by $M^{\otimes n}(x,y)=\prod_{k\in[n]}M(x(k),y(k))$. For $u\in\KK^I$
the vector $u^{\otimes n}\in\KK^{I^{[n]}}$ is given by $u^{\otimes n}(x)=\prod_{k\in[n]}u(x(k))$.
Maps $C\colon I\times I\to\KK$ are regarded as matrices, and $C^{\otimes n}$ is defined in the same
way.
\end{definition}

\begin{lemma}\label{lem:ranksupport}
Let $I$ and $J$ be finite sets and $M$ a matrix over $\KK$ with rows indexed by $I$, columns
indexed by $J$ and rank $\varrho$. There are
matrices $P\in\KK^{I\times[\varrho]}$, $E\in\KK^{[\varrho]\times I}$ and $V\in\KK^{J\times[\varrho]}$ with
$PEM=M$ and $EMV=\mathbf 1_{[\varrho]}$, the identity matrix on $[\varrho]$.
\end{lemma}

\begin{proof}
Choose rows $a_0,\dots,a_{\varrho-1}$ of $M$ that form a basis of its row space, and let $M'$ be the
$[\varrho]\times J$ matrix with rows $M(a_l,\cdot)$. It has rank $\varrho$, so it has $\varrho$ linearly independent
columns $b_0,\dots,b_{\varrho-1}$, and the $[\varrho]\times[\varrho]$ matrix $N=(M(a_l,b_{l'}))_{l,l'}$ is invertible.
Put $E(l,x)=\iv{x=a_l}$, so that $EM=M'$. Every row of $M$ is a linear combination
$M(a,\cdot)=\sum_lP(a,l)M(a_l,\cdot)$ of the rows of $M'$, and this defines $P$ with $PEM=PM'=M$.
Put $F(y,l)=\iv{y=b_l}$ for $y\in J$ and $V=FN^{-1}$. Then $M'F=N$ and
$EMV=M'FN^{-1}=\mathbf 1_{[\varrho]}$.
\end{proof}

\begin{lemma}[Kronecker powers]\label{lem:kron}
Let $n\in\NN$.
\begin{enumerate}[label=(\roman*)]
\item For matrices $A$ and $B$ for which $AB$ is defined, $(AB)^{\otimes n}=A^{\otimes n}B^{\otimes
n}$, and the Kronecker power of an identity matrix is an identity matrix.
\item For every matrix $M$, $\rk M^{\otimes n}=(\rk M)^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), with $A$ indexed by $I\times J$ and $B$ by $J\times L$,
\[
\prod_{k\in[n]}\sum_{j\in J}A(x(k),j)B(j,y(k))=\sum_{z\in J^{[n]}}\prod_{k\in[n]}A(x(k),z(k))
B(z(k),y(k)),
\]
which is the entry of $A^{\otimes n}B^{\otimes n}$ at $(x,y)$. The entry of the Kronecker power of
an identity matrix at $(x,y)$ is $\prod_k\iv{x(k)=y(k)}=\iv{x=y}$.

For (ii) let $\varrho=\rk M$ and take $P$, $E$ and $V$ from \cref{lem:ranksupport}. By (i),
$M^{\otimes n}=P^{\otimes n}(EM)^{\otimes n}$, and $P^{\otimes n}$ has $\varrho^n$ columns, so
$\rk M^{\otimes n}\le \varrho^n$. Also by (i), $E^{\otimes n}M^{\otimes n}V^{\otimes n}=
(EMV)^{\otimes n}$ is the identity matrix on $[\varrho]^{[n]}$, which has rank $\varrho^n$, and the rank of a
product is at most the rank of each factor, so $\varrho^n\le\rk M^{\otimes n}$.
\end{proof}

For a tensor $U$ on $I$ and a set $P\subseteq\{0,1,2,3\}$ of parties let $\flt_P(U)$ be the
$I^P\times I^{\{0,1,2,3\}\setminus P}$ matrix whose entry at
$(x|_P,x|_{\{0,1,2,3\}\setminus P})$ is $U(x)$, for $x\in I^4$.

\begin{lemma}[flattenings along a set of parties]\label{lem:flatset}
Let $P\subseteq\{0,1,2,3\}$.
\begin{enumerate}[label=(\roman*)]
\item If $S$ is a tensor on a finite set $I$ and $T$ a tensor on a finite set $J$ with $S\ge T$, then
$\rk\flt_P(T)\le\rk\flt_P(S)$.
\item For every tensor $U$ on $I$ and $m\in\NN$, $\rk\flt_P(U^{\otimes m})=(\rk\flt_P(U))^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) let $T=(A_0\otimes A_1\otimes A_2\otimes A_3)S$ and put $P'=\{0,1,2,3\}\setminus P$. Let $L$
be the $J^P\times I^P$ matrix with entries $L(a,a')=\prod_{i\in P}A_i(a_i,a'_i)$, and let $R$ be the
$J^{P'}\times I^{P'}$ matrix with entries $R(b,b')=\prod_{i\in P'}A_i(b_i,b'_i)$. Splitting the sum
over $I^4$ in \cref{def:tensor}(i) into sums over $I^P$ and $I^{P'}$ gives
$\flt_P(T)=L\,\flt_P(S)\,R^{\mathsf T}$, and the rank of a product is at most the rank of each
factor.

For (ii), the maps $a\mapsto\bigl(k\mapsto(a_i(k))_{i\in P}\bigr)$ from $(I^{[m]})^P$ to $(I^P)^{[m]}$
and the corresponding map for $P'$ are bijections, and
$\flt_P(U^{\otimes m})(a,b)=\prod_{k\in[m]}\flt_P(U)\bigl((a_i(k))_{i\in P},(b_i(k))_{i\in P'}\bigr)$.
So $\flt_P(U^{\otimes m})$ is $\flt_P(U)^{\otimes m}$ with its rows and columns reordered by these
bijections, and \cref{lem:kron}(ii) gives the claim.
\end{proof}

\section{Rates of list tensors}\label{sec:rates}

\subsection{The lower bound}

\begin{lemma}[three-two restriction]\label{lem:threetwo}
Let $L=(g_k)_{k\in[N]}$ and $L'=(g'_k)_{k\in[N]}$ be lists of multigraphs with all edge multiplicities at most $D$ such
that $L'\mink L'\le L\mink L\mink L$ as multisets. Then $\LT L^{\otimes3}\ge\LT{L'}^{\otimes2}$ over
every commutative semiring.
\end{lemma}

\begin{proof}
The multiset $\{\sum_{k<3}g_{\phi(k)}:\phi\in[N]^{[3]}\}$ is $L\mink L\mink L$, and
$\{g'_{\phi'(0)}+g'_{\phi'(1)}:\phi'\in[N]^{[2]}\}$ is $L'\mink L'$. Injecting fibre by fibre, the
hypothesis yields an injection $\epsilon\colon[N]^{[2]}\to[N]^{[3]}$ with
$\sum_kg_{\epsilon(\phi')(k)}=g'_{\phi'(0)}+g'_{\phi'(1)}$ for every $\phi'$. By \cref{lem:powerform}
with $\pi$ the identity, $\LT L^{\otimes3}\cong\bigoplus_\phi\RT{\ell_\phi}$ and
$\LT{L'}^{\otimes2}\cong\bigoplus_{\phi'}\RT{\ell'_{\phi'}}$. For each $\phi'$ the labellings
$\ell_{\epsilon(\phi')}$, on $18D$ rows, and $\ell'_{\phi'}$, on $12D$ rows, have the same number of
rows labelled $\eta$, namely the multiplicity of $\eta$ in the common sum. The numbers of rows
labelled $\ast$ are $18D$ and $12D$ minus the total multiplicity of this sum.
\Cref{lem:drop} gives $\RT{\ell_{\epsilon(\phi')}}\ge\RT{\ell'_{\phi'}}$, \cref{lem:dsum}(ii) gives
the restriction of the direct sums, and \cref{lem:coord,lem:resbasic} complete the chain.
\end{proof}

\subsection{The upper bound}

\begin{lemma}[comparing exponents]\label{lem:budget}
Let $N,r\in\NN$ with $r\ge2$ and $N^3\le r$, and let $n,m,h\in\NN$.
\begin{enumerate}[label=(\roman*)]
\item If $r^{3nh}\le N^mr^{2nm}$, then $6nh\le(4n+2)m$.
\item If $r^{2nh}\le N^mr^{\lfloor(4n+1)m/3\rfloor}$, then $6nh\le(4n+2)m$.
\item If $n\le n'$, $n'\ge1$ and $6n'h\le(4n'+2)m$, then $6nh\le(4n+2)m$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), squaring gives $r^{6nh}\le N^{2m}r^{4nm}\le r^{2m}r^{4nm}$, because $N\le N^3\le r$, and
since $r\ge2$ the exponents compare. For (ii), cubing gives
$r^{6nh}\le N^{3m}r^{3\lfloor(4n+1)m/3\rfloor}\le r^mr^{(4n+1)m}$, so $6nh\le(4n+2)m$. For (iii),
multiplying the hypothesis by $n$ gives $6nn'h\le4nn'm+2nm\le4nn'm+2n'm=n'(4n+2)m$, and we divide by
$n'>0$.
\end{proof}

\begin{proposition}[upper bound]\label{prop:upper}
Let $L=(g_k)_{k\in[N]}$ and $L'=(g'_k)_{k\in[N]}$ be lists of multigraphs with $N\ge1$ and all edge multiplicities at most
$D$, let $s\ge(N+1)^2$, $r=s^2$, $n\in\NN$ and $\pi\in\Sym$, and suppose that the triple of
multisets $(L,L',\pi)$ is obstructed. If $\LT L^{\otimes m}\ge(\pi\cdot\LT{L'})^{\otimes h}$ over a
field $\KK$, then $6nh\le(4n+2)m$.
\end{proposition}

\begin{proof}
We have $r\ge(N+1)^4\ge16$ and $r\ge N^3$. By \cref{lem:powerform},
$\LT L^{\otimes m}\cong U:=\bigoplus_{\phi\in[N]^{[m]}}\RT{\ell_\phi}$ with
$\deg_{\ell_\phi}(v)=\sum_k\deg_v(g_{\phi(k)})$, and
$(\pi\cdot\LT{L'})^{\otimes h}\cong\bigoplus_{\phi'}\RT{\ell'^\pi_{\phi'}}$. For $k_0\in[N]$ let
$\bar k_0\in[N]^{[h]}$ be the constant sequence with value $k_0$. By \cref{lem:dsum}(i) and
\cref{lem:coord},
\begin{equation}\label{eq:chain}
U\ge\RT{\ell'^\pi_{\bar k_0}},\qquad\text{where $\ell'^\pi_{\bar k_0}$ has
$h\,(\pi\cdot g'_{k_0})(\eta)$ rows labelled $\eta$.}
\end{equation}

Consider first the case (O1), and let $g'_{k_0}$ have $\deg_{\pi^{-1}(i)}(g'_{k_0})=3n$. Then
$\deg_{\ell'^\pi_{\bar k_0}}(i)=h\deg_{\pi^{-1}(i)}(g'_{k_0})=3nh$. Since
$\deg_{\ell_\phi}(i)=\sum_k\deg_i(g_{\phi(k)})\le2nm$ for every $\phi$, \cref{lem:flat} and
\eqref{eq:chain} give
\[
r^{3nh}=\rk\flt_i\bigl(\RT{\ell'^\pi_{\bar k_0}}\bigr)\le\rk\flt_i(U)
\le\sum_\phi r^{\deg_{\ell_\phi}(i)}\le N^mr^{2nm},
\]
and \cref{lem:budget}(i) concludes.

For the two other cases we prove the following claim, for arbitrary $\pi_1,\pi_2\in\Sym$. If
$\Tri n{\pi_2^{-1}(0)}\in L'$ and $\sum_{v=1}^3\deg_{\pi_1^{-1}(v)}(g)\le4n+1$ for every $g\in L$,
then $(\pi_1\cdot\LT L)^{\otimes m}\ge(\pi_2\cdot\LT{L'})^{\otimes h}$ implies $6nh\le(4n+2)m$. To
prove it, take $k_0$ with $g'_{k_0}=\Tri n{\pi_2^{-1}(0)}$. Then $\pi_2\cdot g'_{k_0}=\Tri n0$, so
the block in \eqref{eq:chain}, with $\pi_2$ in place of $\pi$, has exactly $nh$ rows labelled each
of $12$, $13$ and $23$ and none labelled $01$, $02$ or $03$. By \cref{lem:triangle} it restricts to
$\Pad_{r^{nh}}$. By \cref{lem:powerform},
$(\pi_1\cdot\LT L)^{\otimes m}\cong\bigoplus_\phi\RT{\ell^{\pi_1}_\phi}$ with
$\deg_{\ell^{\pi_1}_\phi}(v)=\sum_k\deg_{\pi_1^{-1}(v)}(g_{\phi(k)})$, so
$\sum_{v=1}^3\deg_{\ell^{\pi_1}_\phi}(v)\le(4n+1)m$, and the minimum over $v\in\{1,2,3\}$ is at most
$\lfloor(4n+1)m/3\rfloor$. \Cref{lem:slicebound} gives
$r^{2nh}\le N^mr^{\lfloor(4n+1)m/3\rfloor}$, and \cref{lem:budget}(ii) concludes.

In case (O2) we apply the claim with $\pi_1$ the identity and $\pi_2=\pi$, since
$\deg_1+\deg_2+\deg_3=\lambda_0$. In case (O3) let $\tau$ be the transposition of $0$ and $1$. By
\cref{lem:resbasic}, $(\tau\cdot\LT L)^{\otimes m}\ge((\tau\pi)\cdot\LT{L'})^{\otimes h}$. We apply
the claim with $\pi_1=\tau$ and $\pi_2=\tau\pi$, for which $\pi_2^{-1}(0)=\pi^{-1}(1)$ and
$\deg_{\tau(1)}+\deg_{\tau(2)}+\deg_{\tau(3)}=\deg_0+\deg_2+\deg_3=\lambda_1$.
\end{proof}

\subsection{Assembly}

\begin{proposition}[tensors from an admissible pair]\label{prop:tensors}
Let $(P,Q)$ be admissible for $n$, let $N=|P|=|Q|$, let $P=(g_k)$ and $Q=(g'_k)$ be
enumerations, and put $D=4n+1$, $s=(N+1)^2$, $S=\LT P$ and $T=\LT Q$, on
$I=[N]\times\Sigma^{\pairs\times[D]}$. Then all entries of $S$ and $T$ lie in $\{0,1\}$, and $S$ and
$T$ agree under every grouping up to a permutation of each group's local basis. Over every field,
$S^{\otimes3}\ge T^{\otimes2}$ and $T^{\otimes3}\ge S^{\otimes2}$, and for all $\pi\in\Sym$ and
$m,h\in\NN$ each of $S^{\otimes m}\ge(\pi\cdot T)^{\otimes h}$ and
$T^{\otimes m}\ge(\pi\cdot S)^{\otimes h}$ implies $6nh\le(4n+2)m$.
\end{proposition}

\begin{proof}
The tensors are well defined by \cref{lem:admbasic}. The entries of every $\kappa_t$ lie in
$\{0,1\}$, hence so do those of row tensors and of their direct sums. Agreement under groupings is
\cref{prop:merge} together with (A1). The restrictions follow from \cref{lem:threetwo}. Property
(A6) gives $Q\mink Q\le P\mink P\mink P$, hence $S^{\otimes3}\ge T^{\otimes2}$, and
$P\mink P\le Q\mink Q\mink Q$, hence $T^{\otimes3}\ge S^{\otimes2}$. The implications are
\cref{prop:upper} together with \cref{lem:obstruction}.
\end{proof}

\begin{proposition}[the explicit pair]\label{prop:explicit}
Let $n\ge1$ and $j=\lceil n/3\rceil$, and let $S_j$ and $T_j$ be the tensors of
\cref{def:tensors}, for any enumerations of $P_j$ and $Q_j$. Then $S_j$ and $T_j$ have all entries in
$\{0,1\}$ and the properties (i) and (ii) of \cref{thm:bounds} for this $n$.
\end{proposition}

\begin{proof}
Put $n'=3j\ge n$. By \cref{lem:admissible} the pair $(P_j,Q_j)$ is admissible for $n'$, and
\cref{prop:tensors} shows that $S_j$ and $T_j$ have all the required properties, except that the
implications read $6n'h\le(4n'+2)m$. \Cref{lem:budget}(iii) turns these into $6nh\le(4n+2)m$.
\end{proof}

\begin{proof}[Proof of \cref{thm:bounds}]
Take the tensors of \cref{prop:explicit}.
\end{proof}

\begin{proposition}[the bound for $n'=3\lceil n/3\rceil$]\label{prop:multiple}
Let $n\ge1$, $j=\lceil n/3\rceil$ and $n'=3j$, and let $S_j$ and $T_j$ be the tensors of
\cref{def:tensors}, for any enumerations of $P_j$ and $Q_j$.
\begin{enumerate}[label=(\roman*)]
\item For every field $\KK$, every $\pi\in\Sym$ and all $m,h\in\NN$, each of
$S_j^{\otimes m}\ge(\pi\cdot T_j)^{\otimes h}$ and $T_j^{\otimes m}\ge(\pi\cdot S_j)^{\otimes h}$
implies $6n'h\le(4n'+2)m$, and
\[
\max_{\pi\in\Sym}\rate_\KK(S_j,\pi\cdot T_j)\le\frac23+\frac1{3n'},\qquad
\max_{\pi\in\Sym}\rate_\KK(T_j,\pi\cdot S_j)\le\frac23+\frac1{3n'}.
\]
\item If $3$ does not divide $n$, then every $(m,h)\in\NN^2$ with $6n'h\le(4n'+2)m$ satisfies
$6nh\le(4n+2)m$, while $m=3n$ and $h=2n+1$ satisfy $6nh\le(4n+2)m$ but not $6n'h\le(4n'+2)m$, and
$2/3+1/(3n')<2/3+1/(3n)$.
\item For $n=1$, $2/3+1/(3n')=7/9$ and $2/3+1/(3n)=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a given $n$ the proof of \cref{prop:explicit} uses the tensors $S_j$ and $T_j$ with
$j=\lceil n/3\rceil$, and for them it gives the bound $6n'h\le(4n'+2)m$ with $n'=3j$, which is the
first part of (i). Since $6n'h\le(4n'+2)m$ is equivalent to $3n'h\le(2n'+1)m$, \cref{lem:ratebounds}
gives the bounds on the rates, because $(2n'+1)/(3n')=2/3+1/(3n')$. The bound $6n'h\le(4n'+2)m$
implies that of \cref{thm:bounds} by \cref{lem:budget}(iii), and when $3$ does not divide $n$ it is
strictly stronger: then $n<n'$, and $m=3n$ and $h=2n+1$ satisfy $6nh=(4n+2)m$, while
$6n'h-(4n'+2)m=6(n'-n)>0$. Also $1/(3n')<1/(3n)$ since $n<n'$. Part (iii) is the computation
$2/3+1/9=7/9$ and $2/3+1/3=1$.
\end{proof}

\begin{proposition}[the rates exceed two thirds]\label{prop:strict}
Let $(P,Q)$ be admissible for some $n\ge1$, and let $S=\LT P$ and $T=\LT Q$ be the tensors of
\cref{prop:tensors}. Then $\rate_\KK(S,T)>2/3$ and $\rate_\KK(T,S)>2/3$ for every field $\KK$. In
particular, for every $n\ge1$ and $j=\lceil n/3\rceil$ the tensors $S_j$ and $T_j$ of \cref{def:tensors},
for any enumerations of $P_j$ and $Q_j$, satisfy
$\rate_\KK(S_j,T_j)>2/3$ and $\rate_\KK(T_j,S_j)>2/3$ for every field $\KK$.
\end{proposition}

\begin{proof}
All restrictions below are over $\KK$. Isomorphic tensors restrict to each other
(\cref{lem:coord}), and restriction is transitive (\cref{lem:resbasic}).

We first record three facts about tensor products. If $U\ge U'$ by maps $A_i$ and
$\tilde U\ge\tilde U'$ by maps $\tilde A_i$, then $U\boxtimes\tilde U\ge U'\boxtimes\tilde U'$ by
the maps $((y,\tilde y),(x,\tilde x))\mapsto A_i(y,x)\tilde A_i(\tilde y,\tilde x)$, since the
defining sum factorises. Applied repeatedly, this gives $U^{\otimes k}\ge U'^{\otimes k}$ whenever
$U\ge U'$. Finally, reindexing the copies gives $(U^{\otimes a})^{\otimes b}\cong U^{\otimes ab}$
and $U^{\otimes a}\boxtimes U^{\otimes b}\cong U^{\otimes(a+b)}$.

Let $N=|P|=|Q|$. By (A2) and (A3) the multiset $P$ contains the four distinct multigraphs
$\Tri n0$, $\Tri n2$, $\Tri n3$ and $\Anc n$, so $N\ge4$ and $N^2<N^3$. By (A6),
$Q\mink Q\le P\mink P\mink P$, and the proof of \cref{lem:threetwo} gives isomorphisms
$S^{\otimes3}\cong\bigoplus_{\phi\in[N]^{[3]}}\RT{\ell_\phi}$ and
$T^{\otimes2}\cong\bigoplus_{\phi'\in[N]^{[2]}}\RT{\ell'_{\phi'}}$ together with an injection
$\epsilon\colon[N]^{[2]}\to[N]^{[3]}$ such that
$\RT{\ell_{\epsilon(\phi')}}\ge\RT{\ell'_{\phi'}}$ for every $\phi'$. Since $N^2<N^3$, some flag
$\phi_0\in[N]^{[3]}$ is not a value of $\epsilon$. Let $J$ be the common local index set of the
blocks $\RT{\ell'_{\phi'}}$, and let $E_J$ be the tensor on $J$ with value $1$ at $(0,0,0,0)$ and
$0$ elsewhere. Every $\kappa_t$ takes the value $1$ at $(0,0,0,0)$, so \cref{lem:coord} with
$\psi_i\equiv0$ and $\omega_i(z)=\iv{z=0}$ gives $\RT{\ell_{\phi_0}}\ge E_J$. Let
$F'=[N]^{[2]}\sqcup\{\ast\}$, put $B'_{\phi'}=\RT{\ell'_{\phi'}}$ for $\phi'\in[N]^{[2]}$ and
$B'_\ast=E_J$, and extend $\epsilon$ injectively by $\epsilon(\ast)=\phi_0$. \Cref{lem:dsum}(ii)
gives
\[
S^{\otimes3}\ge\mathcal B:=\bigoplus_{\phi\in F'}B'_\phi .
\]

Let $k\ge1$. By \cref{lem:dsum}(iv),
$\mathcal B^{\otimes k}\cong\bigoplus_{\psi\in F'^{[k]}}\boxtimes_{t\in[k]}B'_{\psi(t)}$. Let $F''$ be the
set of sequences $\psi$ that take the value $\ast$ at exactly one place $t_0$. Such a $\psi$
corresponds to the pair $(t_0,\bar\phi)$, where $\bar\phi\in \mathcal F:=([N]^{[2]})^{[k-1]}$ lists the other values
of $\psi$ in order. Inserting the coordinate $0$ at the place $t_0$, with weights $1$,
\cref{lem:coord} gives $\boxtimes_tB'_{\psi(t)}\ge G_{\bar\phi}:=\boxtimes_{t'\in[k-1]}\RT{\ell'_{\bar\phi(t')}}$,
because $E_J(0,0,0,0)=1$. \Cref{lem:dsum}(ii), applied to the inclusion of $F''$ into $F'^{[k]}$,
gives
\[
\mathcal B^{\otimes k}\ge\bigoplus_{(t_0,\bar\phi)\in[k]\times\mathcal F}G_{\bar\phi} .
\]
Let $\langle k\rangle$ be the tensor on $[k]$ with $\langle k\rangle(x)=\iv{x_0=x_1=x_2=x_3}$, and let
$C=\bigoplus_{\bar\phi\in\mathcal F}G_{\bar\phi}$. Through the bijection
$([k]\times\mathcal F)\times J^{[k-1]}\to[k]\times(\mathcal F\times J^{[k-1]})$ the last direct sum is the tensor
$\langle k\rangle\boxtimes C$, directly from \cref{def:tensor}(v). By \cref{lem:dsum}(iv), $C$ is isomorphic to
$\bigl(\bigoplus_{\phi'}\RT{\ell'_{\phi'}}\bigr)^{\otimes(k-1)}$, which restricts to
$(T^{\otimes2})^{\otimes(k-1)}\cong T^{\otimes(2k-2)}$ by the facts on tensor products above.

Let $I$ be the local index set of $T$ and put $k=|I|^9$, so that $k\ge1$. The tensor $T^{\otimes3}$
lives on $I^{[3]}$, which has $|I|^3$ elements, so the triples $(a,b,c)$ of elements of $I^{[3]}$
can be enumerated as $(a_l,b_l,c_l)_{l\in[k]}$. Define $A_0(y,l)=\iv{y=a_l}$,
$A_1(y,l)=\iv{y=b_l}$, $A_2(y,l)=\iv{y=c_l}$ and $A_3(y,l)=T^{\otimes3}(a_l,b_l,c_l,y)$. Then
\[
\sum_{x\in[k]^4}\Bigl(\prod_iA_i(y_i,x_i)\Bigr)\langle k\rangle(x)=\sum_{l\in[k]}\prod_iA_i(y_i,l)
=T^{\otimes3}(y),
\]
because exactly one $l$ has $(a_l,b_l,c_l)=(y_0,y_1,y_2)$. So $\langle k\rangle\ge T^{\otimes3}$. Combining the
steps with these facts,
\[
S^{\otimes3k}\cong(S^{\otimes3})^{\otimes k}\ge \mathcal B^{\otimes k}\ge \langle k\rangle\boxtimes C
\ge T^{\otimes3}\boxtimes T^{\otimes(2k-2)}\cong T^{\otimes(2k+1)},
\]
and \cref{lem:ratebounds} gives $\rate_\KK(S,T)\ge(2k+1)/(3k)>2/3$. The same argument with $P$ and
$Q$ exchanged, which uses $P\mink P\le Q\mink Q\mink Q$ from (A6) and the four distinct members
$\Tri n1$, $\Tri n2$, $\Tri n3$ and $\Anc n$ of $Q$, gives $\rate_\KK(T,S)>2/3$. The last sentence of
the statement follows from \cref{lem:admissible}.
\end{proof}

\begin{proof}[Proof of \cref{thm:limit}]
For $k\in\NN$ let $I_k$, $S_k$ and $T_k$ be given by \cref{thm:bounds} for $n=k+1$. Agreement under
groupings is part of that theorem. Fix a field $\KK$. Since $S_k^{\otimes3}\ge T_k^{\otimes2}$,
\cref{lem:ratebounds} gives $\rate_\KK(S_k,T_k)\ge2/3$, and in the same way
$\rate_\KK(T_k,S_k)\ge2/3$. For every $\pi\in\Sym$, including the identity,
the restriction $S_k^{\otimes m}\ge(\pi\cdot T_k)^{\otimes h}$ implies $6(k+1)h\le(4k+6)m$, that is,
$3(k+1)h\le(2k+3)m$, so \cref{lem:ratebounds} gives
\[
\rate_\KK(S_k,\pi\cdot T_k)\le\frac{2k+3}{3(k+1)}=\frac23+\frac1{3(k+1)},
\]
and the same holds for $\rate_\KK(T_k,\pi\cdot S_k)$. Hence
$2/3\le\rate_\KK(S_k,T_k)\le\max_\pi\rate_\KK(S_k,\pi\cdot T_k)\le2/3+1/(3(k+1))$, and similarly in
the other direction. Both bounds tend to $2/3$ in $[0,\infty]$, which proves all four limits.
\end{proof}

\begin{proof}[Proof of \cref{cor:rates}]
Take $I$, $S$ and $T$ from \cref{thm:bounds}. The lower bounds follow from
$S^{\otimes3}\ge T^{\otimes2}$, $T^{\otimes3}\ge S^{\otimes2}$ and \cref{lem:ratebounds}, and the
middle inequalities hold because the identity is one of the permutations. For every $\pi$, the
implication $S^{\otimes m}\ge(\pi\cdot T)^{\otimes h}\Rightarrow3nh\le(2n+1)m$ and
\cref{lem:ratebounds} give $\rate_\KK(S,\pi\cdot T)\le(2n+1)/(3n)=2/3+1/(3n)$, and the same argument
applies with $S$ and $T$ exchanged.
\end{proof}

\begin{proof}[Proof of \cref{cor:sequence}]
For $k\in\NN$ take the tensors of \cref{cor:rates} for $n=k+1$. Their entries lie in $\{0,1\}$,
they agree under every grouping, and they satisfy the stated bounds. The lower bound $2/3$ and the
upper bound $2/3+1/(3k+3)$, which tends to $2/3$, give all conclusions of \cref{thm:limit}.
\end{proof}

\section{Conversion after merging two parties}\label{sec:pairs}

This section proves \cref{thm:pairs,thm:fourcopies,cor:threecopies}. Throughout the section
$p\in\NN$, all index sets are finite, and tensors are $p$-party tensors in the sense of
\cref{def:ptensor}. For a set $I$ and a commutative semiring $R$, a \emph{family of vectors} is a
tuple $w=(w_k)_{k\in[p]}$ with $w_k\in R^I$. For $u\in R^I$ the family $w[k\mapsto u]$ is $w$ with
$w_k$ replaced by $u$, and $w[i\mapsto u,\,j\mapsto u']$ is $(w[i\mapsto u])[j\mapsto u']$. In the
same way $x[i\mapsto a,\,j\mapsto b]$ is the tuple $x\in I^{[p]}$ with $x_i$ replaced by $a$ and then
$x_j$ replaced by $b$. For $a\in I$ the unit vector $e_a\in R^I$ is given by $e_a(c)=\iv{c=a}$. If
$F$ is a field that is an algebra over the field $\KK$ and $X$ is a tensor over $\KK$, then $X_F$ is
the tensor over $F$ obtained by applying the map $\KK\to F$ to the entries of $X$, and the same
notation is used for matrices.

The proof of \cref{thm:pairs} runs as follows. Let $Q$ be the largest rank of a slice matrix of
$S_F$ for an algebraic closure $F$ of $\KK$, a matrix between two parties obtained by contracting
the other parties with vectors (\cref{def:pm-ctr,lem:pm-max}). Every flattening rank of $S$ is at
most $Q^{p-1}$ (\cref{lem:pm-partial}), so the flattening ranks of $T$ are at most $Q^{p-1}$ as well
(\cref{lem:pm-flat}), and the values of $S$ are linear combinations of the values on at most
$Q^{p-2}$ rows at one party (\cref{lem:pm-rows}). A further power $S^{\otimes M}$ has a slice matrix
over $\KK$ of rank at least $Q^{(2p-3)n}$ (\cref{lem:pm-power,lem:pm-descent}), and this matrix
carries out the joint map on the merged pair of parties in a restriction of $S^{\otimes n}$ to
$T^{\otimes n}$ after merging (\cref{lem:pm-simulate,prop:pm-main}).

\subsection{Contractions and slice matrices}

\begin{definition}[contractions, slice matrices, spanning rows]\label{def:pm-ctr}
Let $R$ be a commutative semiring, $X$ a tensor on $I$ over $R$ and $i,j\in[p]$.
\begin{enumerate}[label=(\roman*)]
\item For a family of vectors $w$ in $R^I$, the \emph{contraction} of $X$ with $w$ is
$\langle X,w\rangle=\sum_{x\in I^{[p]}}X(x)\prod_{k\in[p]}w_k(x_k)$.
\item The \emph{slice matrix} $\operatorname{sl}_{ij}(X;w)$ is the $I\times I$ matrix whose entry at
$(a,b)$ is $\langle X,w[i\mapsto e_a,\,j\mapsto e_b]\rangle$.
\item For a set $A\subseteq[p]$ of parties, the \emph{partial flattening}
$\operatorname{pf}_{i,A}(X;w)$ is the $I\times I^{[p]}$ matrix whose entry at $(a,z)$ is the
contraction of $X$ with the family $v$ given by $v_k=e_a$ if $k=i$, $v_k=e_{z_k}$ if $k\ne i$ and
$k\in A$, and $v_k=w_k$ otherwise. The matrix $\flt_k(X)$ is defined by the formula of
\cref{def:ptensor}(iv).
\item If $R$ is a field and $m\in\NN$, then $X$ has \emph{slice ranks at most $m$} if
$\rk\operatorname{sl}_{ij}(X;w)\le m$ for all parties $i\ne j$ and all families of vectors $w$.
\item Let $\Theta$ be a finite set, $\varepsilon\colon\Theta\to I$ and $\Gamma\colon I\times I\to R^{\Theta\times I}$.
The tensor $X$ has \emph{spanning rows} $(\varepsilon,\Gamma)$ for $(i,j)$ if
\[
X(x)=\sum_{(t,c)\in\Theta\times I}\Gamma(x_i,x_j)(t,c)\,X\bigl(x[i\mapsto \varepsilon(t),\,j\mapsto c]\bigr)
\qquad(x\in I^{[p]}).
\]
\end{enumerate}
\end{definition}

\begin{lemma}[contractions]\label{lem:pm-contract}
Let $R$ be a commutative semiring and $X$ a tensor on $I$ over $R$.
\begin{enumerate}[label=(\roman*)]
\item For every $x\in I^{[p]}$, $\langle X,(e_{x_k})_{k\in[p]}\rangle=X(x)$.
\item For every family of vectors $w$ and every party $k$, the map $u\mapsto\langle X,w[k\mapsto
u]\rangle$ from $R^I$ to $R$ is $R$-linear, and $\langle X,w\rangle=\sum_{c\in I}w_k(c)\,\langle
X,w[k\mapsto e_c]\rangle$.
\item For $M\in\NN$ and vectors $v_{k,t}\in R^I$, $k\in[p]$, $t\in[M]$, the contraction of
$X^{\otimes M}$ with the family $\bigl(y\mapsto\prod_{t\in[M]}v_{k,t}(y(t))\bigr)_{k\in[p]}$ equals
$\prod_{t\in[M]}\langle X,(v_{k,t})_{k\in[p]}\rangle$.
\item If $R=\KK$ is a field, then for all parties $i,j$, every family of vectors $u$ in $\KK^I$ and
every $M\in\NN$, $\operatorname{sl}_{ij}\bigl(X^{\otimes M};(u_k^{\otimes M})_k\bigr)=
\operatorname{sl}_{ij}(X;u)^{\otimes M}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) only the term of $x$ survives. In (ii) the contraction is
$\sum_xu(x_k)\,X(x)\prod_{l\ne k}w_l(x_l)$, which is linear in $u$, and $w_k=\sum_cw_k(c)e_c$. For
(iii), expanding the product over $t$ of the sums $\sum_{x\in I^{[p]}}X(x)\prod_kv_{k,t}(x_k)$ gives a
sum over maps $[M]\to I^{[p]}$, which correspond bijectively to tuples $y\in(I^{[M]})^{[p]}$, and the
term of $y$ is $X^{\otimes M}(y)\prod_k\prod_tv_{k,t}(y_k(t))$. For (iv), $e_A=e_A^{\otimes M}$ in the
sense that $e_A(y)=\prod_t e_{A(t)}(y(t))$ for $A,y\in I^{[M]}$, so the entry at $(A,B)$ of the left
side is the contraction of (iii) with $v_{k,t}$ the vectors of $u[i\mapsto e_{A(t)},\,j\mapsto
e_{B(t)}]$, which is $\prod_t\operatorname{sl}_{ij}(X;u)(A(t),B(t))$.
\end{proof}

\begin{lemma}[restriction after merging]\label{lem:pm-merge}
Let $R$ be a commutative semiring.
\begin{enumerate}[label=(\roman*)]
\item If $S\ge_{ij}T$ for $p$-party tensors $S$ on $I$ and $T$ on $J$ over $R$, then
$S^{\otimes n}\ge_{ij}T^{\otimes n}$ for every $n\in\NN$, and $S\ge_{ji}T$.
\item Let $S$ and $T$ be four-party tensors on $I$ over $R$ and
$\chi\colon\{0,1,2,3\}\to\{0,1,2,3\}$ a map, which need not be a grouping. If $S$ and $T$ agree
under $\chi$ up to a permutation of each group's local basis, in the sense of the condition of
\cref{def:grouping}, then so do $T$ and $S$.
\item Let $S$ and $T$ be four-party tensors on $I$ over $R$ that agree under every grouping of the
four parties into fewer groups, up to a permutation of each group's local basis. Then $S\ge_{ij}T$
for all parties $i\ne j$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first claim of (i), let $H$ and $(A_k)_k$ be as in \cref{def:ptensor}(iii). Writing
$T^{\otimes n}(y)$ as the product over $t\in[n]$ of the sums that express $T((y_k(t))_k)$ and
expanding gives the restriction with the maps $H^{(n)}((a,b),(c,d))=\prod_tH((a(t),b(t)),(c(t),d(t)))$
and $A_k^{(n)}(y,x)=\prod_tA_k(y(t),x(t))$. For the second, the maps
$H'((a,b),(c,d))=H((b,a),(d,c))$ and $(A_k)_k$ show $S\ge_{ji}T$.

For (ii), if $T(x)=S(y)$ with $y|_{\chi^{-1}(\gamma)}=\sigma_\gamma(x|_{\chi^{-1}(\gamma)})$, then
$S(x')=T(x)$ for every $x'$, where $x|_{\chi^{-1}(\gamma)}=\sigma_\gamma^{-1}(x'|_{\chi^{-1}(\gamma)})$,
so the permutations $\sigma_\gamma^{-1}$ show the agreement of $T$ and $S$ under $\chi$.

For (iii), fix $i\ne j$ and let $\chi(j)=i$ and $\chi(k)=k$ for $k\ne j$. Then $\chi(i)=\chi(j)$, so
$\chi$ is a grouping, with the group $\{i,j\}$ and the groups $\{k\}$ for $k\notin\{i,j\}$. Let
$(\sigma_\gamma)_\gamma$ be the permutations given by the hypothesis, and for $x\in I^4$ let $g(x)\in
I^4$ be the tuple $y$ of \cref{def:grouping}, so that $T(x)=S(g(x))$. The entries $g(x)_i$ and
$g(x)_j$ depend only on $(x_i,x_j)$, and $g(x)_k$ for $k\notin\{i,j\}$ depends only on $x_k$. Write
$g_{ij}(a,b)=(g(x)_i,g(x)_j)$ for any $x$ with $(x_i,x_j)=(a,b)$, and $g_k(c)=g(x)_k$ for any $x$ with
$x_k=c$. Put $H((a,b),(c,d))=\iv{(c,d)=g_{ij}(a,b)}$ and $A_k(c,c')=\iv{c'=g_k(c)}$. In the sum of
\cref{def:ptensor}(iii) for $y=x$ only the term $g(x)$ is nonzero, and it equals $S(g(x))=T(x)$.
\end{proof}

\subsection{Matrices and flattenings}

\begin{lemma}[matrices]\label{lem:pm-matrix}
Let $\KK$ be a field.
\begin{enumerate}[label=(\roman*)]
\item For every homomorphism of fields $f\colon\KK\to F$ and every matrix $A$ over $\KK$, the matrix
$f(A)$ obtained by applying $f$ to the entries has $\rk f(A)=\rk A$.
\item For matrices $A_t$ of the same size, $t\in s$, with $s$ a finite set,
$\rk\sum_{t\in s}A_t\le\sum_{t\in s}\rk A_t$.
\item Every matrix $A$ of rank $r$ over a field has an $r\times r$ submatrix with nonzero
determinant, and if a matrix $A$ has an $r\times r$ submatrix with nonzero determinant, then
$r\le\rk A$.
\item For every matrix $C$ over $\KK$ and every finite set $\Lambda$ with $|\Lambda|\le\rk C$ there
are matrices $N_1$ with rows indexed by $\Lambda$ and $N_2$ with columns indexed by $\Lambda$ such
that $N_1CN_2=\mathbf 1_\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) take $P$, $E$ and $V$ from \cref{lem:ranksupport} for $A$, with $r=\rk A$. Then
$f(P)f(E)f(A)=f(A)$ shows $\rk f(A)\le r$, and $f(E)f(A)f(V)=\mathbf 1_{[r]}$ shows $r\le\rk f(A)$.
For (ii), the column space of a sum is contained in the sum of the column spaces. For (iii), choose
$r$ rows that form a basis of the row space and then $r$ linearly independent columns of the
submatrix formed by these rows. Conversely the rank of a submatrix is at most the rank of the
matrix. For (iv) take $E$ and $V$ from \cref{lem:ranksupport} for $C$, with $EC V=\mathbf 1_{[r]}$, and
an injective map $\epsilon\colon\Lambda\to[r]$. The rows of $E$ and the columns of $V$ indexed by
$\epsilon(\Lambda)$ give $N_1$ and $N_2$.
\end{proof}

\begin{lemma}[flattening ranks]\label{lem:pm-flat}
Let $\KK$ be a field.
\begin{enumerate}[label=(\roman*)]
\item For every tensor $X$ on $I$, every party $k$ and every $n\in\NN$,
$\rk\flt_k(X^{\otimes n})=(\rk\flt_k(X))^n$.
\item Let $S$ be a tensor on $I$ and $T$ a tensor on $J$. If $S\ge_{jk}T$ and $i\ne j$, $i\ne k$,
then $\rk\flt_i(T)\le\rk\flt_i(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $\flt_k(X^{\otimes n})$ is $\flt_k(X)^{\otimes n}$ with its columns reordered by the
bijection $(I^{[n]})^{[p]\setminus\{k\}}\to(I^{[p]\setminus\{k\}})^{[n]}$, and \cref{lem:kron}(ii)
gives the claim.

For (ii), if $J$ is empty, then $\flt_i(T)$ has no rows. If $I$ is empty, then every sum over
$I^{[p]}$ is empty and $\flt_i(T)=0$. Otherwise fix $b_0\in J$ and $c_0\in I$, and let $H$ and
$(A_l)_l$ be as in \cref{def:ptensor}(iii) for $S\ge_{jk}T$. For a column index $r$ of $\flt_i(S)$
let $x^r\in I^{[p]}$ be given by $x^r_i=c_0$ and $x^r_l=r_l$ for $l\ne i$, and define $y^{r'}\in
J^{[p]}$ in the same way from $b_0$ and a column index $r'$ of $\flt_i(T)$. Since $i\notin\{j,k\}$,
the factor $A_i(y_i,x_i)$ occurs in the product, and
\[
\flt_i(T)=A_i\,\flt_i(S)\,N,\qquad N(r,r')=H\bigl((y^{r'}_j,y^{r'}_k),(x^r_j,x^r_k)\bigr)
\prod_{l\notin\{i,j,k\}}A_l(y^{r'}_l,x^r_l),
\]
where $A_i$ is read as a $J\times I$ matrix. The rank of a product is at most the rank of each
factor.
\end{proof}

\begin{lemma}[maximal slice matrices]\label{lem:pm-max}
Let $F$ be a field and $X$ a tensor on $I$ over $F$.
\begin{enumerate}[label=(\roman*)]
\item If $p\ge2$, there are parties $i\ne j$ and a family of vectors $w$ such that $X$ has slice ranks
at most $\rk\operatorname{sl}_{ij}(X;w)$.
\item If $i\ne j$, $X$ has slice ranks at most $\rk\operatorname{sl}_{ij}(X;w)$, and $X(x)\ne0$ for
some $x\in I^{[p]}$, then $\rk\operatorname{sl}_{ij}(X;w)\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), all ranks of slice matrices are at most $|I|$, and the parties $0\ne1$ exist, so the set of
these ranks for $i\ne j$ is a nonempty bounded set of natural numbers and has a largest element. For
(ii), by \cref{lem:pm-contract}(i) the slice matrix $\operatorname{sl}_{ij}(X;(e_{x_k})_k)$ has the
entry $X(x)\ne0$ at $(x_i,x_j)$, so it has a nonzero $1\times1$ submatrix and rank at least $1$ by
\cref{lem:pm-matrix}(iii), and its rank is at most $\rk\operatorname{sl}_{ij}(X;w)$ by hypothesis.
\end{proof}

\subsection{Flattening ranks and spanning rows from slice ranks}

\begin{lemma}[subspaces]\label{lem:pm-cover}
Let $F$ be a field, $\mathcal V$ a vector space over $F$, $\iota$ a set and
$(P_a)_{a\in\iota}$ subspaces of $\mathcal V$.
\begin{enumerate}[label=(\roman*)]
\item If $\iota$ is finite, there is $s\subseteq\iota$ with
$P_a\subseteq\sum_{b\in s}P_b$ for every $a\in\iota$ and $P_a\not\subseteq\sum_{b\in s\setminus\{a\}}P_b$
for every $a\in s$.
\item If $\mathcal V$ is finite-dimensional, $\dim P_a\le m$ for every $a\in\iota$ and
$s\subseteq\iota$ is finite, then $\dim\sum_{a\in s}P_a\le|s|\,m$.
\item Let $\mathcal V$ be finite-dimensional, $s\subseteq\iota$ finite, and let $f_a\in P_a$ for
$a\in\iota$ with $f_a\notin\sum_{b\in s\setminus\{a\}}P_b$ for every $a\in s$. Then
$|s|\le\dim\operatorname{span}\{f_a:a\in\iota\}$.
\item Let $F$ be infinite, $I$ a set, $s$ a finite set, $A\subseteq[p]$, $w^0$ a family of vectors
in $F^I$, and for $b\in s$ let $\Phi_b$ be a map from families of vectors in $F^I$ to $\mathcal V$
and $O_b$ a subspace of $\mathcal V$. Suppose that $u\mapsto\Phi_b(w[k\mapsto u])$ is $F$-linear for
all $b\in s$, $k\in A$ and families $w$, and that for every $b\in s$ there is a family $w$ with
$w_k=w^0_k$ for $k\notin A$ and $\Phi_b(w)\notin O_b$. Then there is one family $w$ with
$w_k=w^0_k$ for $k\notin A$ and $\Phi_b(w)\notin O_b$ for every $b\in s$.
\item Let $I$ be finite, $A\subseteq[p]$, $w^0$ a family of vectors in $F^I$, $\Phi$ a map from
families of vectors in $F^I$ to $\mathcal V$ such that $u\mapsto\Phi(w[k\mapsto u])$ is $F$-linear
for all $k\in A$ and families $w$, and $P$ a subspace of $\mathcal V$. If $\Phi(w)\in P$ for every
family $w$ with $w_k=w^0_k$ for $k\notin A$ and $w_k$ a unit vector for $k\in A$, then
$\Phi(w)\in P$ for every family $w$ with $w_k=w^0_k$ for $k\notin A$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) take $s$ of least cardinality among the subsets with $P_a\subseteq\sum_{b\in s}P_b$ for every
$a$; if $P_a\subseteq\sum_{b\in s\setminus\{a\}}P_b$ for some $a\in s$, then $s\setminus\{a\}$ would be
a smaller such subset. Part (ii) follows by induction on $|s|$ from $\dim(P+P')\le\dim P+\dim P'$.
For (iii), the vectors $f_a$ with $a\in s$ are linearly independent, since a vector $f_a$ in the span
of the others would lie in $\sum_{b\in s\setminus\{a\}}P_b$.

For (iv) we argue by induction on $A$, for all $w^0$ at once. For $A=\emptyset$ every admissible
family is $w^0$. Let $A=A'\cup\{k\}$ with $k\notin A'$, and for $b\in s$ choose a family $w^b$ as in
the hypothesis. The set of $u\in F^I$ with $\Phi_b(w^b[k\mapsto u])\in O_b$ is a subspace, the
preimage of $O_b$ under a linear map, and it does not contain $w^b_k$. A vector space over an infinite
field is not the union of finitely many proper subspaces, so some $u$ lies outside all these
subspaces. The families $w^b[k\mapsto u]$ agree with $w^0[k\mapsto u]$ outside $A'$, and the induction
hypothesis for $A'$ and $w^0[k\mapsto u]$ gives the family.

For (v) we argue by induction on $A$, for all $w^0$ and $w$ at once. For $A=\emptyset$ the claim is
the hypothesis. Let $A=A'\cup\{k\}$ with $k\notin A'$. By linearity
$\Phi(w)=\sum_{c\in I}w_k(c)\,\Phi(w[k\mapsto e_c])$, and the induction hypothesis for $A'$ and
$w^0[k\mapsto e_c]$ shows $\Phi(w[k\mapsto e_c])\in P$ for every $c$.
\end{proof}

\begin{lemma}[partial flattenings]\label{lem:pm-partial}
Let $F$ be an infinite field and $X$ a tensor on $I$ over $F$ with slice ranks at most $m$.
\begin{enumerate}[label=(\roman*)]
\item For every party $i$, every set $A\subseteq[p]$ with $i\notin A$ and every family of vectors
$w$, $\rk\operatorname{pf}_{i,A}(X;w)\le m^{|A|}$.
\item For every party $i$, $\rk\flt_i(X)\le m^{p-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), if $I$ is empty the matrix has no rows. Otherwise we argue by induction on $A$, for all $w$
at once. For $A=\emptyset$ all columns of $\operatorname{pf}_{i,\emptyset}(X;w)$ equal the vector
$a\mapsto\langle X,w[i\mapsto e_a]\rangle$, so the rank is at most $1$. Let $A=A'\cup\{k\}$ with
$k\notin A'$, so that $k\ne i$ and $i\notin A'$. For $b\in I$ let $P_b$ be the column space of
$\operatorname{pf}_{i,A'}(X;w[k\mapsto e_b])$, which has dimension at most $m^{|A'|}$ by induction, and
take $s$ from \cref{lem:pm-cover}(i). The column $z$ of $\operatorname{pf}_{i,A}(X;w)$ is the column
$z$ of $\operatorname{pf}_{i,A'}(X;w[k\mapsto e_{z_k}])$, which lies in $P_{z_k}$, so by
\cref{lem:pm-cover}(ii) the rank of $\operatorname{pf}_{i,A}(X;w)$ is at most $|s|\,m^{|A'|}$. It
remains to show $|s|\le m$.

If $v$ is a family with $v_l=w_l$ for $l\notin A'$ and $v_l=e_{c_l}$ for $l\in A'$, then the column
$b$ of $\operatorname{sl}_{ik}(X;v)$ equals the column $c$ of $\operatorname{pf}_{i,A'}(X;w[k\mapsto
e_b])$, and it lies in $P_b$. The column $b$ of $\operatorname{sl}_{ik}(X;v)$ is linear in $v_l$ for
every $l\in A'$ by \cref{lem:pm-contract}(ii). For $b\in s$ the space $P_b$ is not contained in
$O_b=\sum_{c\in s\setminus\{b\}}P_c$, so some column of
$\operatorname{pf}_{i,A'}(X;w[k\mapsto e_b])$ lies outside $O_b$, and it is the column $b$ of
$\operatorname{sl}_{ik}(X;v)$ for a family $v$ of the form above. By \cref{lem:pm-cover}(iv) there is
a family $w'$ with $w'_l=w_l$ for $l\notin A'$ such that the column $b$ of
$\operatorname{sl}_{ik}(X;w')$ lies outside $O_b$ for every $b\in s$, and by \cref{lem:pm-cover}(v)
it lies in $P_b$ for every $b$. By \cref{lem:pm-cover}(iii), $|s|$ is at most the dimension of the
column space of $\operatorname{sl}_{ik}(X;w')$, which is at most $m$ as $i\ne k$.

For (ii), if $I$ is empty the matrix has no rows. Otherwise fix $c_0\in I$. By
\cref{lem:pm-contract}(i), $\flt_i(X)$ is the submatrix of
$\operatorname{pf}_{i,[p]\setminus\{i\}}(X;0)$ formed by the columns $z$ with $z_i=c_0$, and (i)
gives the bound $m^{p-1}$.
\end{proof}

\begin{lemma}[spanning rows]\label{lem:pm-rows}
\begin{enumerate}[label=(\roman*)]
\item Let $F$ be an infinite field, $X$ a tensor on $I$ over $F$ with slice ranks at most $m$, and
$i\ne j$. There are a set $s\subseteq I$ with $|s|\le m^{p-2}$ and a map
$\Gamma\colon I\times I\to F^{s\times I}$ such that $X$ has spanning rows $(\iota_s,\Gamma)$ for
$(i,j)$, where $\iota_s\colon s\to I$ is the inclusion.
\item Let $\KK$ be a field, $F$ an infinite field that is a $\KK$-algebra, $S$ a tensor on $I$ over
$\KK$ such that $S_F$ has slice ranks at most $m$, and $i\ne j$. There are a set $s\subseteq I$ with
$|s|\le m^{p-2}$ and a map $\Gamma\colon I\times I\to\KK^{s\times I}$ such that $S$ has spanning rows
$(\iota_s,\Gamma)$ for $(i,j)$.
\item Let $R$ be a commutative semiring. If a tensor $X$ over $R$ has spanning rows $(\varepsilon,\Gamma)$ for
$(i,j)$ with $\varepsilon\colon\Theta\to I$, then for every $n\in\NN$ the tensor $X^{\otimes n}$ has spanning
rows $(\varepsilon^{(n)},\Gamma^{(n)})$ for $(i,j)$, where $\varepsilon^{(n)}(q)=(t\mapsto \varepsilon(q(t)))$ for $q\in\Theta^{[n]}$
and $\Gamma^{(n)}(a,b)(q,c)=\prod_{t\in[n]}\Gamma(a(t),b(t))(q(t),c(t))$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), for $a,b\in I$ let $f_{a,b}\in F^{I^{[p]}}$ be the row $z\mapsto X(z[i\mapsto a,\,j\mapsto
b])$, let $P_a$ be the span of the $f_{a,b}$ with $b\in I$, and take $s$ from \cref{lem:pm-cover}(i).
For a family $v$ with $v_j=e_c$, the row $a$ of $\operatorname{pf}_{i,[p]\setminus\{i,j\}}(X;v)$ is
$f_{a,c}$ by \cref{lem:pm-contract}(i), and this row is linear in $v_j$. For $a\in s$ some $f_{a,b_a}$
lies outside $O_a=\sum_{c\in s\setminus\{a\}}P_c$. By \cref{lem:pm-cover}(iv) with $A=\{j\}$ and
$w^0=0$ there is a family $u$ such that the row $a$ of $\operatorname{pf}_{i,[p]\setminus\{i,j\}}(X;u)$
lies outside $O_a$ for every $a\in s$, and by \cref{lem:pm-cover}(v) it lies in $P_a$. By
\cref{lem:pm-cover}(iii) and \cref{lem:pm-partial}(i),
$|s|\le\rk\operatorname{pf}_{i,[p]\setminus\{i,j\}}(X;u)\le m^{p-2}$. Every $f_{a,b}$ lies in
$\sum_{c\in s}P_c$, so there are coefficients with $f_{a,b}=\sum_{(c,b')\in s\times I}
\Gamma(a,b)(c,b')f_{c,b'}$. Evaluating at $z=x$ with $(a,b)=(x_i,x_j)$ gives the identity of
\cref{def:pm-ctr}(v).

For (ii) apply (i) to $S_F$, which gives $s$ and $\Gamma'$ with values in $F$. There is a
$\KK$-linear map $\phi\colon F\to\KK$ with $\phi(1)=1$, and applying $\phi$ to the identity of
\cref{def:pm-ctr}(v) for $S_F$, whose values $S(x)$ lie in $\KK$, gives the identity for $S$ with
$\Gamma=\phi\circ\Gamma'$.

For (iii), write $X^{\otimes n}(x)$ as the product over $t$ of the identities for $X$ at
$(x_k(t))_k$ and expand the product of sums, using the bijection between maps
$[n]\to\Theta\times I$ and pairs in $\Theta^{[n]}\times I^{[n]}$.
\end{proof}

\subsection{Slice matrices of powers}

\begin{lemma}[slice matrices of powers]\label{lem:pm-power}
Let $\KK$ be a field, $F$ and $L$ fields that are $\KK$-algebras, $S$ a tensor on $I$ over $\KK$,
$i,j$ parties and $w$ a family of vectors in $F^I$.
\begin{enumerate}[label=(\roman*)]
\item If $\Lambda\subseteq L$ is a finite set with $\rk\operatorname{sl}_{ij}(S_F;w)<|\Lambda|$, then
there is a family of vectors $u$ in $L^I$ with
$\rk\operatorname{sl}_{ij}(S_F;w)\le\rk\operatorname{sl}_{ij}(S_L;u)$.
\item If $\Lambda\subseteq\KK$ is a finite set with $\rk\operatorname{sl}_{ij}(S_F;w)<|\Lambda|$, then
for every $M\in\NN$ there is a family of vectors $v$ in $\KK^{I^{[M]}}$ with
$\bigl(\rk\operatorname{sl}_{ij}(S_F;w)\bigr)^M\le\rk\operatorname{sl}_{ij}(S^{\otimes M};v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) let $r=\rk\operatorname{sl}_{ij}(S_F;w)$ and let $\KK[Z]$ be the polynomial ring in the
variables $Z_{k,c}$ with $(k,c)\in[p]\times I$. Let $G=\operatorname{sl}_{ij}(S_{\KK[Z]};Z)$, where
$Z$ is the family $(c\mapsto Z_{k,c})_k$. Substituting $Z_{k,c}\mapsto u_k(c)$ for a family $u$ in a
field $L'$ that is a $\KK$-algebra turns $G$ into $\operatorname{sl}_{ij}(S_{L'};u)$. In the entry
$\sum_xS(x)\prod_kv_k(x_k)$ of $G$ at $(a,b)$, where $v=Z[i\mapsto e_a,\,j\mapsto e_b]$, only the factor of $k$ can contain a variable $Z_{k,c}$, and it is
either $Z_{k,x_k}$ or a constant, so every entry has degree at most $1$ in each variable, and every
$r\times r$ minor of $G$ has degree at most $r$ in each variable. By \cref{lem:pm-matrix}(iii) there
are $r$ rows and $r$ columns of $\operatorname{sl}_{ij}(S_F;w)$ with nonzero determinant. The
corresponding minor $D$ of $G$ evaluates at $w$ to this determinant, so $D\ne0$, and its image $D_L$ in
$L[Z]$ is nonzero, since $\KK\to L$ is injective. A polynomial over a field whose degree in each
variable is less than $|\Lambda|$ and which vanishes at all points with coordinates in $\Lambda$ is
zero, by induction on the number of variables, because a nonzero polynomial in one variable of
degree less than $|\Lambda|$ has a non-root in $\Lambda$. Hence $D_L(y)\ne0$ for some $y$ with
coordinates in $\Lambda$, so the corresponding minor of $\operatorname{sl}_{ij}(S_L;u)$ with
$u_k(c)=y_{k,c}$ is nonzero, and $r\le\rk\operatorname{sl}_{ij}(S_L;u)$ by
\cref{lem:pm-matrix}(iii).

For (ii), (i) with $L=\KK$ gives a family $u$ in $\KK^I$ with
$\rk\operatorname{sl}_{ij}(S_F;w)\le\rk\operatorname{sl}_{ij}(S;u)$. By \cref{lem:pm-contract}(iv) and
\cref{lem:kron}(ii) the family $v=(u_k^{\otimes M})_k$ satisfies
$\rk\operatorname{sl}_{ij}(S^{\otimes M};v)=(\rk\operatorname{sl}_{ij}(S;u))^M$.
\end{proof}

\begin{lemma}[descent to a finite field]\label{lem:pm-descent}
Let $\KK$ and $F$ be fields, $F$ a $\KK$-algebra, $S$ a tensor on $I$ over $\KK$, $i\ne j$ parties
and $w$ a family of vectors in $F^I$, and put $Q=\rk\operatorname{sl}_{ij}(S_F;w)$. Let $M\in\NN$.
\begin{enumerate}[label=(\roman*)]
\item Let $L$ be a finite field that is a $\KK$-algebra of dimension $Q$ over $\KK$, with $Q<|L|$
and $Q\ge1$. Then there is a family of vectors $v$ in $\KK^{I^{[M]}}$ with
$Q^M\le Q^{p-2}\rk\operatorname{sl}_{ij}(S^{\otimes M};v)$.
\item If $\KK$ is finite and $Q\ge1$, then there is a family of vectors $v$ in $\KK^{I^{[M]}}$ with
$Q^M\le Q^{p-2}\rk\operatorname{sl}_{ij}(S^{\otimes M};v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), \cref{lem:pm-power}(i) with $\Lambda=L$ gives a family $u$ in $L^I$ with
$Q\le\rk\operatorname{sl}_{ij}(S_L;u)$. Let $U_k=u_k^{\otimes M}$. Since
$(S^{\otimes M})_L=(S_L)^{\otimes M}$, \cref{lem:pm-contract}(iv) and \cref{lem:kron}(ii) give
$\rk\operatorname{sl}_{ij}((S^{\otimes M})_L;U)=(\rk\operatorname{sl}_{ij}(S_L;u))^M\ge Q^M$. Let
$\beta_0,\dots,\beta_{Q-1}$ be a basis of $L$ over $\KK$ and write
$U_k(y)=\sum_{t\in[Q]}U_k^{(t)}(y)\beta_t$ with $U_k^{(t)}(y)\in\KK$. Let $\mathcal T$ be the set of
tuples $\tau\in[Q]^{[p]}$ with $\tau_i=\tau_j=0$, which has $Q^{p-2}$ elements. Expanding each vector
of the family $U[i\mapsto e_a,\,j\mapsto e_b]$ at the parties $k\notin\{i,j\}$ in the basis and using
the multilinearity of the contraction gives
\[
\operatorname{sl}_{ij}\bigl((S^{\otimes M})_L;U\bigr)=\sum_{\tau\in\mathcal T}
\Bigl(\prod_{k\notin\{i,j\}}\beta_{\tau_k}\Bigr)\operatorname{sl}_{ij}\bigl(S^{\otimes M};U^{(\tau)}\bigr)_L,
\]
where $U^{(\tau)}=(U_k^{(\tau_k)})_k$. By \cref{lem:pm-matrix}(i) and (ii), and since multiplying by a
scalar does not increase the rank, the rank of the left side is at most
$\sum_{\tau\in\mathcal T}\rk\operatorname{sl}_{ij}(S^{\otimes M};U^{(\tau)})\le Q^{p-2}
\rk\operatorname{sl}_{ij}(S^{\otimes M};U^{(\tau_0)})$ for a $\tau_0\in\mathcal T$ with the largest
rank, and $v=U^{(\tau_0)}$ satisfies the claim.

For (ii), since $Q\ge1$ there is a finite field $L$ that is a $\KK$-algebra of dimension $Q$ over
$\KK$, and $|L|=|\KK|^Q\ge2^Q>Q$, so (i) applies.
\end{proof}

\subsection{Simulating the merged pair}

\begin{lemma}[simulation]\label{lem:pm-simulate}
\begin{enumerate}[label=(\roman*)]
\item Let $\KK$ be a field, $X$ a tensor on $I$, $Y$ a tensor on $J$ and $W$ a tensor on $L$ over
$\KK$, let $i\ne j$, and suppose that $X\ge_{ij}Y$, that $X$ has spanning rows $(\varepsilon,\Gamma)$ for
$(i,j)$ with $\varepsilon\colon\Theta\to I$, and that $v$ is a family of vectors in $\KK^L$ with
$|\Theta|\cdot\rk\flt_i(Y)\le\rk\operatorname{sl}_{ij}(W;v)$. Then $X\boxtimes W\ge Y$.
\item Let $R$ be a commutative semiring, $S$ a tensor on $I$ and $Y$ a tensor on $J$ over $R$, and
$n,M\in\NN$. If $S^{\otimes n}\boxtimes S^{\otimes M}\ge Y$, then $S^{\otimes(n+M)}\ge Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (ii), concatenation is a bijection $I^{[n]}\times I^{[M]}\to I^{[n+M]}$ under which
$S^{\otimes n}\boxtimes S^{\otimes M}$ becomes $S^{\otimes(n+M)}$, and composing the maps of the
restriction with its inverse gives $S^{\otimes(n+M)}\ge Y$.

For (i) let $r=\rk\flt_i(Y)$ and $\Lambda=[r]\times\Theta$. By \cref{lem:ranksupport} there are matrices
$P\in\KK^{J\times[r]}$ and $E\in\KK^{[r]\times J}$ with $PE\flt_i(Y)=\flt_i(Y)$. Since
$|\Lambda|\le\rk\operatorname{sl}_{ij}(W;v)$, \cref{lem:pm-matrix}(iv) gives $N_1$ and $N_2$ with
$N_1\operatorname{sl}_{ij}(W;v)N_2=\mathbf 1_\Lambda$. Let $H$ and $(A_k)_k$ be as in
\cref{def:ptensor}(iii) for $X\ge_{ij}Y$. For $y\in J^{[p]}$ let $w^y$ be the family
$w^y_k=A_k(y_k,\cdot)$, and for $l=(\rho,t)\in\Lambda$ and $a,b\in I$ put
\[
\alpha(y_i,l)(a)=\iv{a=\varepsilon(t)}\,P(y_i,\rho),\qquad
\beta(y_j,l)(b)=\sum_{c\in J}E(\rho,c)\sum_{x_0,x_1\in I}H\bigl((c,y_j),(x_0,x_1)\bigr)\,
\Gamma(x_0,x_1)(t,b).
\]
We first show that
\begin{equation}\label{eq:pm-key}
Y(y)=\sum_{l\in\Lambda}\bigl\langle X,w^y[i\mapsto\alpha(y_i,l),\,j\mapsto\beta(y_j,l)]\bigr\rangle
\qquad(y\in J^{[p]}).
\end{equation}
For $a,b\in I$ let $C(a,b)$ be the sum of $X(x)\prod_{k\notin\{i,j\}}A_k(y_k,x_k)$ over the
$x\in I^{[p]}$ with $x_i=a$ and $x_j=b$. Then $\langle X,w^y[i\mapsto e_a,\,j\mapsto e_b]\rangle=C(a,b)$,
and by \cref{lem:pm-contract}(ii) the contraction on the right of \eqref{eq:pm-key} equals
$\sum_{a,b}\alpha(y_i,l)(a)\beta(y_j,l)(b)C(a,b)=\sum_bP(y_i,\rho)\beta(y_j,l)(b)C(\varepsilon(t),b)$. On the
other side, the entry of $PE\flt_i(Y)=\flt_i(Y)$ at the row $y_i$ and the column $(y_k)_{k\ne i}$ is
$Y(y)=\sum_\rho P(y_i,\rho)\sum_cE(\rho,c)\,Y(y[i\mapsto c])$. By $X\ge_{ij}Y$ and the spanning rows,
\[
Y(y[i\mapsto c])=\sum_xH\bigl((c,y_j),(x_i,x_j)\bigr)\Bigl(\prod_{k\notin\{i,j\}}A_k(y_k,x_k)\Bigr)
\sum_{(t,b)\in\Theta\times I}\Gamma(x_i,x_j)(t,b)\,X\bigl(x[i\mapsto \varepsilon(t),\,j\mapsto b]\bigr),
\]
and splitting the sum over $x$ into the sum over $(x_i,x_j)=(x_0,x_1)$ and the sum over the other
entries turns this into $\sum_{(t,b)}\bigl(\sum_{x_0,x_1}H((c,y_j),(x_0,x_1))\Gamma(x_0,x_1)(t,b)\bigr)
C(\varepsilon(t),b)$. Substituting and exchanging the order of summation gives \eqref{eq:pm-key}.

Now define maps $B_k\colon J\times(I\times L)\to\KK$ by
\begin{gather*}
B_i(y_i,(a,\lambda))=\sum_{l\in\Lambda}\alpha(y_i,l)(a)N_1(l,\lambda),\qquad
B_j(y_j,(b,\lambda))=\sum_{l\in\Lambda}\beta(y_j,l)(b)N_2(\lambda,l),\\
B_k(y_k,(c,\lambda))=A_k(y_k,c)\,v_k(\lambda)
\end{gather*}
for $k\notin\{i,j\}$. The sum $\sum_z\prod_kB_k(y_k,z_k)\,(X\boxtimes W)(z)$ is the contraction of
$X\boxtimes W$ with the family $(B_k(y_k,\cdot))_k$. For vectors of the form
$z\mapsto\alpha_k(z^{(1)})\beta_k(z^{(2)})$ the contraction of $X\boxtimes W$ is the product of the
contractions of $X$ and of $W$. By the linearity of \cref{lem:pm-contract}(ii) at the parties $i$ and
$j$, the sum is therefore
\[
\sum_{l,l'\in\Lambda}\bigl\langle X,w^y[i\mapsto\alpha(y_i,l),\,j\mapsto\beta(y_j,l')]\bigr\rangle\,
\bigl\langle W,v[i\mapsto N_1(l,\cdot),\,j\mapsto N_2(\cdot,l')]\bigr\rangle,
\]
and by \cref{lem:pm-contract}(ii) the second factor is the entry at $(l,l')$ of
$N_1\operatorname{sl}_{ij}(W;v)N_2=\mathbf 1_\Lambda$. The sum is the right side of
\eqref{eq:pm-key}, which is $Y(y)$, so the maps $B_k$ show $X\boxtimes W\ge Y$.
\end{proof}

\subsection{Proof of the main theorems}

\begin{lemma}[rates from copy counts]\label{lem:rate-copies}
Let $R$ be a commutative semiring, $S$ a tensor on $I$ and $T$ a tensor on $J$ over $R$, and
$a,b\in\NN$ with $a>0$. If $S^{\otimes(an+b)}\ge T^{\otimes n}$ for every $n\ge1$, then
$\rate_R(S,T)\ge1/a$, where $\rate_R$ is defined by the formula of \cref{def:rate}.
\end{lemma}

\begin{proof}
Since $an+b\ge1$, the rate is at least $n/(an+b)$ for every $n\ge1$, and these numbers tend to $1/a$.
\end{proof}

\begin{proposition}\label{prop:pm-main}
Let $p\ge3$, $\KK$ a field, $S$ a tensor on $I$ and $T$ a tensor on $J$ over $\KK$ with $S\ge_{ij}T$
for all parties $i<j$, and let $n\ge1$ and $M\in\NN$. If $M\ge(2p-3)n+(p-2)$, or if $|I|<|\KK|$ and
$M\ge(2p-3)n$, where $|\KK|=\infty$ for infinite $\KK$, then $S^{\otimes(n+M)}\ge T^{\otimes n}$.
\end{proposition}

\begin{proof}
By \cref{lem:pm-merge}(i), $S\ge_{ij}T$ for all parties $i\ne j$. If $S(x)=0$ for all $x$, then
$S\ge_{01}T$ shows $T=0$, so $T^{\otimes n}=0$ as $n\ge1$, and the zero maps give the restriction.
Otherwise fix $x^0$ with $S(x^0)\ne0$, and let $F$ be an algebraic closure of $\KK$, which is an
infinite field. By \cref{lem:pm-max}, applied to $S_F$ with $p\ge2$, there are parties $i\ne j$ and a
family of vectors $w$ in $F^I$ such that $S_F$ has slice ranks at most
$Q=\rk\operatorname{sl}_{ij}(S_F;w)$, and $Q\ge1$, since $S_F(x^0)\ne0$.

As $p\ge3$ there is a party $k\notin\{i,j\}$. By \cref{lem:pm-flat}(ii) for $S\ge_{jk}T$,
\cref{lem:pm-matrix}(i) and \cref{lem:pm-partial}(ii),
\[
\rk\flt_i(T)\le\rk\flt_i(S)=\rk\flt_i(S_F)\le Q^{p-1}.
\]
By \cref{lem:pm-rows}(ii) there are $s\subseteq I$ with $|s|\le Q^{p-2}$ and $\Gamma$ such that $S$
has spanning rows $(\iota_s,\Gamma)$ for $(i,j)$. By \cref{lem:pm-flat}(i),
$\rk\flt_i(T^{\otimes n})\le Q^{(p-1)n}$, and $|s^{[n]}|\le Q^{(p-2)n}$.

Next there is a family of vectors $v$ in $\KK^{I^{[M]}}$ with
$Q^{(2p-3)n}\le\rk\operatorname{sl}_{ij}(S^{\otimes M};v)$. If some finite set $\Lambda\subseteq\KK$
has more than $Q$ elements, \cref{lem:pm-power}(ii) gives $v$ with
$Q^{(2p-3)n}\le Q^M\le\rk\operatorname{sl}_{ij}(S^{\otimes M};v)$, since $M\ge(2p-3)n$ in both cases
and $Q\ge1$. Otherwise $\KK$ is finite, as an infinite field has finite subsets with $Q+1$ elements,
and $|\KK|\le Q\le|I|$, since a rank is at most the number of rows. So $|I|<|\KK|$ fails and
$M\ge(2p-3)n+(p-2)$. \Cref{lem:pm-descent}(ii) gives $v$ with
\[
Q^{p-2}Q^{(2p-3)n}=Q^{(2p-3)n+(p-2)}\le Q^M\le Q^{p-2}\rk\operatorname{sl}_{ij}(S^{\otimes M};v),
\]
and dividing by $Q^{p-2}>0$ gives the claim.

By \cref{lem:pm-merge}(i), $S^{\otimes n}\ge_{ij}T^{\otimes n}$, and by \cref{lem:pm-rows}(iii) the
tensor $S^{\otimes n}$ has spanning rows $(\iota_s^{(n)},\Gamma^{(n)})$ for $(i,j)$, indexed by
$s^{[n]}$. Since
\[
|s^{[n]}|\cdot\rk\flt_i(T^{\otimes n})\le Q^{(p-2)n}Q^{(p-1)n}=Q^{(2p-3)n}
\le\rk\operatorname{sl}_{ij}(S^{\otimes M};v),
\]
\cref{lem:pm-simulate}(i) with $X=S^{\otimes n}$, $Y=T^{\otimes n}$ and $W=S^{\otimes M}$ gives
$S^{\otimes n}\boxtimes S^{\otimes M}\ge T^{\otimes n}$, and \cref{lem:pm-simulate}(ii) gives
$S^{\otimes(n+M)}\ge T^{\otimes n}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:pairs}]
Let $n\ge1$. For (i) apply \cref{prop:pm-main} with $M=(2p-3)n+(p-2)$, so that
$n+M=(2p-2)n+(p-2)$. For (ii) apply it with $M=(2p-3)n$, so that $n+M=(2p-2)n$. Part (iii) follows
from (i) and \cref{lem:rate-copies} with $a=2p-2$ and $b=p-2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:fourcopies}]
By \cref{lem:pm-merge}(iii), $S\ge_{ij}T$ for all parties $i<j$, and by \cref{lem:pm-merge}(ii) and
(iii), $T\ge_{ij}S$ for all $i<j$. By \cref{def:ptensor}, the restrictions and the tensor powers of
four-party tensors are those of the case $p=4$, and \cref{thm:pairs} with $p=4$, applied to $(S,T)$
and to $(T,S)$, gives the restrictions with $(2\cdot4-2)n+(4-2)=6n+2$ copies, and with $6n$ copies
if $|I|<|\KK|$.
\end{proof}

\begin{lemma}[three parties]\label{lem:pm-three}
Let $p=3$, $\KK$ a field, $S$ a tensor on $I$ and $T$ a tensor on $J$ over $\KK$, and let $i,j,k$ be
the three parties in some order. If $\rk\flt_k(T)\le\rk\flt_k(S)$, then $S\ge_{ij}T$.
\end{lemma}

\begin{proof}
Let $r=\rk\flt_k(T)$. By \cref{lem:ranksupport} there are $P$ and $E$ with $PE\flt_k(T)=\flt_k(T)$, and by
\cref{lem:pm-matrix}(iv), since $r\le\rk\flt_k(S)$, there are $N_1$ and $N_2$ with
$N_1\flt_k(S)N_2=\mathbf 1_{[r]}$. Then $\flt_k(T)=PN_1\flt_k(S)N_2E\flt_k(T)=\alpha\flt_k(S)\beta$
with $\alpha=PN_1$ and $\beta=N_2E\flt_k(T)$. The columns of $\flt_k(S)$ and $\flt_k(T)$ are indexed
by the pairs $(x_i,x_j)$ and $(y_i,y_j)$, and $H((y_i,y_j),(x_i,x_j))=\beta((x_i,x_j),(y_i,y_j))$
and $A_k=\alpha$ show $S\ge_{ij}T$, since $[3]\setminus\{i,j\}=\{k\}$.
\end{proof}

\begin{proof}[Proof of \cref{cor:threecopies}]
For parties $i<j$ let $k$ be the third party. By \cref{lem:pm-three}, $S\ge_{ij}T$, and
\cref{thm:pairs} with $p=3$ gives the claims with $(2\cdot3-2)n+(3-2)=4n+1$ and $4n$ copies and the
rate $1/(2\cdot3-2)=1/4$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=\arabic*.]
\item For a fixed field $\KK$, what is the infimum of $\rate_\KK(S,T)$ over all ordered pairs of
four-party tensors $S$ and $T$ over $\KK$ on a common finite local index set, of any size, that
agree under every grouping? Every such pair has rate at least $1/6$ (\cref{cor:floor}) and converts
with $6n+2$ copies for $n$ copies (\cref{thm:fourcopies}), and the pairs of \cref{thm:limit} have
rates tending to $2/3$. The same question can be asked for $\max_{\pi\in\Sym}\rate_\KK(S,\pi\cdot T)$, and for the
dependence on the field.
\item What are the exact conversion rates of the pairs constructed here? They lie strictly above
$2/3$ (\cref{prop:strict}) and at most $2/3+1/(3n')$ with $n'=3\lceil n/3\rceil$
(\cref{prop:multiple}). What is the order of their excess over $2/3$ as $n$ grows?
\item For $p\ge3$, what is the largest number $c_p$ such that $\rate_\KK(S,T)\ge c_p$ for all
$p$-party tensors $S$ and $T$ over $\KK$ with $S\ge_{ij}T$ for all parties $i<j$? By
\cref{thm:pairs}, $c_p\ge1/(2p-2)$.
\item For three-party tensors $S$ and $T$ over $\KK$ with $\rk\flt_k(T)\le\rk\flt_k(S)$ for
$k=0,1,2$, what is the largest lower bound for $\rate_\KK(S,T)$ over all such pairs?
\Cref{cor:threecopies} gives $1/4$.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations that state the numbered result, together with declarations used in
its proof, and the files that contain them. A path such as \texttt{B0021/Main.lean} denotes the file
\texttt{batches/B0021/B0021/Main.lean} of \cite{clarelab2026math} at commit \texttt{cada2849}, a
path such as \texttt{B0043/Main.lean} denotes the file \texttt{batches/B0043/B0043/Main.lean} of
\cite{clarelab2026math} at commit \texttt{eb1bc0d4}, and \texttt{B0028/Kronecker.lean} denotes the
file \texttt{batches/B0043/B0028/Kronecker.lean} at the same commit. A path such as
\texttt{P0005/Theorems.lean} denotes the file \texttt{papers/P0005/lean/P0005/Theorems.lean} of
\cite{li2026math}, and \texttt{P0005Rates/Theorems.lean} denotes the file
\texttt{papers/P0005/lean-rates/P0005Rates/Theorems.lean} of \cite{li2026math}. Batch
\texttt{B0043} contains a copy of the file \texttt{B0021/Statements/Basic.lean}. The names of the
declarations of \texttt{P0005Rates/} carry the prefix \texttt{P0005Rates}, and the other names omit
their namespace prefixes.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:bounds}] \path{RateBounds}, \path{R0059}, \path{rateBounds}, \path{thm_bounds}, in \path{B0021/Statements/Main.lean}, \path{B0021/Verify.lean}, \path{B0021/Main.lean}, \path{P0005/Theorems.lean}
\item[\cref{thm:limit}] \path{RateLimit}, \path{R0060}, \path{rateLimit}, \path{rateLimit_of_rateBounds}, \path{thm_limit}, in \path{B0021/Statements/Main.lean}, \path{B0021/Verify.lean}, \path{B0021/Main.lean}, \path{P0005/Theorems.lean}
\item[\cref{cor:rates}] \path{cor_rates}, in \path{P0005/Rates.lean}
\item[\cref{cor:sequence}] \path{cor_sequence}, in \path{P0005/Rates.lean}
\item[\cref{thm:pairs}] \path{RatePairMerging}, \path{R0097}, \path{ratePairMerging}, \path{restricts_tensorPower_of_merging}, \path{one_div_le_conversionRate}, \path{P0005Rates.thm_pairs}, in \path{B0043/Statements/Main.lean}, \path{B0043/Verify.lean}, \path{B0043/Main.lean}, \path{P0005Rates/Theorems.lean}
\item[\cref{thm:fourcopies}] \path{FourPartyCopies}, \path{R0098}, \path{fourPartyCopies}, \path{restrictsAfterMerging_of_grouped}, \path{groupedEquivalent_symm}, \path{P0005Rates.thm_fourcopies}, in \path{B0043/Statements/Main.lean}, \path{B0043/Verify.lean}, \path{B0043/Main.lean}, \path{P0005Rates/Theorems.lean}
\item[\cref{cor:threecopies}] \path{RateFlattening}, \path{flatteningRank}, \path{R0099}, \path{rateFlattening}, \path{restrictsAfterMerging_of_flatteningRank_le}, \path{P0005Rates.cor_threecopies}, in \path{B0043/Statements/Main.lean}, \path{B0043/Verify.lean}, \path{B0043/Main.lean}, \path{P0005Rates/Theorems.lean}
\item[\cref{cor:floor}] \path{P0005Rates.cor_floor}, \path{R0098}, \path{one_div_le_conversionRate}, in \path{P0005Rates/Theorems.lean}, \path{B0043/Verify.lean}, \path{B0043/Main.lean}
\item[\cref{lem:matchings}] \path{IsMatchingProduct}, \path{not_isMatchingProduct}, \path{two_thirds_lt_of_cubic}, in \path{P0005/Lists.lean}, \path{P0005/CubicRoot.lean}
\item[\cref{def:tensor}] \path{Tensor}, \path{Restricts}, \path{tensorPower}, \path{relabel}, \path{castTensor}, \path{kronFamily}, \path{flagSum}, \path{kron}, \path{Isomorphic}, in \path{B0021/Statements/Basic.lean}, \path{B0021/Tensor/Restrict.lean}, \path{B0021/Tensor/Flag.lean}, \path{P0005/Strict.lean}, \path{P0005/Tensors.lean}
\item[\cref{def:grouping}] \path{GroupedEquivalent}, in \path{B0021/Statements/Basic.lean}
\item[\cref{def:rate}] \path{conversionRate}, in \path{B0021/Statements/Basic.lean}
\item[\cref{def:ptensor}] \path{Tensor}, \path{Restricts}, \path{tensorPower}, \path{RestrictsAfterMerging}, \path{flatteningRank}, \path{conversionRate}, \path{kron}, \path{P0005Rates.four_defs}, in \path{B0043/Statements/Main.lean}, \path{B0043/Basic.lean}, \path{P0005Rates/Theorems.lean}
\item[\cref{def:ranks}] \path{flatten}, \path{SliceBound}, \path{matMul}, \path{paddedMatMul}, in \path{B0021/Tensor/Flatten.lean}, \path{B0021/Slice/Basic.lean}, \path{B0021/Bounds/Slice.lean}
\item[\cref{def:graph}] \path{Graph}, \path{degrees}, \path{leafSum}, \path{triangle}, \path{anchor}, \path{mapGraph}, \path{profile}, \path{le_leafSum}, \path{relabel_graph}, \path{leafSum_zero_apply}, \path{leafSum_one_apply}, in \path{B0021/Lists/Identity.lean}, \path{P0005/Lists.lean}, \path{P0005/Explicit.lean}
\item[\cref{def:multiset}] \path{combine}, \path{MergeEquivalent}, \path{combine_laws}, \path{combine_assoc}, \path{card_combine}, \path{combine_comm}, \path{combine_add_left}, \path{combine_add_right}, \path{combine_le_combine}, in \path{B0021/Lists/Identity.lean}, \path{P0005/Lists.lean}, \path{B0021/Lists/Pair.lean}, \path{P0005/Explicit.lean}
\item[\cref{def:row}] \path{Slot}, \path{blank}, \path{column}, \path{rowTensor}, \path{degree}, in \path{B0021/Tensor/Rows.lean}
\item[\cref{def:list}] \path{graphLayout}, \path{listTensor}, in \path{B0021/Tensor/Rows.lean}
\item[\cref{def:phi}] \path{Phi}, \path{phi}, \path{geo}, \path{wSum}, \path{vSum}, \path{alpha}, \path{hTerm}, \path{cTerm}, \path{mTerm}, in \path{P0005/Explicit.lean}
\item[\cref{def:lists}] \path{Lplus}, \path{Lminus}, \path{lists_identity}, in \path{P0005/Explicit.lean}, \path{P0005/Lists.lean}
\item[\cref{def:pair}] \path{spare}, \path{Zj}, \path{Yj}, \path{Pj}, \path{Qj}, in \path{P0005/Explicit.lean}
\item[\cref{def:tensors}] \path{Nj}, \path{Dj}, \path{sj}, \path{listT}, \path{enum}, \path{Sj}, \path{Tj}, in \path{P0005/Explicit.lean}
\item[\cref{lem:coord}] \path{restricts_of_comp}, \path{restricts_of_weight}, \path{restricts_reindex}, \path{restricts_of_reindex}, in \path{B0021/Tensor/Restrict.lean}, \path{B0021/Bounds/Slice.lean}
\item[\cref{lem:resbasic}] \path{restricts_trans}, \path{restricts_relabel}, \path{restricts_cast}, \path{relabel_tensorPower}, \path{castTensor_tensorPower}, in \path{B0021/Tensor/Restrict.lean}
\item[\cref{lem:dsum}] \path{restricts_flagSum_block}, \path{restricts_flagSum_embed}, \path{relabel_flagSum}, \path{tensorPower_flagSum}, in \path{B0021/Tensor/Flag.lean}
\item[\cref{lem:ratebounds}] \path{le_conversionRate}, \path{conversionRate_le}, in \path{B0021/Tensor/Restrict.lean}
\item[\cref{lem:rowalg}] \path{relabel_rowTensor}, \path{column_comp}, \path{kronFamily_rowTensor}, in \path{B0021/Tensor/Rows.lean}
\item[\cref{lem:powerform}] \path{tensorPower_listTensor}, \path{powerForm}, \path{powerLayout}, \path{restricts_powerForm}, \path{restricts_of_powerForm}, \path{count_powerLayout}, \path{count_none_powerLayout}, \path{degree_powerLayout}, \path{count_graphLayout}, \path{count_none_graphLayout}, \path{degree_graphLayout}, \path{degree_map_edgeMap}, \path{count_map_edgeMap}, in \path{B0021/Tensor/PowerForm.lean}, \path{B0021/Tensor/Rows.lean}
\item[\cref{lem:drop}] \path{lem_drop}, \path{exists_layout_embedding}, \path{restricts_rowTensor_drop}, \path{restricts_cast}, in \path{P0005/Tensors.lean}, \path{B0021/Tensor/Rows.lean}, \path{B0021/Tensor/Restrict.lean}
\item[\cref{def:pairequiv}] \path{PairEquivalent}, \path{pairApply}, in \path{B0021/Tensor/Grouping.lean}
\item[\cref{lem:pairgroup}] \path{exists_merge_of_not_injective}, \path{groupedEquivalent_of_pairEquivalent}, in \path{B0021/Tensor/Grouping.lean}
\item[\cref{lem:rowmerge}] \path{pairEquivalent_rowTensor}, \path{exists_slotPerm}, \path{merge_cases}, \path{slotShear}, \path{blank_slotShear}, in \path{B0021/Tensor/RowPerm.lean}
\item[\cref{lem:blockmerge}] \path{lem_blockmerge}, \path{count_mergedEdge_eq}, \path{count_formula}, \path{merged_cases}, \path{pairEquivalent_rowTensor}, in \path{P0005/Tensors.lean}, \path{B0021/Tensor/ListGrouped.lean}, \path{B0021/Tensor/RowPerm.lean}
\item[\cref{lem:dsummerge}] \path{pairEquivalent_flagSum}, in \path{B0021/Tensor/Grouping.lean}
\item[\cref{prop:merge}] \path{listTensor_grouped}, \path{exists_perm_of_map_eq}, in \path{B0021/Tensor/ListGrouped.lean}, \path{B0021/Tensor/Grouping.lean}
\item[\cref{lem:closed}] \path{geom_mul}, \path{wsum_mul}, \path{slopeSum_mul}, \path{geo_mul}, \path{wSum_mul}, \path{vSum_mul}, in \path{B0021/Lists/Identity.lean}, \path{P0005/Explicit.lean}
\item[\cref{lem:gamma}] \path{gapTerm_eq}, \path{gapTerm_left}, \path{gapTerm_right}, \path{gap_eq}, \path{gap_left}, \path{gap_right}, in \path{B0021/Lists/Identity.lean}, \path{P0005/Explicit.lean}
\item[\cref{lem:six}] \path{gapTerm_six}, \path{gapTerm_middle}, \path{gapTerm_edgeVars}, \path{gap_six}, \path{gap_middle}, \path{gap_edge}, in \path{B0021/Lists/Identity.lean}, \path{P0005/Explicit.lean}
\item[\cref{lem:support}] \path{Bd}, \path{Bd.rest}, \path{Bd.mid}, \path{Bd.cross}, \path{Bd.of_geo}, \path{Bd.of_wSum}, \path{Bd.of_vSum}, in \path{P0005/Explicit.lean}
\item[\cref{lem:balanced}] \path{merge_balanced}, \path{bounds_balanced}, \path{inventory_lists}, \path{mergeEquivalent_of_inventory}, in \path{P0005/Explicit.lean}
\item[\cref{lem:card}] \path{card_lists}, in \path{P0005/Explicit.lean}
\item[\cref{def:admissible}] \path{TwoThirdsPair}, in \path{B0021/Lists/Pair.lean}
\item[\cref{lem:cube}] \path{combine_le_of_spare}, \path{combine_le_cube}, \path{square_le}, in \path{B0021/Lists/Pair.lean}, \path{P0005/Explicit.lean}
\item[\cref{lem:admissible}] \path{twoThirds}, \path{good_iff}, \path{good_spare}, \path{good_fixed}, \path{combine_le_of_spare}, in \path{P0005/Explicit.lean}
\item[\cref{lem:admbasic}] \path{TwoThirdsPair.card_eq}, \path{TwoThirdsPair.card_pos}, \path{TwoThirdsPair.le_bound}, \path{le_leafSum}, in \path{B0021/Lists/Pair.lean}, \path{B0021/Lists/Identity.lean}
\item[\cref{def:obstruction}] \path{Obstructed}, \path{ObstructionCase}, in \path{P0005/Explicit.lean}, \path{B0021/Lists/Pair.lean}
\item[\cref{lem:obstruction}] \path{lem_obstruction}, \path{TwoThirdsPair.obstruction}, in \path{P0005/Explicit.lean}, \path{B0021/Lists/Pair.lean}
\item[\cref{lem:flat}] \path{flatOf}, \path{rank_flatOf}, \path{flat_restricts}, \path{flat_flagSum}, \path{flat_rowTensor}, \path{rank_flatten_le_of_restricts}, \path{rank_flatten_flagSum_le}, \path{rank_flatten_rowTensor_le}, \path{le_rank_flatten_rowTensor}, in \path{P0005/Tensors.lean}, \path{B0021/Tensor/Flatten.lean}
\item[\cref{lem:slicebasic}] \path{SliceBound}, \path{SliceBound.add}, \path{SliceBound.sum}, \path{SliceBound.map}, \path{SliceBound.of_first}, \path{SliceBound.of_second}, \path{SliceBound.of_third}, in \path{B0021/Slice/Basic.lean}
\item[\cref{lem:mamuslice}] \path{slice_matMul}, \path{sliceBound_matMul_sq}, \path{sq_le_of_sliceBound_matMul}, \path{exists_peak}, \path{exists_uncovered}, \path{eq_of_weight_le}, in \path{P0005/Tensors.lean}, \path{B0021/Slice/Basic.lean}
\item[\cref{lem:triangle}] \path{restricts_paddedMatMul_of_triangle}, \path{exists_code}, in \path{B0021/Bounds/Slice.lean}
\item[\cref{lem:slicebound}] \path{sq_le_of_restricts_paddedMatMul}, \path{sliceBound_block}, \path{exists_block_span}, \path{exists_span}, \path{rowTensor_update_split}, in \path{B0021/Bounds/Slice.lean}
\item[\cref{def:kronpow}] \path{parallel}, in \path{B0028/Kronecker.lean}
\item[\cref{lem:ranksupport}] \path{support}, in \path{B0028/Kronecker.lean}
\item[\cref{lem:kron}] \path{parallel_mul}, \path{parallel_one}, \path{parallel_rank}, in \path{B0028/Kronecker.lean}
\item[\cref{lem:flatset}] \path{P0005Rates.flattenSet}, \path{P0005Rates.rank_flattenSet_le_of_restricts}, \path{P0005Rates.rank_flattenSet_tensorPower}, \path{parallel_rank}, in \path{P0005Rates/Theorems.lean}, \path{B0028/Kronecker.lean}
\item[\cref{lem:threetwo}] \path{restricts_listTensor_three_two}, \path{restricts_block}, \path{exists_embedding_of_map_le}, \path{map_sum_two}, \path{map_sum_three}, \path{map_sum_succ}, in \path{B0021/Tensor/ThreeTwo.lean}, \path{B0021/Lists/Pair.lean}
\item[\cref{lem:budget}] \path{rank_budget}, \path{slice_budget}, \path{budget_mono}, in \path{B0021/Lists/Pair.lean}
\item[\cref{prop:upper}] \path{prop_upper}, \path{listTensor_upper}, \path{upper_rank}, \path{upper_slice}, \path{budget_base}, \path{restricts_block}, in \path{P0005/Explicit.lean}, \path{B0021/Bounds/Upper.lean}
\item[\cref{prop:tensors}] \path{prop_tensors}, \path{rateBounds}, \path{listTensor_le_one}, \path{listTensor_grouped}, \path{restricts_listTensor_three_two}, \path{listTensor_upper}, in \path{P0005/Explicit.lean}, \path{B0021/Main.lean}, \path{B0021/Tensor/Rows.lean}, \path{B0021/Tensor/ListGrouped.lean}, \path{B0021/Tensor/ThreeTwo.lean}, \path{B0021/Bounds/Upper.lean}
\item[\cref{prop:explicit}] \path{thm_explicit}, \path{thm_bounds_of_explicit}, in \path{P0005/Explicit.lean}
\item[\cref{prop:multiple}] \path{iSup_rate_listT_jOf_le}, \path{budget_jOf_strict}, \path{bound_jOf_lt_bound}, \path{bound_jOf_one}, \path{bound_strictAnti}, in \path{P0005/Rates.lean}
\item[\cref{prop:strict}] \path{strict_of_twoThirds}, \path{prop_strict}, in \path{P0005/Strict.lean}
\item[\cref{def:pm-ctr}] \path{contract}, \path{sliceMatrix}, \path{flattening}, \path{partialFlattening}, \path{SliceMatrixRankLE}, \path{HasSpanningRows}, in \path{B0043/Basic.lean}
\item[\cref{lem:pm-contract}] \path{contract_single}, \path{contract_update}, \path{contractLin}, \path{contract_update_sum}, \path{contract_eq_sum_single}, \path{contract_tensorPower}, \path{sliceMatrix_tensorPower}, \path{single_one_eq_prod}, in \path{B0043/Basic.lean}, \path{B0043/Rank.lean}
\item[\cref{lem:pm-merge}] \path{restrictsAfterMerging_pow}, \path{restrictsAfterMerging_swap}, \path{groupedEquivalent_symm}, \path{restrictsAfterMerging_of_grouped}, \path{mergeIndex}, \path{groupedImage}, in \path{B0043/Basic.lean}, \path{B0043/Main.lean}
\item[\cref{lem:pm-matrix}] \path{rank_map}, \path{rank_add_le}, \path{rank_sum_le}, \path{exists_minor}, \path{le_rank_of_minor}, \path{exists_mul_mul_eq_one}, \path{support}, in \path{B0043/Rank.lean}, \path{B0028/Kronecker.lean}
\item[\cref{lem:pm-flat}] \path{rank_flattening_tensorPower}, \path{rank_flattening_le}, \path{parallel_rank}, in \path{B0043/Rank.lean}, \path{B0028/Kronecker.lean}
\item[\cref{lem:pm-max}] \path{exists_max_sliceMatrix}, \path{one_le_rank_sliceMatrix}, in \path{B0043/Rank.lean}
\item[\cref{lem:pm-cover}] \path{exists_minimal_cover}, \path{finrank_biSup_le}, \path{card_le_finrank_span}, \path{exists_forall_notMem}, \path{mem_of_forall_single}, in \path{B0043/Flattening.lean}
\item[\cref{lem:pm-partial}] \path{rank_partialFlattening_le}, \path{rank_flattening_le_pow}, in \path{B0043/Flattening.lean}
\item[\cref{lem:pm-rows}] \path{exists_spanningRows_of_field}, \path{exists_spanningRows}, \path{HasSpanningRows.pow}, in \path{B0043/Flattening.lean}, \path{B0043/Basic.lean}
\item[\cref{lem:pm-power}] \path{exists_rank_le_sliceMatrix}, \path{exists_le_rank_pow_of_card}, \path{genericSlice}, \path{aeval_genericSlice}, \path{degreeOf_genericSlice_le}, \path{degreeOf_det_le}, \path{aeval_det_genericSlice}, \path{exists_minor}, \path{le_rank_of_minor}, \path{sliceMatrix_tensorPower}, \path{parallel_rank}, in \path{B0043/Extension.lean}, \path{B0043/Rank.lean}, \path{B0028/Kronecker.lean}
\item[\cref{lem:pm-descent}] \path{exists_le_rank_pow_of_extension}, \path{exists_le_rank_pow_of_finite}, \path{rank_sliceMatrix_le_sum}, \path{contract_expand}, \path{basisIndices}, \path{rank_sum_le}, \path{rank_map}, \path{sliceMatrix_tensorPower}, in \path{B0043/Extension.lean}, \path{B0043/Rank.lean}
\item[\cref{lem:pm-simulate}] \path{restricts_kron_of_spanningRows}, \path{sum_kronMap_mul}, \path{kronMap}, \path{contract_kron}, \path{contract_update_update}, \path{contract_update_update_single}, \path{contractRest}, \path{sum_update_update}, \path{exists_mul_mul_eq_one}, \path{restricts_tensorPower_add}, \path{support}, in \path{B0043/Restriction.lean}, \path{B0043/Rank.lean}, \path{B0043/Basic.lean}, \path{B0028/Kronecker.lean}
\item[\cref{lem:rate-copies}] \path{one_div_le_conversionRate}, in \path{B0043/Main.lean}
\item[\cref{prop:pm-main}] \path{restricts_tensorPower_of_merging}, \path{exists_le_rank_pow}, in \path{B0043/Main.lean}
\item[\cref{lem:pm-three}] \path{restrictsAfterMerging_of_flatteningRank_le}, \path{ofPair}, in \path{B0043/Main.lean}
\end{itemize}
\end{small}

\end{document}